\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Compact lattices of invariant subspaces},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\HH}{\mathcal{H}}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Alg}{Alg}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\FF}{\mathsf F}
\newcommand{\nn}[1]{\|#1\|_\#}
\newcommand{\tp}{^{\mathsf t}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Compact lattices of invariant subspaces}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
For a bounded operator $T$ on $\ell^2$ let $\Lat T$ be the lattice of its closed invariant subspaces with the strong operator topology of the corresponding orthogonal projections. If $\Lat T$ is compact, then it is a compact metrizable space with a closed partial order in which any two elements have a supremum and an infimum. We prove the converse: every space $X$ of this kind with at least two elements is order isomorphic and homeomorphic, by the same map, to such a lattice $\Lat T$. The spectrum of $T$ can be any nonempty compact connected subset of the plane, all gaps between nested invariant subspaces are infinite-dimensional, every operator that commutes with $T$ is a weak limit of polynomials in $T$, and $T$ has no nontrivial reducing subspaces. Such an operator can be chosen reflexive if and only if $X$ is not the union of a proper principal filter and a proper principal ideal. Every compact metrizable space with at least three points is homeomorphic to the space of the nontrivial closed invariant subspaces of an abelian Kadison--Singer algebra. Finally, one operator on $L^1[0,1]$ realizes $X$ in the same way on all separable rearrangement invariant spaces on $[0,1]$, in particular on $L^p[0,1]$ for $1\le p<\infty$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a bounded operator on a separable complex Hilbert space $\HH\ne0$, and let $\Lat T$ be the lattice of its closed invariant subspaces, ordered by inclusion. We identify a closed subspace with the orthogonal projection onto it, so that $\Lat T$ carries the strong operator topology. On bounded sets of operators the strong operator topology is metrizable and the multiplication is jointly continuous. Hence $\Lat T$ is metrizable, and its order is closed, that is, the set of all pairs $(M,N)$ with $M\subseteq N$ is a closed subset of $\Lat T\times\Lat T$; indeed, $M\subseteq N$ if and only if $P_NP_M=P_M$ for the orthogonal projections. For a set $\mathcal S$ of operators on a Hilbert space we also write $\Lat\mathcal S$ for the set of the closed subspaces that are invariant under all elements of $\mathcal S$.

By a \emph{compact ordered lattice} we mean a compact metrizable space $X$ with a closed partial order such that any two elements of $X$ have a supremum and an infimum. We do not assume that the lattice operations are continuous. So if $\Lat T$ is compact, then it is a compact ordered lattice. We show that, conversely, all compact ordered lattices with at least two elements occur. Let $\mathcal W(T)$ be the closure of the set of all polynomials in $T$ in the weak operator topology.

\begin{theorem}\label{thm:main}
Let $X$ be a compact ordered lattice with at least two elements, and let $\Sigma\subset\C$ be nonempty, compact and connected. There exist a bounded operator $T$ on $\ell^2$ with $\sigma(T)=\Sigma$ and a homeomorphism $a\mapsto\HH_a$ of $X$ onto $\Lat T$ such that $a\le b$ if and only if $\HH_a\subseteq\HH_b$. For $a<b$ the space $\HH_b\ominus\HH_a$ has infinite dimension. Every operator that commutes with $T$ belongs to $\mathcal W(T)$, and $T$ has no reducing subspaces except $0$ and $\ell^2$.
\end{theorem}

A compact ordered lattice is complete (Subsection~\ref{ss:incr}), and $a\mapsto\HH_a$ preserves arbitrary suprema and infima, since it is an isomorphism of ordered sets. For $\Sigma=\{0\}$ the operator $T$ is quasinilpotent. The statement on the commutant implies that every closed invariant subspace of $T$ is hyperinvariant, that is, invariant under all operators that commute with $T$. Theorem~\ref{thm:main} answers \cite[Question~12.2]{Tom26c} in the affirmative. Together with the remarks above it characterizes the lattices $\Lat T$ that are compact.

If the spectrum of an operator $T$ is not connected, then the range and the kernel of a nontrivial Riesz projection are complementary elements of $\Lat T$. So if only $0$ and $1$ have complements in $X$, for instance if $X$ is totally ordered, then $\sigma(T)$ is connected for every operator $T$ with $\Lat T$ isomorphic to $X$, and Theorem~\ref{thm:main} gives all possible spectra.

\begin{corollary}\label{cor:char}
Let $X$ be a compact topological space with a partial order. There exist an operator $T$ on $\ell^2$ and an order isomorphism of $X$ onto $\Lat T$ that is a homeomorphism if and only if $X$ is a compact ordered lattice with at least two elements.
\end{corollary}

\subsection*{Reflexive operators}
For a set $\mathcal E$ of closed subspaces of $\HH$ let $\Alg\mathcal E$ be the algebra of all bounded operators on $\HH$ that leave each element of $\mathcal E$ invariant. The operator $T$ is called \emph{reflexive} if $\Alg\Lat T=\mathcal W(T)$. Let $X$ be a compact ordered lattice with the least element $0$ and the greatest element $1$. Following Yuan and Ren \cite{YR26} we say that a subset $\mathsf S$ of $X$ is \emph{splitting} if there are $p,q\in X$ with $p>0$ and $q<1$ such that $x\ge p$ or $x\le q$ for every $x\in\mathsf S$; otherwise $\mathsf S$ is \emph{nonsplitting}. Thus $X$ itself is splitting if and only if it is the union of a proper principal filter $\{x:x\ge p\}$ and a proper principal ideal $\{x:x\le q\}$.

\begin{theorem}\label{thm:refl}
Let $X$ be a compact ordered lattice with at least two elements.
\begin{enumerate}[label=(\alph*)]
\item If $X$ is nonsplitting, then for every $\Sigma$ the operator $T$ in Theorem~\ref{thm:main} can be chosen reflexive.
\item Let $X$ be splitting, and let $T$ be an operator on a separable Hilbert space such that $\Lat T$ is order isomorphic to $X$ and $\HH_2\ominus\HH_1$ has infinite dimension for all $\HH_1\subsetneq\HH_2$ in $\Lat T$. Then $T$ is not reflexive.
\end{enumerate}
\end{theorem}

For $\Sigma=\{0\}$ and for the inverse limits of finite lattices that are described below, Theorem~\ref{thm:refl} is \cite[Theorem~5]{YR26}. Part~(b) for all $X$ is contained in \cite[Lemma~2.1]{YR26}. In~(b) the condition on the dimensions cannot be omitted: a diagonal operator with pairwise distinct eigenvalues on a finite-dimensional space is reflexive, and its lattice is a finite Boolean lattice, which is splitting; see Proposition~\ref{prop:split}.

Theorem~\ref{thm:hull} says that $T$ can be chosen such that in addition $\mathcal W(T)=\Alg\{\HH_a:a\in\mathsf S\}$ for all $\mathsf S$ in the union of a given increasing sequence of compact sets of nonsplitting closed subsets of $X$, and for all nonsplitting $\mathsf S\subseteq X$ if $0$ and $1$ are isolated points of $X$ (Corollary~\ref{cor:hull}). It extends the part of \cite[Theorem~4(2)]{YR26} on nonsplitting sets. For finite lattices, and for zero-dimensional compact metrizable lattices with continuous lattice operations, one operator for all $\mathsf S$ was constructed in \cite[Theorem~6]{YR26}, without the condition on $0$ and $1$.

These results have the following consequence. A \emph{Kadison--Singer algebra} \cite{GY10} is an algebra $\mathcal A$ of bounded operators on a Hilbert space that is \emph{reflexive}, that is, $\mathcal A=\Alg\Lat\mathcal A$, and maximal among the reflexive algebras $\mathcal D$ with $\mathcal D\cap\mathcal D^*=\mathcal A\cap\mathcal A^*$. Wu and Yuan \cite{WY14} asked whether there are abelian ones apart from examples on $\C^2$. Yuan and Ren \cite{YR26} constructed such algebras on $\ell^2$; the atoms of their lattices of invariant subspaces, that is, the minimal nonzero elements, form zero-dimensional spaces.

\begin{corollary}\label{cor:KS}
Let $Z$ be a compact metrizable space with at least three points. There is a quasinilpotent operator $T$ on $\ell^2$ such that the nontrivial closed invariant subspaces of $T$ are pairwise incomparable and form a space homeomorphic to $Z$, and $\mathcal W(T)$ is an abelian Kadison--Singer algebra with $\mathcal W(T)\cap\mathcal W(T)^*=\C1$. If $\HH_1,\HH_2,\HH_3$ are three different nontrivial closed invariant subspaces of $T$, then $\mathcal W(T)=\Alg\{\HH_1,\HH_2,\HH_3\}$; two of them never suffice.
\end{corollary}

The nontrivial closed invariant subspaces of $T$ are the atoms of the lattice $\Lat\mathcal W(T)=\Lat T$. For zero-dimensional $Z$ the corollary is \cite[Theorem~8]{YR26}. For compact spaces it gives a positive answer to \cite[Question~8.5]{Tom26d}.

\subsection*{Examples}
For a real or complex Hilbert space $H$ we say that a set $\mathcal L$ of closed subspaces of $H$ is a \emph{complete lattice of closed subspaces} if it contains the intersection and the closed span of each of its subsets, where the intersection of the empty set is $H$ and its closed span is $0$. An example is $\Lat\mathcal S$ for every set $\mathcal S$ of operators on $H$.

\begin{corollary}\label{cor:ex}
In each of the following cases there exist an operator $T$ on $\ell^2$ and an order isomorphism of $\mathcal L$ onto $\Lat T$ that is a homeomorphism.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal L$ is a complete lattice of closed subspaces of a separable real or complex Hilbert space $H\ne0$, and it is compact in the strong operator topology.
\item $\mathcal L$ is the lattice of all linear subspaces of $\R^n$, $n\ge1$, with the usual topology, that is, the topology of the corresponding orthogonal projections, or, more generally, the lattice of all linear subspaces of $\R^n$ that are invariant under a given set of real $n\times n$ matrices.
\item $\mathcal L$ is the lattice of all closed subgroups of a second countable locally compact group $G\ne\{1\}$ with the Chabauty topology, or, more generally, the lattice of all closed subgroups $A$ of $G$ with $\phi(A)\subseteq A$ for all $\phi$ in a given set of continuous endomorphisms of $G$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) As for $\Lat T$ we see that $\mathcal L$ is metrizable and that its order is closed. So $\mathcal L$ is a compact ordered lattice, and it contains the two elements $0$ and $H$. Only the ordered topological space $\mathcal L$ is used in Theorem~\ref{thm:main}, so $H$ may be real.

(b) This is a special case of~(a), because the set of all orthogonal projections on $\R^n$ is compact, and a projection $P$ projects onto an invariant subspace if and only if $AP=PAP$ for all given matrices $A$.

(c) We assume that locally compact groups are Hausdorff. With the topology that is generated by the sets $\{A:A\cap O\ne\emptyset\}$ with $O\subseteq G$ open and $\{A:A\cap K=\emptyset\}$ with $K\subseteq G$ compact, the set of all closed subsets of $G$ is a compact Hausdorff space \cite{Fel62}. It has a countable base because $G$ has one, so it is metrizable. The inclusion is a closed relation on it: if $x\in A\setminus B$ for closed sets $A$ and $B$, choose an open neighbourhood $O$ of $x$ whose closure $\bar O$ is compact and disjoint from $B$; then $A'\not\subseteq B'$ whenever $A'\cap O\ne\emptyset$ and $B'\cap\bar O=\emptyset$. If closed subgroups $A_j$ converge to $A$, then $A$ is the set of the limits of all convergent sequences $(x_j)$ with $x_j\in A_j$. Hence the subgroups in~(c) form a closed subset. On this subset, which contains $\{1\}$ and $G$, the topology is the Chabauty topology \cite{Cha50}. Any two of these subgroups $A$ and $B$ have the infimum $A\cap B$, and their supremum is the closure of the subgroup generated by $A\cup B$, which is again invariant.
\end{proof}

Part~(b) with $n=3$ answers a question in \cite[Section~12]{Tom26c}. If the given endomorphisms in~(c) are the inner automorphisms, we obtain the lattice of the closed normal subgroups of $G$. Some special cases of~(c) were known. If $G$ is countable and discrete, then the lattices in~(c) are algebraic with countably many compact elements (see Subsection~\ref{ss:subR}), and the result is contained in \cite[Theorem~A]{Tom26c}; the lattice of all closed subgroups of a second countable profinite group is an inverse limit of finite lattices as in \cite{YR26}. The lattice of all linear subspaces of $\R^n$, $n\ge2$, and the lattice of all closed subgroups of $\R^n$, $n\ge1$, are nonsplitting (Proposition~\ref{prop:split}). So in these cases $T$ can be chosen reflexive.

Let $G=\R$ in~(c). The closed subgroups of $\R$ are $0$, $\R$ and the groups $r\mathbb Z$ with $0<r<\infty$. With the Chabauty topology they form an arc, since $r\mathbb Z$ tends to $\R$ for $r\to0$ and to $0$ for $r\to\infty$. So there is a reflexive operator $T$ on $\ell^2$ whose nontrivial closed invariant subspaces form a family $(\HH_r)_{0<r<\infty}$ that depends continuously on $r$, such that $\HH_r\subseteq\HH_{r'}$ if and only if $r/r'$ is an integer. If $r/r'$ is irrational, then $\HH_r\cap\HH_{r'}=0$ and $\HH_r+\HH_{r'}$ is dense in $\ell^2$; so both lattice operations are discontinuous at every pair $(\HH_r,\HH_r)$. For $G=\R^2$ the space of the closed subgroups is homeomorphic to the $4$-sphere by a theorem of Pourezza and Hubbard \cite{PH79}. So there is a reflexive operator $T$ on $\ell^2$ such that $\Lat T$ is homeomorphic to the $4$-sphere and order isomorphic to the lattice of closed subgroups of $\R^2$.

By Theorem~\ref{thm:main} and a theorem of Rota all compact ordered lattices with at least two elements occur as intervals in the lattice of a single operator, the backward shift $U$ of infinite multiplicity: each of them is order isomorphic and homeomorphic to $\{N\in\Lat U:N\subseteq M\}$ for some $M\in\Lat U$; see Remark~\ref{rem:rota}. For the inverse limits of finite lattices described below a single reflexive quasinilpotent operator with this property was constructed by Yuan and Ren \cite[Theorem~7]{YR26}.

\subsection*{Function spaces}
Theorem~\ref{thm:main} has an analogue for Banach spaces of complex-valued functions, in which one operator serves for many spaces. For an integrable function $f$ on $[0,1]$ let $f^*$ be the decreasing rearrangement of $|f|$, that is, the decreasing right-continuous function on $(0,1)$ with the same distribution as $|f|$. A \emph{fully symmetric space} on $[0,1]$ is a Banach space $\mathcal R$ with $L^\infty[0,1]\subseteq\mathcal R\subseteq L^1[0,1]$, where the inclusions are continuous, and with the following property: if $g\in\mathcal R$, $f\in L^1[0,1]$ and $\int_0^tf^*\le\int_0^tg^*$ for $0<t<1$, then $f\in\mathcal R$ and $\|f\|_{\mathcal R}\le\|g\|_{\mathcal R}$. Examples are the spaces $L^p[0,1]$ with $1\le p\le\infty$, the Orlicz spaces, the Lorentz spaces $L^{p,q}[0,1]$ with $1<p<\infty$ and $1\le q\le\infty$ (for $q>p$ with a suitable equivalent norm), and all separable rearrangement invariant spaces; see \cite[Section~2.a]{LT79} and \cite[Chapter~II]{KPS82}.

Let $\mathcal R'$ be the space of all $w\in L^1[0,1]$ with $\|w\|_{\mathcal R'}=\sup\{\int_0^1|fw|:f\in\mathcal R,\ \|f\|_{\mathcal R}\le1\}<\infty$, and let $\sigma(\mathcal R,\mathcal R')$ be the weak topology on $\mathcal R$ that is given by the functionals $f\mapsto\int_0^1fw$ with $w\in\mathcal R'$. If $\mathcal R$ is separable, then these are all continuous linear functionals on $\mathcal R$ (see Subsection~\ref{ss:rearr}), and a subspace of $\mathcal R$ is closed for $\sigma(\mathcal R,\mathcal R')$ if and only if it is closed in the norm. For $\mathcal R=L^\infty[0,1]$ we have $\mathcal R'=L^1[0,1]$, and $\sigma(\mathcal R,\mathcal R')$ is the weak* topology.

For a bounded operator $T$ on a Banach space $\mathcal R$ let $\Lat T$ be the lattice of its closed invariant subspaces, with the topology of pointwise convergence of the functions $f\mapsto\dist(f,N)$, $N\in\Lat T$ (the Wijsman topology, see \cite{Bee93}). For Hilbert spaces this is the strong operator topology of the orthogonal projections, because $\|f\|^2-\dist(f,N)^2=\ip{P_Nf}f$ and because orthogonal projections that converge weakly to an orthogonal projection converge strongly.

\begin{theorem}\label{thm:fun}
Let $X$ be a compact ordered lattice with at least two elements. There are a bounded operator $T$ on $L^1[0,1]$ and closed subspaces $N_z$, $z\in X$, of $L^1[0,1]$ such that the following holds for every fully symmetric space $\mathcal R$ on $[0,1]$.
\begin{enumerate}[label=(\alph*)]
\item $T$ maps $\mathcal R$ into itself, and the restriction $T_{\mathcal R}$ of $T$ to $\mathcal R$ is a bounded quasinilpotent operator on $\mathcal R$.
\item The invariant subspaces of $T_{\mathcal R}$ that are closed for $\sigma(\mathcal R,\mathcal R')$ are exactly the spaces $N_z\cap\mathcal R$, $z\in X$.
\item We have $N_a\cap\mathcal R\subseteq N_b\cap\mathcal R$ if and only if $a\le b$, and if $a<b$, then $(N_b\cap\mathcal R)/(N_a\cap\mathcal R)$ is infinite-dimensional.
\item If $\mathcal R$ is separable, then $z\mapsto N_z\cap\mathcal R$ is a homeomorphism of $X$ onto $\Lat T_{\mathcal R}$.
\end{enumerate}
\end{theorem}

So there is one operator $T$ whose restrictions to all separable rearrangement invariant spaces on $[0,1]$, in particular to all spaces $L^p[0,1]$ with $1\le p<\infty$, have lattices of closed invariant subspaces that are order isomorphic and homeomorphic to $X$. In the dual spaces of these spaces, for example in $L^\infty[0,1]$, the weak* closed invariant subspaces of $T$ form a lattice that is order isomorphic to $X$; see Remark~\ref{rem:weakstar}. In $L^\infty[0,1]$ the weak* topology cannot be replaced by the norm: if $X=\{0,1\}$ and $0\ne v\in L^\infty[0,1]$, then the norm closed span of the functions $T^kv$, $k\ge0$, is an invariant subspace; it contains $v$ and is separable, so it is different from $0$ and $L^\infty[0,1]$.

Conversely, let $T$ be a bounded operator on a separable Banach space $\mathcal R\ne0$ such that $\Lat T$ is compact. The functions $f\mapsto\dist(f,N)$ are Lipschitz continuous with constant $1$ and hence determined by their values on a countable dense set, so the compact space $\Lat T$ is metrizable. If $N_j\to N$, $N'_j\to N'$ and $N_j\subseteq N'_j$, then $\dist(f,N')\le\lim\dist(f,N_j)=0$ for $f\in N$, so $N\subseteq N'$, and the order is closed. Hence $\Lat T$ is a compact ordered lattice with at least two elements, and Theorem~\ref{thm:fun} characterizes the compact lattices $\Lat T$ of operators on $\mathcal R$, for every separable fully symmetric space $\mathcal R$ on $[0,1]$.

Some cases of Theorem~\ref{thm:fun} were known. On Banach spaces operators without nontrivial closed invariant subspaces were first constructed by Enflo \cite{Enf87} and by Read \cite{Rea84}, who found examples also on $\ell^1$ \cite{Rea85}; constructions of this type give such operators on all separable Banach spaces with a complemented subspace isomorphic to $\ell^1$ \cite{GR14}, for example on $L^1[0,1]$. For single spaces $L^p[0,1]$ see also \cite{CoolRmal,MG26}. For the lattice with two elements Marshall \cite{Mar26} constructed one operator for all separable rearrangement invariant spaces, and the unpublished anonymous manuscript \cite{UT} (December 2026) contains the theorem for all fully symmetric spaces. Komorebi constructed a positive operator with this property, first for the spaces $L^p[0,1]$ \cite{Kom26a} and then for all fully symmetric spaces \cite{Kom26b}.

Now let $X$ be a finite lattice with at least two elements or, more generally, the lattice of ideals of a countable join-semilattice with a least element and at least two elements, or the dual of such a lattice. On all function spaces that are considered here the statement on the lattices for these $X$ is contained in two unpublished drafts from the repository of Liu and Guo, ``lp-join'' and ``interpolation-join'' \cite{LGd} (December 2026). The first one also contains, for the lattices of ideals themselves, the statement on the topology for the spaces $L^p[0,1]$ with $1\le p<\infty$, and both treat, in addition, analytic functions of the operator and Jordan blocks. The new step in Theorem~\ref{thm:fun} is the passage from these lattices to arbitrary compact ordered lattices, together with their topology. The drafts do not cover any connected lattice with more than one element together with its topology, because the topologies there are zero-dimensional. For $X=[0,1]$ the Volterra operator has the properties in Theorem~\ref{thm:fun}, by Titchmarsh's convolution theorem; for the spaces $L^p[0,1]$ with $1\le p<\infty$ this is classical.

The sequence spaces $\ell^p$, $p\ne2$, and $c_0$ are not covered by Theorem~\ref{thm:fun}. Lattices of ideals as above were realized by one matrix on all spaces $\ell^p$, $1\le p<\infty$, and on $c_0$ in \cite{LG26b}. We do not know which other compact ordered lattices occur on these spaces.

\subsection*{Relation to earlier work}
The question which complete lattices are isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$ is discussed in \cite{RR73}; for a long time only a few examples were known. Operators on $\ell^2$ without nontrivial closed invariant subspaces, that is, with $\Lat T=\{0,\ell^2\}$, were recently constructed in \cite{A5}, and for prescribed spectra in \cite{CoolRmal,NK26}. Liu and Guo \cite{LG26} developed the method of \cite{A5} further and proved that every finite lattice with at least two elements is isomorphic to $\Lat T$ for a quasinilpotent operator $T$ on $\ell^2$.

For infinite lattices the following cases of Theorem~\ref{thm:main} were known. The Volterra operator realizes $[0,1]$. Liu, Guo and Deng \cite{LG26b} realized, as ordered sets, all algebraic lattices with at least two elements and countably many compact elements; see Subsection~\ref{ss:subR} for the definitions. The unpublished draft ``countable-join'' \cite{LGd} contains this for quasinilpotent operators and together with the topology. Yuan and Ren \cite[Theorem~4]{YR26} realized, together with the topology and by quasinilpotent operators, the inverse limits of sequences of finite lattices with at least two elements whose connecting maps are order-preserving surjections that preserve $0$ and $1$; as topological spaces these limits are zero-dimensional. They also proved the statements on the commutant and on reducing subspaces for their operators. In addition they determined the lattices $\Lat\Alg\{\HH_a:a\in\mathsf S\}$ for countably many given sets $\mathsf S\subseteq X$ \cite[Theorems~4 and~6]{YR26}, and they showed that $T$ belongs to the norm closed algebra generated by $1$ and $f(T)$ for every nonconstant function $f$ that is holomorphic near $0$; we consider the first of these two properties only for nonsplitting sets, and not the second one.

In \cite[Theorem~A]{Tom26c} we realized all continuous lattices in the sense of Scott that have a countable basis and at least two elements, and hence also their duals; for the definitions see \cite{GHKLMS} and Subsection~\ref{ss:subR}. The \emph{Lawson topology} of such a lattice is compact and metrizable and the order is closed, so Theorem~\ref{thm:main} contains this result; see also the end of Subsection~\ref{ss:subR}. In \cite{Tom26d} we realized all Polish spaces, that is, separable completely metrizable spaces, with at least two points, with the smallest possible order; for a compact space $Z$ with points $o\ne\omega$ this is Theorem~\ref{thm:main} for the order on $Z$ in which $o$ is the least element, $\omega$ is the greatest element and any two other elements are incomparable.

Theorem~\ref{thm:main} also gives new examples of ordered sets of the form $\Lat T$. For $n\ge3$ the lattice of linear subspaces of $\R^n$ does not belong to any of these classes, not even as an ordered set; see Proposition~\ref{prop:Rn}. For $n=2$ it consists of $0$, $\R^2$ and pairwise incomparable elements, and it is covered by \cite{Tom26d}. For the lattice of closed subgroups of $\R$ the realization of the order is not new, but that of the topology is. As an ordered set it is isomorphic to an inverse limit as in \cite{YR26}, but with the Chabauty topology it is an arc, and neither this lattice nor its dual is a continuous lattice; see Remark~\ref{rem:subR} and Proposition~\ref{prop:two}.

A complete lattice is meet-continuous if $a\wedge\sup D=\sup_{d\in D}(a\wedge d)$ for all elements $a$ and all directed sets $D$, and a subset is join-dense if every element is the supremum of some of its elements. By \cite[Theorem~E and Corollary~F]{Tom26c} a meet-continuous lattice with a countable join-dense subset that is not continuous is not isomorphic to $\Lat T$ for any operator $T$ on a Banach space. An example is the lattice of open subsets of a second countable Hausdorff space that is not locally compact. By Theorem~\ref{thm:main} such a lattice does not have a compact metrizable topology for which the order is closed. Lattices of projections that are compact in the strong operator topology were studied by Wagner \cite{Wag87}.

\subsection*{The idea of the proof}
The operator $T$ is a limit of operators $S_n$ on finite-dimensional spaces $E_n$. The space $E_{n+1}$ contains many copies of $E_n$, and $x\in E_n$ is identified with the vector of $E_{n+1}$ that is distributed evenly over all these copies. The operator $S_{n+1}$ is close to the orthogonal sum of copies of $S_n$, but polynomials in $S_{n+1}$ can act on different copies almost like different operators, because $S_{n+1}$ is chosen such that some of its powers distinguish the copies. In \cite{A5}, where this idea first appeared, $x$ is distributed over two copies. It makes it possible to carry certain lower bounds from one space $E_n$ to all later ones and to show that there are no other invariant subspaces than the prescribed ones.

The ordered space $X$ is approximated by finite lattices $\mathcal L_n$. We choose countably many continuous increasing functions on $X$ that determine the order. For $z\in X$ we round the values of finitely many of these functions at $z$ and obtain an element $\langle z\rangle_t$ of $\mathcal L_n$, which also depends on a shift $t\in[0,1)$ of the grid that is used for the rounding. As in \cite{YR26} the space $E_n$ is the direct sum of blocks whose indices are the pairs $(i,j)$ of elements of $\mathcal L_n$ with $i\not\le j$, and these blocks are far from being orthogonal to each other. An element $a$ of $\mathcal L_n$ determines two subspaces of $E_n$: its \emph{lower space} is the sum of the blocks with $i\le a$, and its \emph{upper space} is the sum of the blocks with $a\not\le j$. The upper space must contain the lower one, so there is no block with $i\le a\le j$ for any $a$; this is the reason for the condition $i\not\le j$. The operator $S_n$ leaves every block invariant, and there it is similar to a single nilpotent Jordan block. The invariant subspace $\HH_z$ will be the limit of the lower spaces of the elements $\langle z\rangle_t$ as $n\to\infty$, and also the limit of their upper spaces.

If we used only one increasing map from $\mathcal L_{n+1}$ to $\mathcal L_n$ for every $n$, then $\Lat T$ would be order isomorphic and homeomorphic to an inverse limit of finite lattices as in \cite{YR26}. Such a limit is zero-dimensional, so this is not sufficient, for instance, if $X$ is connected. We therefore use many increasing maps $\varphi_\alpha:\mathcal L_{n+1}\to\mathcal L_n$. To every index $\alpha$ belong two copies of $E_n$ in $E_{n+1}$; two are needed, because the lower bounds mentioned above come from polynomials in $S_{n+1}$ that move vectors from the first of these copies to the second one. The index $\alpha$ determines a shift $t_\alpha$ and a scale. The blocks of $E_{n+1}$ are constructed such that on the sum of the copies of $E_n$ the projections onto the lower and onto the upper space of $L\in\mathcal L_{n+1}$ almost agree, and there they are close to the operator that acts on the copies with the index $\alpha$ as the projection onto the lower space of $\varphi_\alpha(L)$ (Lemma~\ref{lem:labels}). For every second $n$ we use the upper spaces of $\varphi_\alpha(L)$ instead of the lower ones. The lower spaces are convenient for intersections of invariant subspaces, and the upper spaces for sums.

Two properties of the maps $\varphi_\alpha$ are important; see Proposition~\ref{prop:step}. First, for every point $z$ the element $\varphi_\alpha(\langle z\rangle_t)$ is again an approximation of $z$, namely $\langle z\rangle_{t_\alpha}$, for all but a small proportion of the indices $\alpha$. This implies that the projections onto the lower spaces of $\langle z\rangle_t$ converge, and that the limits depend continuously on $z$. Second, let $L$ be an arbitrary element of $\mathcal L_{n+1}$, for instance the join of approximations of two points. Then $\varphi_\alpha(L)$ is, again for all but a small proportion of the indices $\alpha$, an approximation of a point $c$ of $X$ such that, up to small errors, $c\le z$ if $L\le\langle z\rangle_t$, and $c\ge z$ if $L\ge\langle z\rangle_t$. This implies that the joins and meets in the lattices $\mathcal L_n$ correspond, in the limit, to the joins and meets in $X$ and that there are no additional invariant subspaces.

The obvious choices for $c$, for instance the join of all points whose approximations lie below $L$, do not have the second property in general, since the joins and meets in $X$ need not be continuous. For instance, let $z_j\to z$ in $X$, where the points $z_j$ and $z$ are pairwise incomparable and $z_j\vee z=1$. For $L=\langle z\rangle_t$ and large $j$ we may have $\langle z_j\rangle_0\le L$, and then the join of all points whose approximations lie below $L$ is $1$. We therefore allow $c$ to depend on $\alpha$, namely on the scale, that is, on the accuracy with which the inequalities between points of $X$ are required. For given $L$ the point $c$ decreases, up to small errors, if the scale becomes coarser. So it changes substantially only at a number of scales that is bounded independently of $L$, and for all other scales and most shifts $\varphi_\alpha(L)$ is an approximation of $c$.

For the reflexivity we have to show that every operator $B$ that leaves all spaces $\HH_z$ invariant is a limit of polynomials in $T$. Yuan and Ren discovered that a space like $E_{n+1}$ can be enlarged such that a given subspace $F$, which is not related to the lattice, is almost invariant under the compressions of all these operators $B$. This requires that for every row index $i$ and every column index $j$ that occur in the construction there is a point $z\in X$ with $i\not\le\langle z\rangle_t$ and $\langle z\rangle_t\not\le j$. Here we use that $X$ is nonsplitting, together with the compactness of $X$. A suitable choice of four subspaces $F$ forces the compression of $B$ to $E_n$ to be close to an operator that commutes with $S_n$. In the limit this shows that $B$ commutes with $T$, and hence $B$ belongs to $\mathcal W(T)$.

For Theorem~\ref{thm:fun} we do not have projections as above that are bounded on all function spaces. Here $E_n$ consists of the functions on a finite measure space, and all operators are estimated in the norms of $L^1$ and of $L^\infty$ at the same time. The projections are replaced by operators that are close to the inclusion of $E_n$ in $E_{n+1}$ and map lower or upper spaces of one level into those of the next one. The subspace $N_z$ is defined by functionals, which are limits of elements of the annihilators of these spaces. These limits exist because $\varphi_\alpha(\langle z\rangle_t)$ lies between two approximations of $z$ for all indices $\alpha$, and not only for most of them. Pairs of vectors are replaced by pairs of functions whose decreasing rearrangements have an integrable product.

Section~\ref{sec:order} contains the part of the proof that concerns the space $X$. The finite-dimensional spaces and the ways to enlarge them are described in Section~\ref{sec:arrays}, and in Section~\ref{sec:join} we construct $E_{n+1}$ from $E_n$. The operator $T$ is defined in Section~\ref{sec:operator}. In Section~\ref{sec:spaces} we study the spaces $\HH_z$, and in Section~\ref{sec:excl} we show that there are no other invariant subspaces. The commutant and the reflexivity are treated in Section~\ref{sec:refl}. Section~\ref{sec:rem} contains examples and questions. Theorem~\ref{thm:fun} is proved in Sections~\ref{sec:fun} and~\ref{sec:funlat}, which use only Sections~\ref{sec:order}--\ref{sec:excl} and Appendix~\ref{app:lemmas}.

\subsection*{What is new, and credits}
The method goes back to \cite{A5}. The following table shows which parts are taken from Yuan and Ren \cite{YR26}, sometimes with modifications.
\begin{center}
\small
\begin{tabular}{ll}
\hline
here & in \cite{YR26}\\
\hline
arrays, lower and upper spaces (Section~\ref{sec:arrays}) & Section~3\\
Lemma~\ref{lem:witness} and Proposition~\ref{prop:force}, plan of the proofs & Lemmas~5.13 and~5.14\\
Lemma~\ref{lem:labels}, construction in the proof & Lemma~3.3\\
Lemma~\ref{lem:lift} & Lemma~3.1\\
Lemma~\ref{lem:four} & Lemma~3.2\\
Lemma~\ref{lem:many} & Lemma~5.2\\
Proposition~\ref{prop:next}: the space $E'$, (d), (e), (f) & Lemmas~5.3, 5.4 and~5.9\\
Proposition~\ref{prop:next}(a)--(c), for one map and $\Sigma=\{0\}$ & Lemma~5.4\\
Section~\ref{sec:operator}, the constants $c_n$ and $\beta_n$ & (5.15), (5.16) and (5.23)\\
Proposition~\ref{prop:Pz}(b)--(d) & Lemma~5.7\\
Lemma~\ref{lem:poly}, Propositions~\ref{prop:comm} and~\ref{prop:reducing} & Lemmas~5.5, 5.15 and~5.16\\
Theorem~\ref{thm:refl}(b), Corollary~\ref{cor:KS} & Lemma~2.1, Section~7\\
special cases of Theorem~\ref{thm:hull} and Corollary~\ref{cor:hull} & Theorems~4(2) and~6\\
\hline
\end{tabular}
\end{center}
For the graphs in Lemma~\ref{lem:four} see Subsection~\ref{ss:forced}. Liu and Guo \cite{LG26} proved Lemmas~\ref{lem:chain} and~\ref{lem:two}, and the three steps in the proof of Proposition~\ref{prop:pair} are theirs; for the recursion and the limit in Section~\ref{sec:operator} we use \cite[Sections~7 and~8]{LG26} and \cite[Section~5]{Tom26c}. Lemmas~\ref{lem:small} and~\ref{lem:nil} and the computation of the spectrum have their source in \cite{NK26}. Blocks whose elements have their two components in different blocks of the preceding space, so that projections onto blocks are averaged, were used in \cite[Section~4.1]{Tom26c} and \cite[Section~4.1]{Tom26d} for special classes of lattices.

In Sections~\ref{sec:fun} and~\ref{sec:funlat} the construction for Hilbert spaces is combined with methods of the manuscripts \cite{LGd,Kom26a,Kom26b,Mar26,UT} on function spaces. The following ideas are taken from them: to use the norms of $L^1$ and of $L^\infty$ at the same time; to add points of small measure in each step, which requires the factor $\frac1R$ in the proof of Lemma~\ref{lem:fchain}; the function $\psi$ with Lemma~\ref{lem:rearr}(a)--(c); and to measure the distances for both functions of a pair in $L^1$. The formulation of Theorem~\ref{thm:fun}(b) with $\sigma(\mathcal R,\mathcal R')$, the topology on $\Lat T_{\mathcal R}$, and corrected projections that are similar to the transposed operators of $\Psi_{z,n}$ and $\Phi_{z,n}$ occur in \cite{LGd}. These drafts already cover all finite lattices with at least two elements and the lattices of ideals of countable join-semilattices on the function spaces of Theorem~\ref{thm:fun}.

The following parts are new.
\begin{itemize}
\item Proposition~\ref{prop:step} on the approximation of $X$ by finite lattices with many increasing maps.
\item In the change of labels, a separate increasing map for each index $\alpha$ and the use of upper spaces; the averages over many copies in Section~\ref{sec:spaces}.
\item Lemma~\ref{lem:limits}, which replaces \cite[Lemma~7.1]{Tom26d}, Proposition~\ref{prop:lattice} and the first parts of the proofs of Proposition~\ref{prop:pair} and of Theorem~\ref{thm:main}. In \cite{YR26} the last step is a counting argument for zero-dimensional $X$ \cite[Lemma~5.10]{YR26}.
\item Proposition~\ref{prop:force}, Theorem~\ref{thm:hull} and Corollary~\ref{cor:hull} for lattices that are not inverse limits of finite lattices; for what was known in that case see the remarks after Theorem~\ref{thm:refl} and Corollary~\ref{cor:KS}.
\item As far as we know, Corollary~\ref{cor:ex}, apart from the special cases mentioned there, Propositions~\ref{prop:two} and~\ref{prop:Rn}, and Proposition~\ref{prop:split} except for part~(b), which is contained in \cite[Section~2]{YR26}.
\item In Theorem~\ref{thm:fun}, the passage from finite lattices and lattices of ideals of countable join-semilattices, which are covered by the drafts \cite{LGd}, to arbitrary compact ordered lattices, together with their topology. In the proof this concerns the property~\ref{p6} of the maps in Proposition~\ref{prop:step} and Lemma~\ref{lem:transfer}, which makes it possible to compare the subspaces that belong to nearby points of $X$.
\end{itemize}
The manuscripts \cite{A5,LGd,Kom26a,Kom26b,CoolRmal,LG26,LG26b,Mar26,MG26,NK26,UT,YR26} and the author's preprints \cite{Tom26c,Tom26d} have not been refereed. Everything that is used from these papers in the proofs of Theorems~\ref{thm:main}, \ref{thm:refl} and~\ref{thm:fun} and of the corollaries is proved here.

\subsection*{Conventions}
Operators are bounded and linear, Hilbert spaces are complex, except in Corollary~\ref{cor:ex} and in Section~\ref{sec:rem}, where also $\R^n$ occurs, and inner products are linear in the first variable; in Sections~\ref{sec:fun} and~\ref{sec:funlat} the symbol $\ip fg$ has another meaning. A map between ordered sets is called \emph{increasing} if it preserves the order $\le$. We write $\mathcal B(E)$ for the algebra of all operators on a Hilbert space $E$ and $P_M$ for the orthogonal projection onto a closed subspace $M$; the symbol $1$ also denotes identity operators. For a Hilbert space $F$ and a finite set $\mathcal A$ let $F^{\mathcal A}$ be the orthogonal sum of copies of $F$ indexed by $\mathcal A$. We write $\dot\sum$ for a direct sum of subspaces, whose summands need not be orthogonal. For a polynomial $q(z)=\sum_jc_jz^j$ let $|q|_1=\sum_jj|c_j|$. Telescoping the powers gives
\begin{equation}\label{eq:price}
\|q(S)-q(S')\|\le|q|_1\|S-S'\|\qquad(\|S\|,\|S'\|\le1).
\end{equation}

\section{Compact ordered lattices}\label{sec:order}

Let $X$ be a compact ordered lattice with at least two elements.

\subsection{Increasing functions}\label{ss:incr}
A subset $Y$ of $X$ is directed if it is nonempty and any two of its elements have an upper bound in $Y$. Then $Y$, regarded as a net, converges, and its limit is the supremum of $Y$. Indeed, if $c$ is a cluster point of this net, then $a\le c$ for all $a\in Y$, because the order is closed, and $c\le b$ for every upper bound $b$ of $Y$. Every nonempty subset of $X$ has the same upper bounds as the directed set of the suprema of its nonempty finite subsets. Hence it has a supremum. The same holds for infima, and $X$ is a complete lattice. Let $0$ and $1$ be its least and its greatest element.

For all $a,b\in X$ with $a\not\le b$ there is a continuous increasing function $\chi:X\to\R$ with $\chi(a)>\chi(b)$. This follows from two results of Nachbin \cite{Nac65}: compact spaces with a closed order are normally ordered, and for normally ordered spaces Urysohn's lemma holds with increasing functions; we apply it to the disjoint closed sets $\{x:x\ge a\}$ and $\{x:x\le b\}$. The set of all these pairs $(a,b)$ is an open subset of $X\times X$, and so it is a union of countably many compact sets. Since the sets $\{(a,b):\chi(a)>\chi(b)\}$ are open, countably many functions suffice for all these pairs. For each of these functions we have $\chi(0)<\chi(1)$, and we can normalize it. So there are continuous increasing functions $\chi_1,\chi_2,\ldots:X\to[0,1]$ with $\chi_i(0)=0$ and $\chi_i(1)=1$ such that
\begin{equation}\label{eq:chi}
a\le b\quad\Longleftrightarrow\quad\chi_i(a)\le\chi_i(b)\ \text{ for all }i\ge1 .
\end{equation}
We can also achieve that
\begin{equation}\label{eq:flat}
\text{every }\chi_i\text{ is constant in a neighbourhood of }0\text{ and in a neighbourhood of }1 .
\end{equation}
For this we replace the functions $\chi_i$ by the functions $g_m\circ\chi_i$, $i\ge1$, $m\ge3$, where $g_m:[0,1]\to[0,1]$ is $0$ on $[0,\frac1m]$, $1$ on $[1-\frac1m,1]$ and affine on $[\frac1m,1-\frac1m]$. If $\chi_i(a)>\chi_i(b)$, then $\chi_i(a)>\frac1m$ and $\chi_i(b)<1-\frac1m$ for all large $m$, and hence $g_m(\chi_i(a))>g_m(\chi_i(b))$; so~\eqref{eq:chi} remains true.

For $\varepsilon>0$ and $a,b\in X$ we write $a\preceq_\varepsilon b$ if $\chi_i(a)\le\chi_i(b)+\varepsilon$ for all $i\le1/\varepsilon$. If $a\le b$, then $a\preceq_\varepsilon b$ for all $\varepsilon>0$. If $a\preceq_\varepsilon b$ and $\varepsilon<\varepsilon'$, then $a\preceq_{\varepsilon'}b$. If $a\preceq_\varepsilon b$ and $b\preceq_{\varepsilon'}c$, then $a\preceq_{\varepsilon+\varepsilon'}c$. If $a_j\to a$, $b_j\to b$ and $a_j\preceq_{\varepsilon_j}b_j$ with $\varepsilon_j\to0$, then $a\le b$ by~\eqref{eq:chi}.

The joins and the meets in $X$ are in general not continuous. The following lemma serves as a substitute for their continuity.

\begin{lemma}[Interpolation]\label{lem:inter}
For every $\varepsilon'>0$ there is $\varepsilon\in(0,\varepsilon')$ with the following property. If $A,B\subseteq X$ are nonempty closed sets with $a\preceq_\varepsilon b$ for all $a\in A$ and $b\in B$, then there is $c\in X$ with $a\preceq_{\varepsilon'}c$ for all $a\in A$ and $c\preceq_{\varepsilon'}b$ for all $b\in B$.
\end{lemma}

\begin{proof}
Suppose that this is false for some $\varepsilon'$. Then there are numbers $\varepsilon_j\in(0,\varepsilon')$ with $\varepsilon_j\to0$ and closed sets $A_j,B_j$ that satisfy the assumption for $\varepsilon_j$ and for which there is no such $c$. The space of the nonempty closed subsets of $X$ with the Hausdorff metric is compact. Therefore we may assume that $A_j\to A$ and $B_j\to B$. Every $a\in A$ and every $b\in B$ are limits of elements $a_j\in A_j$ and $b_j\in B_j$, so $a\le b$. Let $c=\sup A$. Then $a\le c\le b$ for all $a\in A$ and $b\in B$. If $j$ is large, then every point of $A_j$ is so close to a point of $A$ that the values of $\chi_i$ at these two points differ by at most $\varepsilon'$ for all $i\le1/\varepsilon'$, and the same holds for $B_j$ and $B$. So $c$ has the required property for $A_j$ and $B_j$, a contradiction.
\end{proof}

If $\varepsilon$ has the property in the lemma, then so does every smaller positive number.

\subsection{Finite lattices}\label{ss:finite}
Let $k,N\ge1$ be integers. For $z\in X$ and $t\in[0,1)$ let
\[
\mathsf G_t(z)=\bigl(\lfloor N\chi_i(z)+t\rfloor\bigr)_{1\le i\le k}\in\{0,\dots,N\}^k .
\]
We use the coordinatewise order on $\{0,\dots,N\}^k$. Then $\mathsf G_t(z)$ is increasing in $z$ and in $t$, $\mathsf G_t(0)=(0,\dots,0)$ and $\mathsf G_t(1)=(N,\dots,N)$. Let $Q$ be the finite set of all $\mathsf G_t(z)$ with $z\in X$ and $0\le t<1$. For $C\subseteq Q$ let $C^\downarrow$ be the set of all $q\in Q$ with $q\le q'$ for all $q'\in C$, and let
\[
\mathcal L=\mathcal L(k,N)=\{C^\downarrow:C\subseteq Q\},
\]
ordered by inclusion. This is the MacNeille completion of $Q$. Since $\mathcal L$ is closed under intersections and contains $Q=\emptyset^\downarrow$, it is a finite lattice whose meets are intersections. Its least element is $\bot=\{(0,\dots,0)\}$, and its greatest element is $\top=Q$; they are different. For $z\in X$ and $0\le t<1$ let
\[
\langle z\rangle_t=\{q\in Q:q\le\mathsf G_t(z)\}\in\mathcal L .
\]
Hence $\langle z\rangle_t$ is increasing in $z$ and in $t$, $\langle0\rangle_t=\bot$ and $\langle1\rangle_t=\top$. For $L\in\mathcal L$ we have $L\le\langle z\rangle_t$ if and only if $q\le\mathsf G_t(z)$ for all $q\in L$, and $L\ge\langle z\rangle_t$ if and only if $\mathsf G_t(z)\in L$. We put
\begin{equation}\label{eq:zpm}
z^-=\langle z\rangle_0,\qquad z^+=\max_{0\le t<1}\langle z\rangle_t ;
\end{equation}
the maximum exists, since $\langle z\rangle_t$ is increasing in $t$ and $\mathcal L$ is finite.

\begin{proposition}\label{prop:step}
Let $k,N\ge1$ be integers, $\eta\in(0,1)$ and $\mathcal L=\mathcal L(k,N)$. There are integers $k',N'\ge1/\eta$, a nonempty finite set $\mathcal A$, numbers $t_\alpha\in[0,1)$, increasing maps $\varphi_\alpha:\mathcal L'\to\mathcal L$ with $\varphi_\alpha(\bot)=\bot$ and $\varphi_\alpha(\top)=\top$, where $\mathcal L'=\mathcal L(k',N')$, and elements $c_{L,\alpha}\in X$, for $\alpha\in\mathcal A$ and $L\in\mathcal L'$, with the following properties. Here $\langle z\rangle'_t\in\mathcal L'$ is defined like $\langle z\rangle_t$, with $k'$ and $N'$ instead of $k$ and $N$.
\begin{enumerate}[label=(P\arabic*)]
\item\label{p1} For $z\in X$ and $t\in[0,1)$ we have $\varphi_\alpha(\langle z\rangle'_t)=\langle z\rangle_{t_\alpha}$ for all but at most $\eta|\mathcal A|$ elements $\alpha$ of $\mathcal A$.
\item\label{p2} For $L\in\mathcal L'$ we have $\varphi_\alpha(L)=\langle c_{L,\alpha}\rangle_{t_\alpha}$ for all but at most $\eta|\mathcal A|$ elements $\alpha$ of $\mathcal A$.
\item\label{p3} Let $L\in\mathcal L'$, $z\in X$ and $t\in[0,1)$. If $L\le\langle z\rangle'_t$, then $c_{L,\alpha}\preceq_\eta z$ for all $\alpha$. If $L\ge\langle z\rangle'_t$, then $z\preceq_\eta c_{L,\alpha}$ for all $\alpha$.
\item\label{p4} $\varphi_\alpha(L)$ is the infimum of the elements $\langle c_{L_1,\alpha}\rangle_{t_\alpha}$ with $L_1\in\mathcal L'$ and $L_1\ge L$.
\item\label{p5} If $a,b\in X$, $s,t\in[0,1)$ and $\langle a\rangle'_s\le\langle b\rangle'_t$, then $a\preceq_\eta b$.
\item\label{p6} For $z\in X$, $t\in[0,1)$ and \emph{all} $\alpha\in\mathcal A$ we have $z^-\le\varphi_\alpha(\langle z\rangle'_t)\le z^+$.
\end{enumerate}
\end{proposition}

The property~\ref{p6} is used only in Section~\ref{sec:funlat}.

\begin{proof}
\emph{The parameters.} Let $u\ge1$ be an integer with $2k/u\le\eta/3$. Let $\delta\in(0,\eta]$ with $\delta\le1/(2k)$, $4kN\delta\le\eta/3$ and $4N\delta u<1$, and let $H\ge1$ be an integer with $2\delta^{-2}/H\le\eta/3$. By Lemma~\ref{lem:inter} we can choose successively numbers $\varepsilon_{H+2},\varepsilon_{H+1},\dots,\varepsilon_1>0$ with $\varepsilon_{H+2}\le\delta/2$ and $\varepsilon_r\le\varepsilon_{r+1}/2$ such that the property in the lemma holds for $\varepsilon'=\varepsilon_{r+1}$ and $\varepsilon=\varepsilon_r$, $1\le r\le H+1$. We call the numbers $\varepsilon_r$, and also their indices $r$, \emph{scales}. Let $k'\ge1/\varepsilon_1$ and $N'\ge2/\varepsilon_1$ be integers. So $k',N'\ge1/\eta$. Let $\mathcal A$ be the set of all pairs $\alpha=(r,t)$ with $r\in\{1,\dots,H\}$ and $t\in\{(j+\frac12)/u:0\le j<u\}$, and put $t_\alpha=t$ for $\alpha=(r,t)$.

\emph{The elements $c_{L,\alpha}$.} Let $\mathsf G'_t(z)$ and $Q'$ be defined like $\mathsf G_t(z)$ and $Q$, with $k'$ and $N'$ instead of $k$ and $N$. If $a,b\in X$ and $s,t\in[0,1)$ satisfy $\mathsf G'_s(a)\le\mathsf G'_t(b)$, then $N'\chi_i(a)+s-1<N'\chi_i(b)+t$ for $i\le k'$, so $\chi_i(a)<\chi_i(b)+2/N'$ and hence $a\preceq_{\varepsilon_1}b$. This proves~\ref{p5}, because $\langle a\rangle'_s\le\langle b\rangle'_t$ means that $\mathsf G'_s(a)\le\mathsf G'_t(b)$. For $q\in Q'$ we choose a point $z_q\in X$ with $q=\mathsf G'_t(z_q)$ for some $t$; for $q=(0,\dots,0)$ and $q=(N',\dots,N')$ we take $z_q=0$ and $z_q=1$, respectively. Hence for $q\in Q'$, $z\in X$ and $t\in[0,1)$
\begin{equation}\label{eq:zq}
q\le\mathsf G'_t(z)\ \Rightarrow\ z_q\preceq_{\varepsilon_1}z,\qquad q\ge\mathsf G'_t(z)\ \Rightarrow\ z\preceq_{\varepsilon_1}z_q .
\end{equation}
For $L\in\mathcal L'$ and $\varepsilon>0$ let $X^\varepsilon_L$ be the set of all $z\in X$ with $z_q\preceq_\varepsilon z$ for all $q\in L$. This set is closed and contains $1$. For $1\le r\le H+1$ we apply Lemma~\ref{lem:inter} to the sets $\{z_q:q\in L\}$ and $X^{\varepsilon_r}_L$ and obtain $c^r_L\in X$ with
\begin{equation}\label{eq:cr}
z_q\preceq_{\varepsilon_{r+1}}c^r_L\ \ (q\in L),\qquad c^r_L\preceq_{\varepsilon_{r+1}}z\ \ (z\in X^{\varepsilon_r}_L).
\end{equation}
We can take $c^r_\bot=0$ and $c^r_\top=1$, because $z_q=0$ for the only element $q$ of $\bot$ and $z_q=1$ for one element $q$ of $\top$. For $\alpha=(r,t)$ we put $c_{L,\alpha}=c^r_L$.

Let $L\in\mathcal L'$, $z\in X$ and $t\in[0,1)$. If $L\le\langle z\rangle'_t$, then $z\in X^{\varepsilon_1}_L\subseteq X^{\varepsilon_r}_L$ by~\eqref{eq:zq}. If $L\ge\langle z\rangle'_t$, then $q=\mathsf G'_t(z)$ belongs to $L$, and $z\preceq_{\varepsilon_1}z_q\preceq_{\varepsilon_{r+1}}c^r_L$. So~\eqref{eq:cr} gives
\begin{equation}\label{eq:cz}
L\le\langle z\rangle'_t\ \Rightarrow\ c^r_L\preceq_{\varepsilon_{r+1}}z,\qquad L\ge\langle z\rangle'_t\ \Rightarrow\ z\preceq_{2\varepsilon_{r+1}}c^r_L .
\end{equation}
Since $2\varepsilon_{r+1}\le\delta\le\eta$, this proves~\ref{p3}.

\emph{Stable scales.} Let $L\le L_1$ in $\mathcal L'$ and $1\le r\le H$. By~\eqref{eq:cr} for $L_1$ we have $z_q\preceq_{\varepsilon_{r+1}}c^r_{L_1}$ for all $q\in L$, that is, $c^r_{L_1}\in X^{\varepsilon_{r+1}}_L$. So~\eqref{eq:cr} for $L$ and $r+1$ gives
\begin{equation}\label{eq:down}
c^{r+1}_L\preceq_{\varepsilon_{r+2}}c^r_{L_1}\qquad(L\le L_1).
\end{equation}
We call $r\in\{1,\dots,H\}$ \emph{stable} for $L$ if $c^r_L\preceq_\delta c^{r+1}_L$. Since $\varepsilon_{r+2}\le\delta$, it follows from~\eqref{eq:down} that
\begin{equation}\label{eq:stable}
c^r_L\preceq_{2\delta}c^r_{L_1}\qquad(L\le L_1,\ r\text{ stable for }L).
\end{equation}
For every $L\in\mathcal L'$ at most $2\delta^{-2}$ of the numbers $r\in\{1,\dots,H\}$ are not stable for $L$. To see this, let $i\le1/\delta$; so $i\le1/\varepsilon_{r+2}$ for $1\le r\le H$. By~\eqref{eq:down} for $L_1=L$ we have $\chi_i(c^{r+1}_L)\le\chi_i(c^r_L)+\varepsilon_{r+2}$, and $\sum_r\varepsilon_{r+2}\le1$. Therefore the sum of the positive numbers among $\chi_i(c^r_L)-\chi_i(c^{r+1}_L)$, $1\le r\le H$, is at most $2$, and at most $2/\delta$ of them are greater than $\delta$. The claim follows, since there are at most $1/\delta$ such $i$.

\emph{Good shifts.} We call $t\in[0,1)$ \emph{good} for $c\in X$ if for all $i\le k$ the fractional part of $N\chi_i(c)+t$ is at least $2N\delta$. If $t$ is good for $c$ and $c\preceq_{2\delta}z$, then
\begin{equation}\label{eq:good}
\langle c\rangle_t\le\langle z\rangle_t ,
\end{equation}
because $N\chi_i(z)+t\ge N\chi_i(c)+t-2N\delta\ge\lfloor N\chi_i(c)+t\rfloor$ for $i\le k\le1/(2\delta)$. For every $c$ at most $k(2N\delta u+1)$ of the $u$ numbers $t=(j+\frac12)/u$ are not good for $c$.

\emph{The maps.} For $\alpha=(r,t)$ we define $\varphi_\alpha(L)$ as the infimum in~\ref{p4}. If $L$ becomes larger, then there are fewer elements in the infimum. So $\varphi_\alpha$ is increasing. Moreover, $\varphi_\alpha(\bot)\le\langle c^r_\bot\rangle_t=\langle0\rangle_t=\bot$ and $\varphi_\alpha(\top)=\langle1\rangle_t=\top$. Let $L\in\mathcal L'$ and $\alpha=(r,t)$. By~\eqref{eq:stable} and~\eqref{eq:good}
\begin{equation}\label{eq:phi}
\varphi_\alpha(L)=\langle c^r_L\rangle_t\quad\text{if }r\text{ is stable for }L\text{ and }t\text{ is good for }c^r_L .
\end{equation}
The number of the elements $\alpha$ that do not satisfy this condition is at most
\[
2\delta^{-2}u+Hk(2N\delta u+1)=\bigl(2\delta^{-2}/H+2kN\delta+k/u\bigr)|\mathcal A|\le\eta|\mathcal A| .
\]
This proves~\ref{p2}.

Now let $L=\langle z\rangle'_s$ with $z\in X$ and $s\in[0,1)$, and let $\alpha=(r,t)$ satisfy the condition in~\eqref{eq:phi}. Suppose that $t$ is also good for $z$. By~\eqref{eq:cz} we have $c^r_L\preceq_{2\delta}z$ and $z\preceq_{2\delta}c^r_L$, so~\eqref{eq:good} gives $\langle z\rangle_t=\langle c^r_L\rangle_t=\varphi_\alpha(L)$. The number of the elements $\alpha$ for which one of these conditions is not satisfied is at most $(2\delta^{-2}/H+4kN\delta+2k/u)|\mathcal A|\le\eta|\mathcal A|$. This proves~\ref{p1}.

Finally let $L=\langle z\rangle'_s$ and let $\alpha=(r,t)$ be arbitrary. For $i\le k$ we have $i\le1/\delta$, and so~\eqref{eq:cz} and $t\le1-\frac1{2u}$ give
\[
N\chi_i(c^r_L)+t\le N\chi_i(z)+N\delta+1-\tfrac1{2u}<N\chi_i(z)+1 .
\]
So $\lfloor N\chi_i(c^r_L)+t\rfloor$ is at most the largest integer that is less than $N\chi_i(z)+1$, and this is $\lfloor N\chi_i(z)+t'\rfloor$ for all $t'<1$ that are sufficiently close to $1$. Hence $\varphi_\alpha(L)\le\langle c^r_L\rangle_t\le z^+$. If $L_1\ge L$, then $N\chi_i(c^r_{L_1})+t\ge N\chi_i(z)-N\delta+\frac1{2u}>N\chi_i(z)$ for $i\le k$ by~\eqref{eq:cz}, and so $\langle c^r_{L_1}\rangle_t\ge z^-$. Hence $\varphi_\alpha(L)\ge z^-$. This proves~\ref{p6}.
\end{proof}

\subsection{Nonsplitting sets}\label{ss:nonsplit}
The results of this subsection are needed only for the reflexivity. The first lemma is a uniform version of the condition that a set is nonsplitting. For inverse limits of finite lattices this lemma and Lemma~\ref{lem:control}(a) together play the role of \cite[Lemma~5.13]{YR26}.

\begin{lemma}\label{lem:witness}
Let $\mathfrak S$ be a nonempty compact set of nonempty closed subsets of $X$, for the Hausdorff metric, and suppose that all elements of $\mathfrak S$ are nonsplitting. Let $C_0,C_1\subseteq X$ be nonempty compact sets with $0\notin C_0$ and $1\notin C_1$. There is $\varepsilon>0$ such that for all $\mathsf S\in\mathfrak S$, $p\in C_0$ and $q\in C_1$ there is $z\in\mathsf S$ for which neither $p\preceq_\varepsilon z$ nor $z\preceq_\varepsilon q$.
\end{lemma}

\begin{proof}
Otherwise there are $\varepsilon_j\to0$, $\mathsf S_j\in\mathfrak S$, $p_j\in C_0$ and $q_j\in C_1$ such that $p_j\preceq_{\varepsilon_j}z$ or $z\preceq_{\varepsilon_j}q_j$ for every $z\in\mathsf S_j$. We may assume that $\mathsf S_j\to\mathsf S\in\mathfrak S$, $p_j\to p\in C_0$ and $q_j\to q\in C_1$. Every $z\in\mathsf S$ is a limit of elements of $\mathsf S_j$, so $p\le z$ or $z\le q$. Since $p>0$ and $q<1$, $\mathsf S$ is splitting, a contradiction.
\end{proof}

If $\varepsilon$ has the property in Lemma~\ref{lem:witness}, then so does every smaller positive number. For $\varepsilon\in(0,\frac12)$ let
\[
Z(\varepsilon)=\bigl\{z\in X:\ \chi_i(z)\ge\varepsilon\text{ for some }i\le1/\varepsilon\text{ and }\chi_i(z)\le1-\varepsilon\text{ for some }i\le1/\varepsilon\bigr\}.
\]
This is a compact set that does not contain $0$ and $1$. The points $z$ in Lemma~\ref{lem:witness} belong to it: if $p\preceq_\varepsilon z$ is false, then $\chi_i(z)<\chi_i(p)-\varepsilon\le1-\varepsilon$ for some $i\le1/\varepsilon$, and if $z\preceq_\varepsilon q$ is false, then $\chi_i(z)>\chi_i(q)+\varepsilon\ge\varepsilon$ for some $i\le1/\varepsilon$.

For $k\ge1$ let $C_0(k)$ be the closure of the set of all $c\in X$ with $\chi_i(c)>0$ for some $i\le k$, and let $C_1(k)$ be the closure of the set of all $c\in X$ with $\chi_i(c)<1$ for some $i\le k$. These sets are not empty, since $1\in C_0(k)$ and $0\in C_1(k)$, and by~\eqref{eq:flat} $0\notin C_0(k)$ and $1\notin C_1(k)$.

In the situation of Proposition~\ref{prop:step} let $C\subseteq X$. We say that $i\in\mathcal L'$ is \emph{controlled from below by $C$} if there is $p\in C$ such that $i\le\langle z\rangle'_t$ implies $p\preceq_\eta z$ for all $z\in X$ and $t\in[0,1)$, and that $j\in\mathcal L'$ is \emph{controlled from above by $C$} if there is $q\in C$ such that $\langle z\rangle'_t\le j$ implies $z\preceq_\eta q$ for all $z\in X$ and $t\in[0,1)$. In the next lemma $z^\pm\in\mathcal L'$ are defined by~\eqref{eq:zpm} for $\mathcal L'$.

\begin{lemma}\label{lem:control}
Consider the situation of Proposition~\ref{prop:step}.
\begin{enumerate}[label=(\alph*)]
\item If $\varphi_\alpha(i)\ne\bot$ for some $\alpha$, then $i$ is controlled from below by $C_0(k)$. If $\varphi_\alpha(j)\ne\top$ for some $\alpha$, then $j$ is controlled from above by $C_1(k)$.
\item For $z\in X$ the element $z^-$ is controlled from below by $\{z\}$ and $z^+$ is controlled from above by $\{z\}$. In particular $\top$ is controlled from below by $\{1\}$ and $\bot$ is controlled from above by $\{0\}$.
\item Let $\varepsilon\ge\eta$, let $i$ be controlled from below by $C_0$ and $j$ from above by $C_1$, with elements $p$ and $q$ as in the definition, and let $z\in X$ be such that neither $p\preceq_\varepsilon z$ nor $z\preceq_\varepsilon q$. Then $i\not\le z^+$ and $z^-\not\le j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $p=c_{i,\alpha}$. By~\ref{p4} $\bot\ne\varphi_\alpha(i)\le\langle p\rangle_{t_\alpha}$. Thus $\mathsf G_{t_\alpha}(p)\ne(0,\dots,0)$, and since $t_\alpha<1$, $\chi_l(p)>0$ for some $l\le k$. Hence $p\in C_0(k)$, and~\ref{p3} shows that $i$ is controlled from below by $C_0(k)$. If $\varphi_\alpha(j)\ne\top$, then by~\ref{p4} there is $L_1\ge j$ with $\langle q\rangle_{t_\alpha}\ne\top$ for $q=c_{L_1,\alpha}$. So $\chi_l(q)<1$ for some $l\le k$, and $q\in C_1(k)$. If $\langle z\rangle'_t\le j$, then $\langle z\rangle'_t\le L_1$ and $z\preceq_\eta q$ by~\ref{p3}.

(b) follows from~\ref{p5}, since $z^-=\langle z\rangle'_0$ and $z^+=\langle z\rangle'_s$ for some $s$, and since $\top=1^-$ and $\bot=0^+$.

(c) If $i\le z^+=\langle z\rangle'_s$, then $p\preceq_\eta z$ and hence $p\preceq_\varepsilon z$. If $z^-\le j$, then $z\preceq_\eta q$ and hence $z\preceq_\varepsilon q$.
\end{proof}

\section{Arrays}\label{sec:arrays}

In this section we describe the finite-dimensional spaces that occur in the construction and two ways to enlarge them, the change of labels and the lift. The spaces are decomposed into blocks whose indices are pairs of elements of a finite lattice. Yuan and Ren \cite{YR26} introduced the arrays, the lift in Subsection~\ref{ss:lift} and the construction in the proof of Lemma~\ref{lem:labels}, see \cite[Lemma~3.3]{YR26}. There one increasing map and lower spaces are used; here we need a family of maps, one for each copy of the given space, and lower or upper spaces. The lift is needed only for the reflexivity.

\subsection{Arrays over a finite lattice}
Let $\mathcal L$ be a finite lattice with $\bot\ne\top$, and let
\[
\Omega(\mathcal L)=\{(i,j)\in\mathcal L\times\mathcal L:i\not\le j\}.
\]
An \emph{array over $\mathcal L$} is a finite-dimensional Hilbert space $Y$ with a decomposition $Y=\dot\sum_{(i,j)\in\Omega(\mathcal L)}Y_{ij}$ into a direct sum of subspaces, which need not be orthogonal to each other; some of them may be $0$. The elements of $\mathcal L$ that index the rows and columns are also called \emph{labels}. We call $Y_{ij}$ the \emph{block} with the index $(i,j)$, and we say that the row $i$ occurs in $Y$ if $Y_{ij}\ne0$ for some $j$, and that the column $j$ occurs in $Y$ if $Y_{ij}\ne0$ for some $i$. For $a\in\mathcal L$ let
\[
Y_-[a]=\dot{\sum_{i\le a}}\,Y_{ij},\qquad Y_+[a]=\dot{\sum_{a\not\le j}}\,Y_{ij}.
\]
If $i\le a$ and $i\not\le j$, then $a\not\le j$. Hence $Y_-[a]\subseteq Y_+[a]$. Both spaces increase with $a$, they are $0$ for $a=\bot$ and $Y$ for $a=\top$. We call $Y_-[a]$ the \emph{lower} and $Y_+[a]$ the \emph{upper space} of $a$. Let $\mathsf R_i$ be the projection of $Y$ onto the sum of the blocks in the row $i$, and $\mathsf C_j$ the projection onto the sum of the blocks in the column $j$, both along the sum of all other blocks. Then $\sum_i\mathsf R_i=\sum_j\mathsf C_j=1$, and $\mathsf C_j\mathsf R_i=\mathsf R_i\mathsf C_j$ is the projection onto $Y_{ij}$ if $i\not\le j$, and $0$ if $i\le j$.

Let $Y$ and $\tilde Y$ be arrays over the same lattice $\mathcal L$. We say that an isometry $U:Y\to\tilde Y$ is \emph{compatible} if
\begin{equation}\label{eq:compat}
UY_-[a]\subseteq\tilde Y_-[a]\quad\text{and}\quad U^*\tilde Y_+[a]\subseteq Y_+[a]\qquad(a\in\mathcal L).
\end{equation}
The second condition means that $U(Y\ominus Y_+[a])\subseteq\tilde Y\ominus\tilde Y_+[a]$. Products of compatible isometries are compatible. If $U$ is compatible and $B\in\mathcal B(\tilde Y)$ maps $\tilde Y_-[a]$ into $\tilde Y_+[b]$, then
\begin{equation}\label{eq:testdown}
U^*BU\,Y_-[a]\subseteq Y_+[b].
\end{equation}

\subsection{Typed modules}\label{ss:typed}
Later we shall have a space $E^{\mathcal A}$ that consists of copies of a space $E$, and polynomials in the operator of the next level will act on different copies of $E$, and on different blocks of the same copy, approximately like different polynomials. Therefore we record for every direct summand $\C[z]/(z^d)$ of the spaces below from which block of which copy it comes; this is its type. All enlargements below respect the types, and the summands that are added carry a norm for which the multiplication by $z$, and by families of polynomials divisible by $z^2$ with bounded coefficients, has a small norm.

Let $d\ge3$, let $\mathbb D=\C[z]/(z^d)$, and let $\mathcal T$ be a nonempty finite set, whose elements we call \emph{types}. Let $\mathfrak M=\mathbb D^{\mathcal T}$ be the algebra of all families $g=(g_\tau)_{\tau\in\mathcal T}$ of elements of $\mathbb D$, and let $\mathfrak J$ be the ideal of all families $g$ with $g_\tau\in z^2\mathbb D$ for all $\tau$. We also write $z$ for the family with the constant value $z$. A \emph{typed module} is a finite-dimensional space $Y$ that is a direct sum of subspaces, called \emph{copies}, each of which is identified with $\mathbb D$ and has a type $\tau\in\mathcal T$; the algebra $\mathfrak M$ acts on $Y$ such that $g$ acts on a copy of type $\tau$ as the multiplication by $g_\tau$. Submodules are subspaces that are invariant under $\mathfrak M$, and homomorphisms are linear maps that commute with the action of $\mathfrak M$. A submodule need not be a typed module; an example is $z\mathbb D\subset\mathbb D$.

Let $0<h<1$. An \emph{$h$-space} is a typed module with a Hilbert norm for which the copies are orthogonal to each other, and in each copy the elements $z^l$, $0\le l<d$, are orthogonal with $\|z^l\|=h^l$. Every typed module has such a norm. On an $h$-space the multiplication by $z^l$ has norm at most $h^l$. Hence
\begin{equation}\label{eq:hspace}
\|z\|\le h\qquad\text{and}\qquad\|g\|\le\frac{c_0h^2}{1-h}
\end{equation}
if $g\in\mathfrak J$ and all coefficients of all $g_\tau$ have modulus at most $c_0$.

A \emph{typed array} is an array $Y$ that is also a typed module and whose blocks are submodules. Then all $\mathsf R_i$ and $\mathsf C_j$ are homomorphisms.

\subsection{Change of labels}\label{ss:labels}
A \emph{level} over $\mathcal L$ is an array $E$ over $\mathcal L$ with an operator $S$ on $E$ such that $\|S\|<1$, all blocks have the same dimension $d\ge3$, and $SE_{ij}\subseteq E_{ij}$ and $S|_{E_{ij}}$ is nilpotent and cyclic for every $(i,j)\in\Omega(\mathcal L)$. Let $(E,S)$ be a level over $\mathcal L$ and $\mathcal A$ a nonempty finite set. For every block we choose a cyclic vector $e_{ij}$ of $S|_{E_{ij}}$, and we identify $E_{ij}$ with $\mathbb D$ such that $S^le_{ij}$ corresponds to $z^l$. So $E^{\mathcal A}$ is a typed module with the set of types $\mathcal T=\mathcal A\times\Omega(\mathcal L)$, in which every type occurs exactly once, and $z$ acts on it as the orthogonal sum of copies of $S$.

\begin{lemma}\label{lem:labels}
Let $\mathcal L'$ be a finite lattice with $\bot\ne\top$, let $\varphi_\alpha:\mathcal L'\to\mathcal L$, $\alpha\in\mathcal A$, be increasing maps with $\varphi_\alpha(\bot)=\bot$ and $\varphi_\alpha(\top)=\top$, let $s\in\{-,+\}$ and $0<\varrho,h<1$. There is a typed array $Y$ over $\mathcal L'$ that is, as a Hilbert space and as a module, the orthogonal sum of $E^{\mathcal A}$ and an $h$-space, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item Let $L\in\mathcal L'$ and $v=(v_\alpha)\in E^{\mathcal A}$, and let $v'=(P_{E_s[\varphi_\alpha(L)]}v_\alpha)_\alpha$. Then
\[
\dist(v',Y_-[L])\le\varrho\|v\|\quad\text{and}\quad\dist(v-v',Y\ominus Y_+[L])\le\varrho\|v\| .
\]
\item If the row $i$ occurs in $Y$, then $\varphi_\alpha(i)\ne\bot$ for some $\alpha$. If the column $j$ occurs in $Y$, then $\varphi_\alpha(j)\ne\top$ for some $\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $E=\dot\sum_{m\in\mathcal M}E_{(m)}$, where for $s=-$ the spaces $E_{(m)}$ are the sums of the blocks in one row $m\ne\bot$, and for $s=+$ they are the sums of the blocks in one column $m\ne\top$. Let $\mathcal U_m=\{a\in\mathcal L:m\le a\}$ if $s=-$, and $\mathcal U_m=\{a\in\mathcal L:a\not\le m\}$ if $s=+$. In both cases
\begin{equation}\label{eq:pieces}
E_s[a]=\dot{\sum_{m:\,a\in\mathcal U_m}}E_{(m)} ,
\end{equation}
and $\mathcal U_m$ is an upper set that contains $\top$ and does not contain $\bot$. For $\alpha\in\mathcal A$ and $m\in\mathcal M$ let $\mathcal B^1_{\alpha,m}=\{a\in\mathcal L':\varphi_\alpha(a)\in\mathcal U_m\}$ and $\mathcal B^0_{\alpha,m}=\mathcal L'\setminus\mathcal B^1_{\alpha,m}$. Since $\varphi_\alpha$ is increasing, $\mathcal B^1_{\alpha,m}$ is an upper set; it contains $\top$, and $\bot\in\mathcal B^0_{\alpha,m}$. So
\begin{equation}\label{eq:updown}
a\not\le b\qquad(a\in\mathcal B^1_{\alpha,m},\ b\in\mathcal B^0_{\alpha,m}).
\end{equation}

Let $E_{(\alpha,m)}\subseteq E^{\mathcal A}$ be the space $E_{(m)}$ in the copy of $E$ with the index $\alpha$. For every $(\alpha,m)$ and every pair $(a,b)\in\mathcal B^1_{\alpha,m}\times\mathcal B^0_{\alpha,m}$ with $(a,b)\ne(\top,\bot)$ we take a copy of the module $E_{(\alpha,m)}$ with a norm for which it is an $h$-space; for $x\in E_{(\alpha,m)}$ let $[x]_{ab}$ be the corresponding element of this copy, and let $[x]_{\top\bot}=x$. Let $Y$ be the orthogonal sum of $E^{\mathcal A}$ and of all these copies. Let $0<t\le1$. For $x\in E_{(\alpha,m)}$, $a\in\mathcal B^1_{\alpha,m}$ and $b\in\mathcal B^0_{\alpha,m}$ let
\[
e_{ab}(x)=[x]_{\top b}+t[x]_{ab}\ \ (a\ne\top),\qquad e_{\top b}(x)=[x]_{\top b},
\]
\[
y_{ab}(x)=\tfrac1te_{ab}(x)\ \ (b\ne\bot),\qquad y_{a\bot}(x)=e_{a\bot}(x)-\tfrac1t\sum_{b\in\mathcal B^0_{\alpha,m}\setminus\{\bot\}}e_{ab}(x).
\]
Then
\begin{equation}\label{eq:sumy}
\sum_{b\in\mathcal B^0_{\alpha,m}}y_{ab}(x)=e_{a\bot}(x)=\begin{cases}x+t[x]_{a\bot}&(a\ne\top),\\x&(a=\top).\end{cases}
\end{equation}
For $(a,b)\in\Omega(\mathcal L')$ let $Y_{ab}$ be the sum of the spaces $\{y_{ab}(x):x\in E_{(\alpha,m)}\}$ over all $(\alpha,m)$ with $a\in\mathcal B^1_{\alpha,m}$ and $b\in\mathcal B^0_{\alpha,m}$. By~\eqref{eq:updown} all vectors $y_{ab}(x)$ belong to some of these spaces. For fixed $(\alpha,m)$ the elements $[x]_{ab}$ can be computed from the elements $e_{ab}(x)$, and these from the elements $y_{ab}(x)$. Hence the spaces $Y_{ab}$ span $Y$, and comparing the dimensions we see that $Y=\dot\sum Y_{ab}$. Thus $Y$ is a typed array over $\mathcal L'$.

(b) If the row $i$ occurs in $Y$, then $i\in\mathcal B^1_{\alpha,m}$ for some $(\alpha,m)$, so $\varphi_\alpha(i)\in\mathcal U_m$ and $\varphi_\alpha(i)\ne\bot$. If the column $j$ occurs, then $\varphi_\alpha(j)\notin\mathcal U_m$ for some $(\alpha,m)$, and $\varphi_\alpha(j)\ne\top$.

(a) Let $C$ denote constants that do not depend on $t$ and $v$. By~\eqref{eq:pieces} the vector $v'$ is a sum of vectors $x_{\alpha,m}\in E_{(\alpha,m)}$ with $\varphi_\alpha(L)\in\mathcal U_m$, that is, $L\in\mathcal B^1_{\alpha,m}$, and $\|x_{\alpha,m}\|\le C\|v\|$. By~\eqref{eq:sumy} the vector $e_{L\bot}(x_{\alpha,m})$ belongs to blocks in the row $L$ and hence to $Y_-[L]$, and its distance from $x_{\alpha,m}$ is at most $Ct\|v\|$. This gives the first inequality if $t$ is small.

Let $w=v-v'$, and let $f(y)=\ip yw$ for $y\in Y$. If $L=\bot$, then $Y_+[L]=0$ and there is nothing to prove. Let $L\ne\bot$. The functional $f$ vanishes on the orthogonal complement of $E^{\mathcal A}$ and on $E_{(\alpha,m)}$ whenever $L\in\mathcal B^1_{\alpha,m}$. We define a linear functional $\tilde f$ on $Y$ as follows. On the elements $[x]_{ab}$ with $x\in E_{(\alpha,m)}$ it is $0$ if $L\in\mathcal B^1_{\alpha,m}$. If $L\in\mathcal B^0_{\alpha,m}$, let $\tilde f(x)=f(x)$, $\tilde f([x]_{\top L})=tf(x)$ and $\tilde f([x]_{ab})=0$ for all other $(a,b)$. Then $\|\tilde f-f\|\le Ct\|w\|$. We claim that $\tilde f$ vanishes on $Y_+[L]$. Since $L\le L$, the column $L$ does not occur in $Y_+[L]$, so it suffices to show that $\tilde f(y_{ab}(x))=0$ for $b\ne L$. This is clear if $x\in E_{(\alpha,m)}$ and $L\in\mathcal B^1_{\alpha,m}$. Let $L\in\mathcal B^0_{\alpha,m}$. For all $a$ we have $\tilde f(e_{ab}(x))=\tilde f([x]_{\top b})$, and this is $f(x)$ for $b=\bot$, $tf(x)$ for $b=L$ and $0$ for all other $b$. Therefore $\tilde f(y_{ab}(x))=0$ for $b\ne\bot,L$, and $\tilde f(y_{a\bot}(x))=f(x)-\frac1ttf(x)=0$. Hence there is a vector $\tilde w\in Y\ominus Y_+[L]$ with $\|\tilde w-w\|\le Ct\|w\|$. This gives the second inequality if $t$ is small.
\end{proof}

\subsection{The lift}\label{ss:lift}
Let $Y$ be a typed array over $\mathcal L'$. The next lemma is a variant of \cite[Lemma~3.1]{YR26}, with the same proof; the pair $(a^f_{ij},b^f_{ij})$ takes the place of a single element $a_{ij}$ there, and several maps $f$ are treated at once. It says that $Y$ can be enlarged such that a given submodule $F$ is almost invariant under the compressions of all operators that map certain lower spaces into certain upper spaces.

\begin{lemma}\label{lem:lift}
Let $F\subseteq Y$ be a submodule that is isomorphic to a typed module, let $I$ and $J$ be the sets of the rows and of the columns that occur in $Y$, and let $0<\gamma,h<1$. Let $\Phi$ be a nonempty finite set of maps $f:I\times J\to\mathcal L'\times\mathcal L'$, $f(i,j)=(a^f_{ij},b^f_{ij})$, such that
\begin{equation}\label{eq:witness}
i\not\le b^f_{ij},\qquad a^f_{ij}\not\le j\qquad(f\in\Phi,\ i\in I,\ j\in J).
\end{equation}
There is a typed array $\tilde Y$ over $\mathcal L'$ that is, as a Hilbert space and as a module, the orthogonal sum of $Y$ and an $h$-space, such that the inclusion $Y\subseteq\tilde Y$ is compatible and the following holds.
\begin{enumerate}[label=(\alph*)]
\item If $B\in\mathcal B(\tilde Y)$, $\|B\|\le1$, and if there is $f\in\Phi$ with $B\tilde Y_-[a^f_{ij}]\subseteq\tilde Y_+[b^f_{ij}]$ for all $(i,j)\in I\times J$, then $\dist(P_YBx,F)\le\gamma\|x\|$ for all $x\in F$.
\item Every row that occurs in $\tilde Y$ belongs to $I$ or is one of the elements $a^f_{ij}$, and every column that occurs in $\tilde Y$ belongs to $J$ or is one of the elements $b^f_{ij}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $\hat I=I\times\Phi$ and, for $\hat\imath=(i,f)\in\hat I$, $\mathsf R_{\hat\imath}=\mathsf R_i$, $a_{\hat\imath j}=a^f_{ij}$ and $b_{\hat\imath j}=b^f_{ij}$. Fix $\hat\imath_0\in\hat I$ and $j_0\in J$. We choose norms $|\cdot|$ on $F$ and on $Y$ for which these modules are $h$-spaces. Let $\tilde Y$ be the space of all families
\[
w=\bigl(\nu,\pi,(\kappa_{\hat\imath})_{\hat\imath\ne\hat\imath_0},(\theta_{\hat\imath j})_{j\ne j_0},(g_{\hat\imath j})\bigr),\qquad\nu\in Y,\ \pi,\kappa_{\hat\imath},\theta_{\hat\imath j}\in F,\ g_{\hat\imath j}\in Y,
\]
where $\hat\imath\in\hat I$ and $j\in J$, with $\|w\|^2=\|\nu\|^2+|\pi|^2+\sum|\kappa_{\hat\imath}|^2+\sum|\theta_{\hat\imath j}|^2+\sum|g_{\hat\imath j}|^2$. We identify $\nu\in Y$ with the family whose other entries are $0$. Let $0<t\le1$ and $\theta_{\hat\imath j_0}=0$. We regard the entries of $w$ and the following expressions as homomorphisms from $\tilde Y$ to $F$ or to $Y$:
\begin{gather*}
\sigma_{\hat\imath}=t^{-2}\kappa_{\hat\imath}\ \ (\hat\imath\ne\hat\imath_0),\qquad\sigma_{\hat\imath_0}=t^{-1}\pi-\sum_{\hat\imath\ne\hat\imath_0}\sigma_{\hat\imath},\qquad u_{\hat\imath j}=\sigma_{\hat\imath}+t\theta_{\hat\imath j},\\
\omega=\nu-\sum_{\hat\imath,j}\mathsf C_ju_{\hat\imath j},\qquad v_{\hat\imath j}=\mathsf R_{\hat\imath}\omega+t^2g_{\hat\imath j}.
\end{gather*}
The map $w\mapsto(\omega,(u_{\hat\imath j}),(v_{\hat\imath j}))$ is a bijection of $\tilde Y$ onto $Y\oplus F^{\hat I\times J}\oplus Y^{\hat I\times J}$, because
\begin{equation}\label{eq:back}
\begin{gathered}
\sigma_{\hat\imath}=u_{\hat\imath j_0},\quad\kappa_{\hat\imath}=t^2\sigma_{\hat\imath},\quad\pi=t\sum_{\hat\imath}\sigma_{\hat\imath},\quad\theta_{\hat\imath j}=t^{-1}(u_{\hat\imath j}-\sigma_{\hat\imath}),\\
\nu=\omega+\sum_{\hat\imath,j}\mathsf C_ju_{\hat\imath j},\quad g_{\hat\imath j}=t^{-2}(v_{\hat\imath j}-\mathsf R_{\hat\imath}\omega).
\end{gathered}
\end{equation}
Since $\sum_{j\in J}\mathsf C_j=1$ on $Y$, we also have
\begin{equation}\label{eq:omega}
\omega=\nu-t^{-1}\pi-t\sum_{\hat\imath,j}\mathsf C_j\theta_{\hat\imath j}.
\end{equation}
In $Y\oplus F^{\hat I\times J}\oplus Y^{\hat I\times J}$ let the summands $F$ and $Y$ with the index $(\hat\imath,j)$, where $\hat\imath=(i,f)$, belong to the blocks with the indices $(a_{\hat\imath j},j)$ and $(i,b_{\hat\imath j})$, respectively. That is, for $(p,q)\in\Omega(\mathcal L')$ let $\tilde Y_{pq}$ be the set of all $w\in\tilde Y$ such that $\omega(w)\in Y_{pq}$, $u_{\hat\imath j}(w)=0$ if $(a_{\hat\imath j},j)\ne(p,q)$, and $v_{\hat\imath j}(w)=0$ if $(i,b_{\hat\imath j})\ne(p,q)$. By~\eqref{eq:witness} the pairs $(a_{\hat\imath j},j)$ and $(i,b_{\hat\imath j})$ belong to $\Omega(\mathcal L')$. Since the bijection above is an isomorphism of modules, $\tilde Y$ is a typed array over $\mathcal L'$, and~(b) is clear.

\emph{The inclusion is compatible.} Let $y\in Y_-[a]$. For $w=y$ we have $\omega=y$, $u_{\hat\imath j}=0$ and $v_{\hat\imath j}=\mathsf R_{\hat\imath}y$, and $\mathsf R_iy\ne0$ only if $i\le a$. So $y\in\tilde Y_-[a]$. Let $w\in\tilde Y_+[a]$. Then $\omega(w)\in Y_+[a]$, and $u_{\hat\imath j}(w)\ne0$ only if $a\not\le j$. Hence $P_Yw=\nu(w)=\omega(w)+\sum\mathsf C_ju_{\hat\imath j}(w)\in Y_+[a]$.

\emph{Proof of}~(a). Let $C$ denote constants that do not depend on $t$, $B$ and $x$. Let $x\in F$. For $(\hat\imath,j)\in\hat I\times J$ let $x_{\hat\imath j}\in\tilde Y$ be the vector for which $u_{\hat\imath j}=x$ and $\omega$, all other $u_{\hat\imath'j'}$ and all $v_{\hat\imath'j'}$ are $0$. By~\eqref{eq:back} $\|x_{\hat\imath j}\|\le Ct^{-1}\|x\|$. For $\zeta_{\hat\imath}=\sum_{j\in J}x_{\hat\imath j}$ we have $\sigma_{\hat\imath}=u_{\hat\imath j}=x$ for all $j$, and~\eqref{eq:back} shows that the entries of $\zeta_{\hat\imath}$ are
\[
\nu=\sum_j\mathsf C_jx=x,\quad\pi=tx,\quad\kappa_{\hat\imath}=t^2x\text{ if }\hat\imath\ne\hat\imath_0,\quad\text{and all others are }0 .
\]
Hence with $\zeta=\zeta_{\hat\imath_0}$
\begin{equation}\label{eq:zeta}
\|\zeta-x\|\le Ct\|x\|,\qquad\|\zeta_{\hat\imath}-\zeta\|\le Ct^2\|x\|\quad(\hat\imath\in\hat I).
\end{equation}
Let $B$ and $f$ be as in~(a), let $i\in I$ and $\hat\imath=(i,f)$. The vector $x_{\hat\imath j}$ belongs to the block with the index $(a_{\hat\imath j},j)$ and hence to $\tilde Y_-[a_{\hat\imath j}]$. So $Bx_{\hat\imath j}\in\tilde Y_+[b_{\hat\imath j}]$. The column $b_{\hat\imath j}$ does not occur in this space, and therefore $v_{\hat\imath j}(Bx_{\hat\imath j})=0$. Hence
\[
\|\mathsf R_i\omega(Bx_{\hat\imath j})\|=t^2\|g_{\hat\imath j}(Bx_{\hat\imath j})\|\le Ct^2\|x_{\hat\imath j}\|\le Ct\|x\| ,
\]
and summation over $j$ gives $\|\mathsf R_i\omega(B\zeta_{\hat\imath})\|\le Ct\|x\|$. By~\eqref{eq:omega} $\|\omega\|\le Ct^{-1}$. So~\eqref{eq:zeta} implies $\|\mathsf R_i\omega(B\zeta)\|\le Ct\|x\|$. Since this holds for all $i\in I$ and $\sum_{i\in I}\mathsf R_i=1$, we obtain $\|\omega(B\zeta)\|\le Ct\|x\|$, and by~\eqref{eq:omega}
\[
\|P_YB\zeta-t^{-1}\pi(B\zeta)\|\le Ct\|x\|,\qquad\pi(B\zeta)\in F .
\]
With~\eqref{eq:zeta} we get $\dist(P_YBx,F)\le Ct\|x\|$, and it suffices to choose $t$ small.
\end{proof}

\subsection{Four submodules}\label{ss:forced}
We now use the lift to enlarge an array such that the compressions of certain operators are almost equal to elements of $\mathfrak M$. Graphs were first used for this purpose by Lomonosov and Nazarov, see \cite[Section~5]{LS18}; the form that we need is that of \cite[Lemma~3.2]{YR26}.

Let $V=E^{\mathcal A}$ be as in Subsection~\ref{ss:labels}, and let $V^\circ$ be an $h$-space that is isomorphic to $V$ as a module; let $\Psi:V\to V^\circ$ be an isomorphism. We choose pairwise distinct numbers $\lambda_\tau$, $\tau\in\mathcal T$, and we write $\lambda$ for the element $(\lambda_\tau)$ of $\mathfrak M$. Since $\mathfrak M$ is commutative, its elements act as homomorphisms. Consider the following submodules of the orthogonal sum $V\oplus V^\circ$:
\[
F_1=V,\qquad F_2=V^\circ,\qquad F_3=\{x+\Psi x:x\in V\},\qquad F_4=\{x+\Psi(\lambda+z)x:x\in V\}.
\]
Each of them is isomorphic to $V$.

\begin{lemma}\label{lem:four}
For every $\varepsilon>0$ there is $\gamma>0$ with the following property. If $B$ is an operator on $V\oplus V^\circ$ with $\|B\|\le1$ and $\dist(Bx,F_l)\le\gamma\|x\|$ for all $x\in F_l$ and $1\le l\le4$, then there is $g\in\mathfrak M$ with $\|P_VBx-gx\|\le\varepsilon\|x\|$ for all $x\in V$.
\end{lemma}

\begin{proof}
First let $B$ leave all $F_l$ invariant. The spaces $F_1$ and $F_2$ show that $B=A\oplus A^\circ$ with $A\in\mathcal B(V)$ and $A^\circ\in\mathcal B(V^\circ)$. From $F_3$ we get $A^\circ\Psi=\Psi A$, and from $F_4$ that $A$ commutes with $\lambda+z$. The copy of type $\tau$ is the kernel of $(\lambda+z-\lambda_\tau)^d$. Hence $A$ leaves it invariant and commutes there with the multiplication by $z$, and so it acts on it as the multiplication by some $g_\tau\in\mathbb D$. Thus $A$ is the action of the element $(g_\tau)$ of $\mathfrak M$.

If the lemma is false for some $\varepsilon$, then there are operators $B_n$ with $\|B_n\|\le1$ that satisfy the assumption for $\gamma=1/n$ but not the conclusion. A limit of a convergent subsequence leaves all $F_l$ invariant, and this contradicts the first part.
\end{proof}

The next statement is the analogue of the part of \cite[Lemma~5.14]{YR26} on nonsplitting sets, and the same plan works for the proof.

\begin{proposition}\label{prop:force}
Let $\mathfrak S$ be a nonempty compact set of nonempty closed nonsplitting subsets of $X$, and let $k\ge1$. There is $\eta_0>0$ with the following property. Let $\mathcal L=\mathcal L(k,N)$, $0<\eta\le\eta_0$, and let $\mathcal L'=\mathcal L(k',N')$, $\mathcal A$ and $\varphi_\alpha$ be as in Proposition~\ref{prop:step}. Let $(E,S)$ be a level over $\mathcal L$, $V=E^{\mathcal A}$, $s\in\{-,+\}$, $0<\varrho,h<1$ and $\varepsilon>0$. There are a typed array $Y$ over $\mathcal L'$ that is, as a Hilbert space and as a module, the orthogonal sum of $V$ and an $h$-space, and a number $\varpi>0$ such that Lemma~\ref{lem:labels}(a) holds for $Y$ and the following is true. If $\mathsf S\in\mathfrak S$, and if $B$ is an operator on $Y$ with $\|B\|\le1$ and
\begin{equation}\label{eq:tests}
|\ip{Bx}y|\le\varpi\|x\|\|y\|\qquad(x\in Y_-[z^-],\ y\in Y\ominus Y_+[z^+],\ z\in\mathsf S),
\end{equation}
then there is $g\in\mathfrak M$ with $\|P_VBx-gx\|\le\varepsilon\|x\|$ for all $x\in V$. Here $z^\pm\in\mathcal L'$ are the elements~\eqref{eq:zpm} for $\mathcal L'$.
\end{proposition}

\begin{proof}
Let $C_0^0=C_0(k)$ and $C_1^0=C_1(k)$; these sets contain $1$ and $0$, respectively. For $l=1,\dots,4$ we choose $\varepsilon_l\in(0,\frac12)$ such that the property in Lemma~\ref{lem:witness} holds for $\mathfrak S$, $C_0^{l-1}$, $C_1^{l-1}$ and $\varepsilon=\varepsilon_l$, and we put $C_\nu^l=C_\nu^{l-1}\cup Z(\varepsilon_l)$ for $\nu=0,1$. This is possible because $0$ and $1$ do not belong to $Z(\varepsilon_l)$. Let $\eta_0=\min_l\varepsilon_l$.

Let $\eta,\mathcal L',\mathcal A,\varphi_\alpha,E,s,\varrho,h$ and $\varepsilon$ be given. Let $Y^{00}$ be the array of Lemma~\ref{lem:labels}, and let $Y^0=Y^{00}\oplus V^\circ$, where the space $V^\circ$ of Lemma~\ref{lem:four} is added to the block with the index $(\top,\bot)$. The inclusion $Y^{00}\subseteq Y^0$ is compatible. By Lemma~\ref{lem:labels}(b) and Lemma~\ref{lem:control}(a),(b) all rows that occur in $Y^0$ are controlled from below by $C_0^0$, and all columns that occur in $Y^0$ are controlled from above by $C_1^0$. Let $\gamma$ be the number in Lemma~\ref{lem:four} for $\varepsilon/2$. We construct typed arrays $Y^1,\dots,Y^4$ such that all rows that occur in $Y^l$ are controlled from below by $C_0^l$ and all columns that occur in $Y^l$ are controlled from above by $C_1^l$.

Let $1\le l\le4$, and suppose that $Y^{l-1}$ is known. Let $I$ and $J$ be the sets of the rows and of the columns that occur in $Y^{l-1}$, and choose $p_i\in C_0^{l-1}$ for $i\in I$ and $q_j\in C_1^{l-1}$ for $j\in J$ as in the definition of `controlled'. For $\mathsf S\in\mathfrak S$, $i\in I$ and $j\in J$ there is $z=z^{\mathsf S}_{ij}\in\mathsf S\cap Z(\varepsilon_l)$ such that neither $p_i\preceq_{\varepsilon_l}z$ nor $z\preceq_{\varepsilon_l}q_j$. By Lemma~\ref{lem:control}(c) $i\not\le z^+$ and $z^-\not\le j$. Therefore the maps $f_{\mathsf S}(i,j)=(z^-,z^+)$ with $z=z^{\mathsf S}_{ij}$ satisfy~\eqref{eq:witness}. Since $\mathcal L'$ is finite, $\{f_{\mathsf S}:\mathsf S\in\mathfrak S\}$ is a finite set. Let $Y^l$ be the array that Lemma~\ref{lem:lift} gives for $Y^{l-1}$, the submodule $F_l$ of $V\oplus V^\circ\subseteq Y^{l-1}$, the number $\gamma$ and this set of maps. By Lemma~\ref{lem:control}(b) the rows and columns of $Y^l$ have the required property.

Let $Y=Y^4$. Lemma~\ref{lem:labels}(a) holds for $Y$, because the inclusion $Y^{00}\subseteq Y$ is compatible. Let $\mathsf S\in\mathfrak S$, and let $B$ be an operator on $Y$ with $\|B\|\le1$ and $BY_-[z^-]\subseteq Y_+[z^+]$ for all $z\in\mathsf S$. By~\eqref{eq:testdown} the compressions of $B$ to the spaces $Y^l$ have the same property. So Lemma~\ref{lem:lift}(a) shows that $\dist(P_{Y^{l-1}}Bx,F_l)\le\gamma\|x\|$ for $x\in F_l$ and $1\le l\le4$. Since $F_l\subseteq V\oplus V^\circ\subseteq Y^{l-1}$, the compression of $B$ to $V\oplus V^\circ$ satisfies the assumption in Lemma~\ref{lem:four}, and there is $g\in\mathfrak M$ with $\|P_VBx-gx\|\le\frac\varepsilon2\|x\|$ for $x\in V$.

It remains to replace the condition $BY_-[z^-]\subseteq Y_+[z^+]$ by its approximate version~\eqref{eq:tests}. The condition depends on $\mathsf S$ only through the subset $\{(z^-,z^+):z\in\mathsf S\}$ of the finite set $\mathcal L'\times\mathcal L'$. Hence it suffices to find $\varpi$ for one $\mathsf S$. If there is no such $\varpi$, then there are operators $B_n$ with $\|B_n\|\le1$ that satisfy~\eqref{eq:tests} with $\varpi=1/n$ but not the conclusion. A limit $B$ of a convergent subsequence satisfies $BY_-[z^-]\subseteq Y_+[z^+]$ for all $z\in\mathsf S$, and we obtain a contradiction to what we have shown.
\end{proof}

\section{Joining the copies}\label{sec:join}

\subsection{Preparations}
For $a,b\in\C$ with $a\ne0$ the operators $aT+b$ and $T$ have the same invariant subspaces, and $\mathcal W(aT+b)=\mathcal W(T)$. So if Theorems~\ref{thm:main} and~\ref{thm:refl}(a) hold for $\Sigma$, then they hold for $a\Sigma+b$. Choose $z_0\in\C$ with $\Sigma\ne\{z_0\}$ and a point of $\Sigma$ with the largest distance from $z_0$. By an affine change of the variable we may assume that this point is $0$ and that $\Sigma\subseteq\{|z|\le1/8\}$. So from now on we assume that
\begin{equation}\label{eq:norm}
0\in\Sigma\subseteq\{|z|\le1/8\}\quad\text{and}\quad|z-z_0|\le|z_0|\text{ for all }z\in\Sigma,\ \text{with some }z_0\ne0 .
\end{equation}
We use three lemmas from \cite[Section~3.1]{Tom26c}, whose proofs are repeated in Appendix~\ref{app:lemmas}. The first two refer to a set $\Sigma$ with~\eqref{eq:norm} and have counterparts in \cite[Lemmas~4.1 and~3.3]{NK26}. The third one, a generalization of \cite[Lemma~3.2]{A5}, was found by Liu and Guo \cite[Section~3]{LG26}.

\begin{lemma}\label{lem:small}
Let $\mathcal P$ be a bounded subset of a finite-dimensional space of polynomials $p$ with $p(0)=0$, let $n\ge1$ and $\varepsilon>0$. There is a constant $C$ such that for every $p\in\mathcal P$ there is a polynomial $\tilde p$ with $\tilde p\equiv p$ modulo $z^n$, $\sup_\Sigma|\tilde p|\le\varepsilon$ and $|\tilde p|_1\le C$.
\end{lemma}

\begin{lemma}\label{lem:nil}
For every finite set $\Xi\subseteq\Sigma$ and every $\varepsilon>0$ there are a normal operator $M_0$ and a nilpotent operator $V_0$ on a finite-dimensional Hilbert space with $\|V_0-M_0\|<\varepsilon$ and $\Xi\subseteq\sigma(M_0)\subseteq\Sigma$.
\end{lemma}

A nilpotent operator $A$ on a $d$-dimensional space, $d\ge1$, is cyclic if and only if $A^{d-1}\ne0$, that is, if it is similar to a single Jordan block. Every nilpotent operator on a finite-dimensional Hilbert space is a limit of cyclic nilpotent operators: take an orthonormal basis in which its matrix is strictly triangular, and replace the zeros next to the diagonal by small numbers different from $0$. For $m\ge1$ the elements of $F^m$ are written $\xi=(\xi_0,\dots,\xi_{m-1})$, and $A^{\oplus m}$ is the orthogonal sum of $m$ copies of $A$.

\begin{lemma}\label{lem:chain}
Let $A$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $d$, and let $\tau>0$, $\|A\|+\tau<1$. For all sufficiently large $m$ there is an operator $\mathsf Y$ on $F^m$ such that for all sufficiently small $\varsigma>0$ there is a cyclic nilpotent operator $W$ on $F^m$ with
\[
W^d=\varsigma\mathsf Y,\quad\|W-A^{\oplus m}\|<\tau,\quad\|\mathsf Y\|\le\|A\|+\tau,\quad\|\mathsf Y-\diag(\tfrac12A,0,\dots,0,A)\|\le2\tau .
\]
Moreover, if $\xi\in F^m$ and $\xi_0\ne0$, then every vector $(0,\dots,0,x)$, $x\in F$, is of the form $q(W)\xi$ with $q\in z^2\C[z]$.
\end{lemma}

\subsection{Joining two copies and many copies}
The next lemma, from Liu and Guo \cite[Section~4]{LG26}, develops an idea of \cite{A5}; we follow the proof of \cite[Proposition~3.4]{Tom26c}. It says that $A\oplus\dots\oplus A$ can be perturbed such that the polynomials in the new operator can act on the first and on the last summand almost like two prescribed polynomials in $A$ that are divisible by $z^2$.

\begin{lemma}\label{lem:two}
Let $A$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $r\ge3$ with $\|A\|<1$, and let $K\ge1$ and $\zeta>0$. There are $m\ge2$, a cyclic nilpotent operator $W$ on $F^m$ with $\|W-A^{\oplus m}\|<\zeta$ and a bounded subset $\mathcal Q$ of a finite-dimensional space of polynomials in $z^2\C[z]$ such that the following holds.
\begin{enumerate}[label=(\alph*)]
\item If $p_1,p_2\in z^2\C[z]$ and $\|p_1(A)\|,\|p_2(A)\|\le K$, then there is $q\in\mathcal Q$ with $\|q(W)-\diag(p_1(A),0,\dots,0,p_2(A))\|<\zeta$.
\item If $\xi\in F^m$ and $\xi_0\ne0$, then every vector $(0,\dots,0,x)$, $x\in F$, is of the form $q(W)\xi$ with $q\in z^2\C[z]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\tau\in(0,\zeta)$ be small, and apply Lemma~\ref{lem:chain}. We may assume that $\|W\|\le1$ and $\|\mathsf Y\|\le1$. Part~(b) is contained in Lemma~\ref{lem:chain}. For $p_1,p_2$ as in~(a) we write $p_\nu(A)=\sum_{l=2}^{r-1}b_{l,\nu}A^l$. The numbers $b_{l,\nu}$ are bounded by a constant that depends only on $A$ and $K$, since $A^2,\dots,A^{r-1}$ are linearly independent. For $2\le l<r$ let $a_{l,1},a_{l,2}$ be the solution of
\[
\tfrac12a_{l,1}+\tfrac14a_{l,2}=b_{l,1},\qquad a_{l,1}+a_{l,2}=b_{l,2},
\]
and let $q(z)=\sum_{l=2}^{r-1}\sum_{n=1}^2a_{l,n}\varsigma^{-n}z^{l+(r-1)n}$. Since $l\ge n$ and $W^r=\varsigma\mathsf Y$, we have $\varsigma^{-n}W^{l+(r-1)n}=W^{l-n}\mathsf Y^n$, and this operator differs in norm by at most $(l+n)\tau$ from
\[
(A^{\oplus m})^{l-n}\diag(\tfrac12A,0,\dots,0,A)^n=\diag(2^{-n}A^l,0,\dots,0,A^l).
\]
Therefore the norm in~(a) is at most $\tau\sum_{l,n}|a_{l,n}|(l+n)$, and this is less than $\zeta$ if $\tau$ is small. We fix $\tau$, $m$ and $\varsigma$ in this way. Then the polynomials $q$ form a bounded set in the space of the polynomials in $z^2\C[z]$ of degree at most $3r$.
\end{proof}

By repeated applications of Lemma~\ref{lem:two} we now join many copies, as in \cite[Lemma~5.2]{YR26}. In the next lemma $\mathbb D=\C[z]/(z^d)$ as in Subsection~\ref{ss:typed}. The types of the copies are irrelevant here.

\begin{lemma}\label{lem:many}
Let $B$ be an $h$-space for some $h\in(0,1)$, and let $c_0\ge1$ and $\zeta>0$. There are an $h$-space $B_0$, a cyclic nilpotent operator $W$ on the orthogonal sum $B_*=B_1\oplus B_2\oplus B_0$, where $B_1$ and $B_2$ are copies of $B$, and a bounded subset $\mathcal Q$ of a finite-dimensional space of polynomials in $z^2\C[z]$ such that the following holds.
\begin{enumerate}[label=(\alph*)]
\item $\|W-z\|<\zeta$, where $z$ is the multiplication by $z$ on every copy of $\mathbb D$ in $B_*$.
\item Let an element $g_c\in z^2\mathbb D$ whose coefficients have modulus at most $c_0$ be given for every copy $c$ of $\mathbb D$ in $B_1\oplus B_2$, and let $g$ be the operator on $B_*$ that acts on $c$ as the multiplication by $g_c$ and as $0$ on $B_0$. Then there is $q\in\mathcal Q$ with $\|q(W)-g\|<\zeta$.
\item If the component of $\xi\in B_*$ in $B_1$ is not $0$, then every $y\in B_2$ is of the form $q(W)\xi$ with $q\in z^2\C[z]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We may assume that $\zeta\le1-h$. Let $\ell$ be the number of copies in $B$, let $2^b\ge\ell$ and $\zeta'=\zeta/(b+1)$, and let $K=1+c_0h^2/(1-h)$. By~\eqref{eq:hspace} $\|g\|+\zeta\le K$ for all operators $g$ of the kind in~(b), also on the spaces $F_n$ that are defined next. Let $F_0=\mathbb D$ with the norm of an $h$-space, and let $A_0$ be the multiplication by $z$ on $F_0$. For $1\le n\le b+1$ let $F_n=F_{n-1}^{m_n}$, $A_n$ and $\mathcal Q_n$ be the space, the operator $W$ and the set $\mathcal Q$ that Lemma~\ref{lem:two} gives for $A=A_{n-1}$, $K$ and $\zeta'$. So $F_n$ is an $h$-space, and by induction $\|A_n-z\|<n\zeta'$. In particular $\|A_n\|<h+\zeta\le1$ for $n\le b$, so that the lemma can be applied. We call the only copy in $F_0$ distinguished, and for $n\ge1$ the distinguished copies in $F_n$ are the $2^n$ copies that are distinguished in the first or in the last summand $F_{n-1}$.

Let $g$ be an operator on $F_n$ that acts on every distinguished copy as the multiplication by an element of $z^2\mathbb D$ whose coefficients have modulus at most $c_0$, and as $0$ on all other copies. We claim that for $n\ge1$ there is $q\in\mathcal Q_n$ with $\|q(A_n)-g\|<n\zeta'$. We have $g=\diag(g_1,0,\dots,0,g_2)$ with operators $g_1,g_2$ of the same kind on $F_{n-1}$. For $n=1$ they are of the form $p_\nu(A_0)$ with $p_\nu\in z^2\C[z]$. For $n>1$ we may assume that there are $p_1,p_2\in\mathcal Q_{n-1}$ with $\|p_\nu(A_{n-1})-g_\nu\|<(n-1)\zeta'$. In both cases $\|p_\nu(A_{n-1})\|\le K$, and the claim follows from Lemma~\ref{lem:two}(a).

Let $B_*=F_{b+1}$, $W=A_{b+1}$ and $\mathcal Q=\mathcal Q_{b+1}$. We identify $B_1$ with the sum of $\ell$ distinguished copies in the first summand $F_b$ of $B_*$ and $B_2$ with the sum of the corresponding copies in the last summand; the sum of all other copies is $B_0$. Now~(a) and~(b) are clear, and~(c) follows from Lemma~\ref{lem:two}(b), since the first component of $\xi$ in $F_b^{m_{b+1}}$ is not $0$.
\end{proof}

\subsection{The step}\label{ss:step}
For a level $(E,S)$ over a lattice $\mathcal L$ let $\mathcal J(E)$ be the set of all operators $G$ on $E$ such that $GE_{ij}\subseteq E_{ij}$ and $G|_{E_{ij}}=g_{ij}(S|_{E_{ij}})$ with polynomials $g_{ij}\in z^2\C[z]$ for all $(i,j)\in\Omega(\mathcal L)$. Let $\mathcal J(E)_1=\{G\in\mathcal J(E):\|G\|\le1\}$.

The following proposition describes the step from one level to the next one. The new space $E'$ contains $2|\mathcal A|$ copies of $E$, which are the ranges of isometries $I_\kappa$. By~(b) polynomials in $S'$ can act on these copies almost like arbitrary elements of $\mathcal J(E)$. Part~(d) is used to exclude other invariant subspaces, and parts~(e) and~(f) for the commutant of $T$ and for reducing subspaces. The construction of $E'$ from an array $Y$ with the two norms in~\eqref{eq:Xnorm} and part~(d) can be found in \cite[Lemma~5.4]{YR26}; for~(d) we also use the proof of \cite[Lemma~5.9]{YR26}. The two additional dimensions in each block, which are needed only for~(e) and~(f), and the proofs of these parts are those of \cite[Lemmas~5.3 and~5.4(4)]{YR26}. The use of many copies with different maps is new. The normal operator $M$ for the prescribed spectrum is added as in \cite[Section~4.4]{Tom26c}, following \cite{NK26}.

\begin{proposition}\label{prop:next}
Let $(E,S)$ be a level over $\mathcal L$, and let $\mathcal L'$, $\mathcal A$, $\varphi_\alpha$, $s$ and $\varrho$ be as in Lemma~\ref{lem:labels}. Let $0<\delta,\varepsilon<1$, and let $\Xi\subseteq\Sigma$ be a finite set. Let $\mathcal K=\{1,2\}\times\mathcal A$. There are a level $(E',S')$ over $\mathcal L'$ whose blocks have a larger dimension than those of $E$, an array $Y$ over $\mathcal L'$ with $E^{\mathcal A}\subseteq Y$, isometries $j_1,j_2:Y\to E'$ with orthogonal ranges, a subspace $R\subseteq E'$, a normal operator $M$ on $R$ whose eigenvalues belong to $\Sigma$, and a constant $C$ with the following properties. For $\kappa=(\sigma,\alpha)\in\mathcal K$ let $I_\kappa:E\to E'$ be the isometry that maps $x$ to $j_\sigma y$, where $y\in E^{\mathcal A}$ has the component $x$ with the index $\alpha$ and all other components are $0$. Let
\[
\iota=|\mathcal K|^{-1/2}\sum_{\kappa\in\mathcal K}I_\kappa,\qquad\Gamma(G)=\sum_{\kappa\in\mathcal K}I_\kappa GI_\kappa^*\quad(G\in\mathcal B(E)).
\]
\begin{enumerate}[label=(\alph*)]
\item $R$ is orthogonal to the ranges of all $I_\kappa$, every element of $\Xi$ is an eigenvalue of $M$, and $\|S'-\Gamma(S)-M\|<\delta$, where $M$ is extended by $0$ to $E'\ominus R$.
\item For every family $(G_\kappa)_{\kappa\in\mathcal K}$ in $\mathcal J(E)_1$ there is $q\in z^2\C[z]$ with
\[
|q|_1\le C,\quad\sup_\Sigma|q|\le\varepsilon,\quad q(S')\in\mathcal J(E')_1,\quad\Bigl\|q(S')-\sum_\kappa I_\kappa G_\kappa I_\kappa^*\Bigr\|<\delta .
\]
\item The isometry $j=2^{-1/2}(j_1+j_2):Y\to E'$ is compatible. Let $x\in E$ and $L\in\mathcal L'$, and let $x'=|\mathcal K|^{-1/2}\sum_{\kappa=(\sigma,\alpha)}I_\kappa P_{E_s[\varphi_\alpha(L)]}x$. Then
\[
\dist(x',E'_-[L])\le\varrho\|x\|\quad\text{and}\quad\dist(\iota x-x',E'\ominus E'_+[L])\le\varrho\|x\| .
\]
\item If $\Xi=\emptyset$, then there is $\mu>0$ such that for all $x,y\in E'$ with $\|x\|,\|y\|\le1/\varepsilon$ and
\begin{equation}\label{eq:sep}
\dist(\sqrt2j_1^*x,Y_-[a])\ge\varepsilon\quad\text{or}\quad\dist(\sqrt2j_2^*y,Y\ominus Y_+[a])\ge\varepsilon\qquad\text{for every }a\in\mathcal L'
\end{equation}
there is $G\in\mathcal J(E')_1$ with $\operatorname{Re}\ip{Gx}y\ge\mu$.
\item Let $D$ be an operator on $E'$ with $\|D\|\le1$ that commutes with $S'$ and with all elements of $\mathcal J(E')$. There are $b_0,b_1\in\C$ and $G\in\mathcal J(E')$ such that the operator $D'=b_0+b_1S'+G$ satisfies $\|D'\|\le1+\varepsilon$ and $\|Dx-D'x\|\le\varepsilon\|x\|$ for all $x\in j_1Y+j_2Y$.
\item There are unit vectors $e_p\in E'_p$, $p\in\Omega(\mathcal L')$, with $\ip{e_p}{e_{p'}}\ge\frac12$ for all $p,p'\in\Omega(\mathcal L')$.
\end{enumerate}
If $\mathcal L'$, $\mathcal A$ and $\varphi_\alpha$ are as in Proposition~\ref{prop:force} for a given $\mathfrak S$, then $Y$ can be chosen such that in addition the conclusion of Proposition~\ref{prop:force} holds for this $\varepsilon$ and some $\varpi>0$.
\end{proposition}

\begin{proof}
We may assume that $\delta\le1-\max(\|S\|,\frac18)$. Let $d$ be the dimension of the blocks of $E$. Let $c_0\ge1$ be so large that for $G\in\mathcal J(E)_1$ the operators $G|_{E_{ij}}$ are polynomials in $S|_{E_{ij}}$ in $z^2\C[z]$ of degree less than $d$ whose coefficients have modulus at most $c_0$. Choose $h\in(0,1)$ with $h+c_0h^2/(1-h)\le\delta/4$. Let $Y$ be the typed array of Lemma~\ref{lem:labels} or of Proposition~\ref{prop:force}, with this $h$. Hence $Y$ is the orthogonal sum of the submodules $E^{\mathcal A}$ and $Y^\circ$, where $Y^\circ$ is an $h$-space. Let $|\cdot|$ be a second norm on $Y$, for which $Y$ is an $h$-space with the same copies.

The parameters are chosen in the order $h$, $\lambda_1$, $\lambda_2$, $\zeta$, $\varepsilon''$, $\theta$, $t_1$, $t_2$. The constants $C_1$ and $C_2$ below depend only on the parameters before $\zeta$, $C'$ only on those before $\theta$, and $C_3$, $C_4$ and $C_5$ only on those before $t_1$.

\emph{The spaces $\mathcal G_1$ and $\mathcal G_2$.} The block of the new space with the index $p=(i,k)$ will contain two copies of $Y$, one in a space $\mathcal G_1$ and one in a space $\mathcal G_2$. The norms of these spaces are chosen for part~(d): in $\mathcal G_1$ the component $u_p$ of a vector $u$ is close to $\mathsf R_i\mathsf cu$, and in $\mathcal G_2$ the vector whose only component is $y$, at the place $p$, is close to $\mathsf{rC}_ky$; here $\mathsf r$ and $\mathsf c$ are the maps defined next.

Let $\Omega'=\Omega(\mathcal L')$, and let $Y^{\Omega'}$ be the sum of copies of $Y$ indexed by $\Omega'$, with the norm $|u|^2=\sum_p|u_p|^2$ for $u=(u_p)$. We define homomorphisms $\mathsf r:Y\to Y^{\Omega'}$ and $\mathsf c:Y^{\Omega'}\to Y$ by
\[
(\mathsf ry)_{(i,k)}=\mathsf R_iy,\qquad\mathsf cu=\sum_{(i,k)\in\Omega'}\mathsf C_ku_{(i,k)} .
\]
Then $\mathsf{cr}=\sum_{(i,k)\in\Omega'}\mathsf C_k\mathsf R_i=1$. For $\lambda>0$ let $\mathcal G^\lambda$ be the space $Y^{\Omega'}$ with the norm
\begin{equation}\label{eq:Xnorm}
\|u\|^2=\|\mathsf cu\|^2+\lambda^2|u-\mathsf{rc}u|^2 .
\end{equation}
Since $\mathsf{cr}=1$, $\mathsf r$ is an isometry of $Y$ into $\mathcal G^\lambda$ with the adjoint $\mathsf c$, and $\mathcal G^\lambda$ is the orthogonal sum of $\mathsf rY$ and $\ker\mathsf c$. For $p=(i,k)\in\Omega'$ let $\mathsf D_p:\mathcal G^\lambda\to Y$, $\mathsf D_pu=u_p$, and let $\mathsf H_p:Y\to \mathcal G^\lambda$ be the inclusion of the copy with the index $p$. We have $\mathsf D_pu-\mathsf R_i\mathsf cu=\mathsf D_p(u-\mathsf{rc}u)$ and, since $\mathsf{cH}_py=\mathsf C_ky$, $\mathsf H_py-\mathsf{rC}_ky=(1-\mathsf{rc})\mathsf H_py$. So
\begin{equation}\label{eq:twonorms}
\|\mathsf D_p-\mathsf R_i\mathsf c\|\le C_1\lambda^{-1},\qquad\|\mathsf H_p-\mathsf{rC}_k\|\le C_1\lambda
\end{equation}
with a constant $C_1$ that does not depend on $\lambda$. Let $\varepsilon'=\varepsilon/(2|\mathcal L'|)$. We choose $\lambda_1$ so large and $\lambda_2$ so small that the first norm in~\eqref{eq:twonorms} is at most $\varepsilon\varepsilon'/4$ for $\lambda=\lambda_1$ and the second one is at most $\varepsilon\varepsilon'/4$ for $\lambda=\lambda_2$, for all $p$. Let $\mathcal G_1=\mathcal G^{\lambda_1}$ and $\mathcal G_2=\mathcal G^{\lambda_2}$.

\emph{The space $E''$.} Let $\zeta,\varepsilon'',\theta\in(0,\frac14)$ be small numbers, which will be chosen in this order. Let $B_*=B_1\oplus B_2\oplus B_0$, $W$ and $\mathcal Q$ be as in Lemma~\ref{lem:many} for the $h$-space $B=(Y,|\cdot|)$, $c_0$ and $\zeta$. By Lemma~\ref{lem:small} there is a constant $C'$ such that for every $q\in\mathcal Q$ there is a polynomial $\tilde q$ with
\begin{equation}\label{eq:tildeq}
\tilde q\equiv q\ \text{ modulo }z^{\dim B_*},\qquad\sup_\Sigma|\tilde q|\le\varepsilon'',\qquad|\tilde q|_1\le C' .
\end{equation}
So $\tilde q(W)=q(W)$ and $\tilde q\in z^2\C[z]$. If $\Xi=\emptyset$, let $R_0=0$ and $W_0=W$. If $\Xi\ne\emptyset$, let $M_0$ and $V_0$ be the operators of Lemma~\ref{lem:nil} for $\Xi$ and $\varepsilon=\theta$, acting on $R_0$, and let $W_0$ be a cyclic nilpotent operator on $B_*\oplus R_0$ with $\|W_0-W\oplus V_0\|<\theta$. Let $E''$ be the orthogonal sum of $\mathcal G_1$, $\mathcal G_2$ and copies $(B_0\oplus R_0)_p$ of $B_0\oplus R_0$, $p\in\Omega'$. For $p\in\Omega'$ let $E''_p$ be the set of all elements of $E''$ whose components in $\mathcal G_1$ and $\mathcal G_2$ belong to the copy of $Y$ with the index $p$ and whose components in $(B_0\oplus R_0)_{p'}$ are $0$ for $p'\ne p$. So
\[
E''=\dot{\sum_{p\in\Omega'}}E''_p,\qquad E''_p\cong B_1\oplus B_2\oplus B_0\oplus R_0=B_*\oplus R_0 ,
\]
and we let $S''$ be the operator on $E''$ that acts on each $E''_p$ as $W_0$. For $\sigma=1,2$ let $j_\sigma:Y\to E''$ be the isometry $\mathsf r$ of $Y$ into $\mathcal G_\sigma$, let $R$ be the sum of the copies of $R_0$, and let $M$ act on each of them as $M_0$. Then $M$ is normal, and its spectrum has the required properties.

We extend the norm $|\cdot|$ to $E''$: it is the given norm on $Y^{\Omega'}$, $B_0$ and $R_0$, and these spaces are orthogonal to each other. There is a constant $C_2\ge1$ that depends on $Y$, $\lambda_1$ and $\lambda_2$, but not on $\zeta$, $\varepsilon''$ and $\theta$, with $C_2^{-1}|x|\le\|x\|\le C_2|x|$ for $x\in E''$, because the two norms agree on $B_0$ and $R_0$. So
\begin{equation}\label{eq:norms}
\|D\|\le C_2^2|D|\qquad(D\in\mathcal B(E'')).
\end{equation}

\emph{The space $E'$.} We add a space $\mathsf N$, which contributes two dimensions to each block and is needed only for~(e) and~(f). Its norm is chosen such that two vectors whose only nonzero entries are equal, but at different places $p$, are almost equal. This will force the first two coefficients of an operator that commutes with $S'$ and $\mathcal J(E')$ to be almost independent of $p$.

For $p\in\Omega'$ let $\xi_p\in E''_p$ be a cyclic vector of the restriction of $S''$ to $E''_p$. Let $t_1,t_2\in(0,1)$ be numbers that will be chosen in this order after $\zeta,\varepsilon'',\theta$. Let $\mathsf N$ be the space of all families $\nu=(\nu_p)_{p\in\Omega'}$ in $\C^2$ with the norm
\begin{equation}\label{eq:Nnorm}
\|\nu\|^2=\Bigl|\sum_p\nu_p\Bigr|^2+t_2^2\sum_p|\nu_p|^2 ,
\end{equation}
where $|\cdot|$ is the usual norm on $\C^2$, and let $\mathsf N_p$ be the set of all $\nu$ with $\nu_{p'}=0$ for $p'\ne p$. Let $E'$ be the orthogonal sum of $\mathsf N$ and $E''$, and let $E'_p=\mathsf N_p+E''_p$ for $p\in\Omega'$. For $\nu\in\mathsf N$ with $\nu_p=(\nu_p^0,\nu_p^1)$ let $\mathsf J\nu\in\mathsf N$ have the entries $(0,\nu_p^0)$, and let $\mathsf T\nu=t_2^2\sum_p\nu_p^1\xi_p\in E''$. We define $S'$ by
\[
S'(\nu+x)=t_1\mathsf J\nu+\mathsf T\nu+S''x\qquad(\nu\in\mathsf N,\ x\in E'').
\]
On $E'_p$ this operator is nilpotent and cyclic, since it maps $(1,0)\in\mathsf N_p$ to $t_1(0,1)$ and $(0,1)\in\mathsf N_p$ to $t_2^2\xi_p$. Moreover, $S'^2E'_p=E''_p$. The norm of $\mathsf J$ is at most $1$. Since $\|\nu\|\ge t_2|\nu_p|$ for all $p$, there is a constant $C_3$ that does not depend on $t_1$ and $t_2$ such that
\[
\sum_pt_2^2|\nu_p|\|\xi_p\|\le C_3t_2\|\nu\|\quad(\nu\in\mathsf N),\qquad\text{and in particular}\quad\|\mathsf T\|\le C_3t_2 .
\]
Let $q\in z^2\C[z]$. Then $q(S')$ agrees on $E''$ with $q(S'')$. Since $\mathsf J^2=0$, we have $S'^l\nu=S''^{l-1}\mathsf T\nu+t_1S''^{l-2}\mathsf{TJ}\nu\in E''$ for $\nu\in\mathsf N$ and $l\ge2$. Therefore if $\|S''\|\le1$, and if polynomials $q_p(z)=\sum_{l\ge2}q_{p,l}z^l$, $p\in\Omega'$, are given, then
\begin{equation}\label{eq:qN}
\Bigl\|\sum_pq_p(S')\nu_p\Bigr\|\le2C_3t_2\,\max_p\sum_{l\ge2}|q_{p,l}|\,\|\nu\|\qquad(\nu\in\mathsf N),
\end{equation}
where $\nu_p$ is regarded as an element of $\mathsf N_p$.

(a) Let $Z'$ be the operator on $E''$ that acts as the multiplication by $z$ on $\mathcal G_1$ and $\mathcal G_2$ and on the copies of $B_0$, and as $M$ on $R$. By Lemma~\ref{lem:many}(a) $|S''-Z'|<\zeta+2\theta$. Since $\mathsf r$ and $\mathsf c$ are homomorphisms, $Z'$ leaves $\mathsf rY$ and $\ker\mathsf c$ in $\mathcal G_1$ and $\mathcal G_2$ invariant, and also $\mathsf rE^{\mathcal A}$ and $\mathsf rY^\circ$. On the two spaces $\mathsf rE^{\mathcal A}$ it agrees with $\Gamma(S)$. So $Z'-\Gamma(S)-M$ is the orthogonal sum of the operators that $z$ induces on $\mathsf rY^\circ$ and $\ker\mathsf c$ in $\mathcal G_1$ and $\mathcal G_2$ and on the copies of $B_0$, and of $0$. On $\ker\mathsf c$ the norm is a multiple of $|\cdot|$. Hence all these operators have norm at most $h$, and with~\eqref{eq:norms} we get
\[
\|S''-\Gamma(S)-M\|\le C_2^2(\zeta+2\theta)+h .
\]
This is less than $\delta/2$ if $\zeta$ and $\theta$ are small enough. We have $\|S'-S''\|\le t_1+C_3t_2$, where $S''$ is extended by $0$ to $\mathsf N$, and this is less than $\delta/2$ if $t_1$ and $t_2$ are small enough. Since $\|\Gamma(S)+M\|\le\max(\|S\|,\frac18)$, we get $\|S''\|<1$ and $\|S'\|<1$. So $(E',S')$ is a level over $\mathcal L'$. The dimension of its blocks is at least $2\dim Y\ge2d$.

(b) For $\kappa=(\sigma,\alpha)$ and $(i,k)\in\Omega(\mathcal L)$ let $g^{(\sigma)}_{(\alpha,(i,k))}\in z^2\mathbb D$ be the element whose representative of degree less than $d$ is the polynomial that belongs to $G_\kappa|_{E_{ik}}$. Therefore $g^{(\sigma)}=(g^{(\sigma)}_{\tau})_{\tau\in\mathcal T}$ belongs to $\mathfrak J$, and it acts on $E^{\mathcal A}$ as $\bigoplus_\alpha G_{(\sigma,\alpha)}$. Let $g$ be the operator on $E''$ that acts as $g^{(1)}$ on $\mathcal G_1$, as $g^{(2)}$ on $\mathcal G_2$ and as $0$ on the other summands. On each space $E''_p\cong B_*\oplus R_0$ it is an operator as in Lemma~\ref{lem:many}(b). So there is $q_0\in\mathcal Q$ with $|q_0(W)-g|<\zeta$ on $B_*$. Since $h$, $\zeta$ and $\theta$ are at most $\frac14$, the operators $W$, $V_0$, $M_0$ and $W_0$ are contractions for the norm $|\cdot|$. Hence for $\tilde q_0$ as in~\eqref{eq:tildeq} we get from~\eqref{eq:price}
\[
|\tilde q_0(S'')-g|\le\zeta+C'\theta+C'\theta+\varepsilon'' ,
\]
where the last two terms bound $\tilde q_0(V_0)$. As in~(a), $g$ leaves $\mathsf rE^{\mathcal A}$, $\mathsf rY^\circ$ and $\ker\mathsf c$ in $\mathcal G_1$ and $\mathcal G_2$ invariant, it agrees with $\sum_\kappa I_\kappa G_\kappa I_\kappa^*$ on the first of these spaces, and by~\eqref{eq:hspace} it has norm at most $c_0h^2/(1-h)\le\delta/4$ on the other ones. By~\eqref{eq:norms}
\[
\Bigl\|\tilde q_0(S'')-\sum_\kappa I_\kappa G_\kappa I_\kappa^*\Bigr\|\le C_2^2(\zeta+2C'\theta+\varepsilon'')+\frac\delta4
\]
on $E''$. We choose first $\zeta$, then $\varepsilon''\le\varepsilon$ and, since $C'$ depends on $\varepsilon''$, finally $\theta$ such that this is less than $\delta/2$. By~\eqref{eq:qN} $\tilde q_0(S')$ differs from the extension of $\tilde q_0(S'')$ by $0$ to $\mathsf N$ in norm by at most $2C_3C't_2$. Hence the norm of $\tilde q_0(S')-\sum_\kappa I_\kappa G_\kappa I_\kappa^*$ is less than $\delta/2$ if $t_2$ is small enough. Since $\|\sum_\kappa I_\kappa G_\kappa I_\kappa^*\|\le1$, the polynomial $q=\tilde q_0/(1+\delta/2)$ has the required properties, with $C=C'$.

(c) The isometry $\mathsf r$ maps the row $i$ of $Y$ into the sum of the copies of $Y$ with the indices $(i,k)$, and its adjoint $\mathsf c$ maps the copy with the index $(i,k)$ into the column $k$ of $Y$. The adjoint $j_\sigma^*$ vanishes on $\mathsf N$. Hence $j_\sigma Y_-[a]\subseteq E'_-[a]$ and $j_\sigma^*E'_+[a]\subseteq Y_+[a]$ for $\sigma=1,2$ and $a\in\mathcal L'$, and $j$ is compatible. For $x\in E$ let $v\in E^{\mathcal A}$ be the vector all of whose components are $|\mathcal A|^{-1/2}x$. Then $\|v\|=\|x\|$, $jv=\iota x$, and $jv'=x'$ for the vector $v'$ in Lemma~\ref{lem:labels}(a). So~(c) follows from Lemma~\ref{lem:labels}(a) and~\eqref{eq:compat}.

(d) Let $x,y\in E'$ be as in~(d), and let $x_0=\sqrt2j_1^*x$ and $y_0=\sqrt2j_2^*y$. Let $I$ be the set of all $i\in\mathcal L'$ with $\|\mathsf R_ix_0\|\ge\varepsilon'$ and $J$ the set of all $k\in\mathcal L'$ with $\|\mathsf C_k^*y_0\|\ge\varepsilon'$. Suppose that $i\le k$ for all $i\in I$ and $k\in J$, and let $a$ be the supremum of $I$ in $\mathcal L'$. Then $\mathsf R_ix_0\in Y_-[a]$ for $i\in I$, and since $x_0=\sum_i\mathsf R_ix_0$, the distance of $x_0$ from $Y_-[a]$ is at most $|\mathcal L'|\varepsilon'<\varepsilon$. For $k\in J$ we have $a\le k$, so $\mathsf C_kY_+[a]=0$ and $\mathsf C_k^*y_0\in Y\ominus Y_+[a]$. So the distance of $y_0=\sum_k\mathsf C_k^*y_0$ from $Y\ominus Y_+[a]$ is less than $\varepsilon$. This contradicts~\eqref{eq:sep}. Hence there is $p=(i,k)\in\Omega'$ with $\|\mathsf R_ix_0\|\ge\varepsilon'$ and $\|\mathsf C_k^*y_0\|\ge\varepsilon'$.

Let $x_1$ be the component of $x$ in $\mathcal G_1$ and $y_2$ the component of $y$ in $\mathcal G_2$. Then $x_0=\sqrt2\mathsf cx_1$ and $y_0=\sqrt2\mathsf cy_2$, where $\mathsf c$ is the adjoint of $\mathsf r$ for the norms of $\mathcal G_1$ and $\mathcal G_2$. By~\eqref{eq:twonorms} and since $\|x\|,\|y\|\le1/\varepsilon$,
\[
\|\mathsf D_px_1\|\ge\|\mathsf R_i\mathsf cx_1\|-\tfrac{\varepsilon'}4\ge\tfrac{\varepsilon'}{\sqrt2}-\tfrac{\varepsilon'}4>0,\qquad\|\mathsf H_p^*y_2\|\ge\|\mathsf C_k^*\mathsf cy_2\|-\tfrac{\varepsilon'}4>0 .
\]
Therefore the component $x_p$ of $x$ in the block $E'_p=\mathsf N_p+E''_p$, where $E''_p\cong B_1\oplus B_2\oplus B_0$, has a nonzero component in $B_1$, and there is a vector $w$ in the summand $B_2$ of $E''_p$ with $\ip wy\ne0$. We show that $w=q(S')x_p$ for some $q\in z^2\C[z]$. If $x_p\in E''_p$, this is Lemma~\ref{lem:many}(c). Otherwise $x_p\notin S'^2E'_p$. Since $S'$ is nilpotent and cyclic on $E'_p$, the vectors $q(S')x_p$ with $q\in z^2\C[z]$ form the space $S'^{l+2}E'_p$ with $l=0$ or $l=1$. It contains $S'^3E'_p=S''E''_p$, and $w$ belongs to this space, again by Lemma~\ref{lem:many}(c). Let $G_0$ act as $q(S')$ on $E'_p$ and as $0$ on the other blocks. Then $G_0\in\mathcal J(E')$ and $\ip{G_0x}y=\ip wy\ne0$. So the function
\[
(x,y)\mapsto\max\{\operatorname{Re}\ip{Gx}y:G\in\mathcal J(E')_1\}
\]
is positive on the set of all pairs $(x,y)$ in~(d). It is continuous, and this set is compact. If the set is not empty, let $\mu$ be the minimum; otherwise let $\mu=1$.

(e) Let $D$ be as in~(e), and let $D_{pp'}:E'_{p'}\to E'_p$, $p,p'\in\Omega'$, be the entries of $D$ with respect to the decomposition into blocks. The operator that is $S'^2$ on one block and $0$ on the others belongs to $\mathcal J(E')$. Since $D$ commutes with these operators, $D_{pp'}S'^2=0$ and $S'^2D_{pp'}=0$ for $p\ne p'$. Hence $D_{pp'}$ vanishes on $E''_{p'}=S'^2E'_{p'}$, and its range is contained in the kernel of $S'^2$ in $E'_p$, which is contained in $E''_p$ because $S'$ is cyclic on $E'_p$ and $\dim E'_p\ge4$. The operator $D_{pp}$ commutes with $S'$ on $E'_p$. Hence it is of the form $f_p(S')$ with a polynomial $f_p$. Let $d''=\dim E''_p$, which does not depend on $p$, and write $f_p(z)\equiv b_{p,0}+b_{p,1}z+g_p(z)$ modulo $z^{d''}$ with $g_p\in z^2\C[z]$ of degree less than $d''$.

The space $E''$ is invariant under $D$, and $D$ acts on $E''_p$ as $f_p(W_0)$. Since $\|D\|\le1$, all coefficients of $b_{p,0}+b_{p,1}z+g_p$ are bounded by a constant that depends only on $E''$ and $S''$. The compression of $D$ to $\mathsf N$ maps $(\nu_p)$ to $(H_p\nu_p)$ with $H_p(\nu^0,\nu^1)=(b_{p,0}\nu^0,b_{p,0}\nu^1+t_1b_{p,1}\nu^0)$. Its norm is at most $1$. For a vector with only one nonzero entry this gives $\|H_p\|\le1$. For $p\ne p'$ and $c\in\C^2$ we apply it to the vector with the entries $c$ at $p$ and $-c$ at $p'$ and obtain $|H_pc-H_{p'}c|^2\le2t_2^2|c|^2$ from~\eqref{eq:Nnorm}. Hence
\[
|b_{p,0}-b_{p',0}|\le2t_2,\qquad|b_{p,1}-b_{p',1}|\le2t_2/t_1 .
\]
Fix $p_1\in\Omega'$, let $b_0=b_{p_1,0}$ and $b_1=b_{p_1,1}$, let $G\in\mathcal J(E')$ act as $g_p(S')$ on $E'_p$, and let $D'=b_0+b_1S'+G$. On $E''_p$ the operator $D-D'$ is $(b_{p,0}-b_0)+(b_{p,1}-b_1)W_0$. So $\|Dx-D'x\|\le C_4(t_2+t_2/t_1)\|x\|$ for $x\in E''$, where $C_4$ depends only on $E''$ and $S''$. The compression of $D'$ to $\mathsf N$ maps $(\nu_p)$ to $(H_{p_1}\nu_p)$, and its norm is at most $\|H_{p_1}\|\le1$ by~\eqref{eq:Nnorm}. The component of $D'\nu$ in $E''$ is $b_1\mathsf T\nu+\sum_pg_p(S')\nu_p$ for $\nu\in\mathsf N$. Since $t_1|b_1|\le1$ and by~\eqref{eq:qN}, its norm is at most $C_5(t_2+t_2/t_1)\|\nu\|$ with a constant $C_5$ of the same kind. Since $D'$ leaves $E''$ invariant, $\|D'\|\le1+(C_4+C_5)(t_2+t_2/t_1)$. Therefore we choose first $t_1$ and then $t_2$ small enough. The ranges of $j_1$ and $j_2$ are contained in $E''$, and this proves~(e).

(f) For $p\in\Omega'$ let $\nu(p)$ be the element of $\mathsf N$ whose only nonzero entry is $(1,0)$, at the place $p$. Then $\nu(p)\in E'_p$, and by~\eqref{eq:Nnorm} $\|\nu(p)\|^2=1+t_2^2<2$ and $\ip{\nu(p)}{\nu(p')}\ge1$ for all $p,p'\in\Omega'$. So $e_p=\nu(p)/\|\nu(p)\|$ has the required property.
\end{proof}

\section{The operator}\label{sec:operator}

The recursion and the limit in this section follow \cite[Sections~7 and~8]{LG26} and \cite[Section~5]{Tom26c}, and the choice of the constants $c_n$ and $\beta_n$ below follows \cite[Section~5]{YR26}.

\subsection{The recursion}
We construct integers $k_n,N_n\ge1$, the lattices $\mathcal L_n=\mathcal L(k_n,N_n)$ and levels $(E_n,S_n)$ over $\mathcal L_n$, $n\ge0$. Let $k_0=N_0=1$. Then $\mathcal L_0=\{\bot,\top\}$, because $Q=\{0,1\}$, and $\Omega(\mathcal L_0)=\{(\top,\bot)\}$. Let $E_0=\C^3$, with one block, and let $S_0$ be $\frac18$ times the forward shift on $E_0$.

If $X$ is nonsplitting, we also fix nonempty compact sets $\mathfrak S_0\subseteq\mathfrak S_1\subseteq\cdots$ of nonempty closed nonsplitting subsets of $X$, for the Hausdorff metric. For Theorem~\ref{thm:refl} we take $\mathfrak S_n=\{X\}$ for all $n$.

For the step from the level $n$ to the level $n+1$ we use the sign $s_n=-$ if $n$ is even and $s_n=+$ if $n$ is odd, and a finite set $\Xi_n\subseteq\Sigma$. For even $n$ let $\Xi_n=\emptyset$, and for odd $n$ let $\Xi_n$ be such that every point of $\Sigma$ has distance at most $\frac1{n+1}$ from $\Xi_n$. When the level $(E_n,S_n)$ is known, we choose positive numbers $\delta_n,\varepsilon_n,\varrho_n,\eta_{n+1}$ with
\begin{equation}\label{eq:small}
\max\bigl(\delta_n,\varepsilon_n,\varrho_n,\eta_{n+1}^{1/2}\bigr)\le2^{-n-6}\Lambda_n^{-1} ,
\end{equation}
where $\Lambda_n\ge1$ is a number that depends only on the objects constructed so far and is specified below. If $X$ is nonsplitting, we also require that $\eta_{n+1}\le\eta_0$ for the number $\eta_0$ of Proposition~\ref{prop:force} for $\mathfrak S_n$ and $k_n$. Then we apply Proposition~\ref{prop:step} to $\mathcal L_n$ and $\eta=\eta_{n+1}$. This gives $k_{n+1}$, $N_{n+1}$, $\mathcal L_{n+1}$, a finite set $\mathcal A_{n+1}$, numbers $t_\alpha$, maps $\varphi_\alpha$ and points $c_{L,\alpha}$ for $\alpha\in\mathcal A_{n+1}$. We regard the sets $\mathcal A_1,\mathcal A_2,\dots$ and the lattices $\mathcal L_0,\mathcal L_1,\dots$ as disjoint. For $z\in X$ and $t\in[0,1)$ the element $\langle z\rangle_t$ of $\mathcal L_n$ is denoted by $\langle z\rangle^n_t$, and the elements $z^\pm$ of $\mathcal L_n$ by $z_n^\pm$. Finally we apply Proposition~\ref{prop:next} with $s=s_n$, $\varrho=\varrho_n$, $\delta=\delta_n$, $\varepsilon=\varepsilon_n$ and $\Xi=\Xi_n$, and we obtain the level $(E_{n+1},S_{n+1})$ and further objects, which are denoted as in the proposition, with the additional index $n$: $\mathcal K_n=\{1,2\}\times\mathcal A_{n+1}$, $Y_n$, $j_{n,1}$, $j_{n,2}$, $j_n$, $\iota_n$, $\Gamma_n$, $R_n$, $M_n$, $C_n$ and, if $n$ is even, $\mu_n$. If $X$ is nonsplitting, we choose $Y_n$ such that the conclusion of Proposition~\ref{prop:force} holds for $\mathfrak S_n$ and $\varepsilon_n$ with a number $\varpi_n>0$.

It remains to specify $\Lambda_n$. Let $d_n$ be the dimension of the blocks of $E_n$. Let $c_n\ge1$ be a number with the following properties, where $a\in\mathcal L_n$ and $s\in\{-,+\}$ are arbitrary:
\begin{gather}
\sum_{i\in\mathcal L_n}\|\mathsf R_i\|+\sum_{j\in\mathcal L_n}\|\mathsf C_j\|\le c_n\quad\text{on }E_n,\label{eq:c1}\\
\|P_{(E_n)_s[a]}v\|\le(1-c_n^{-1})\|v\|\quad\text{for }v\text{ in a block that is not contained in }(E_n)_s[a],\label{eq:c2}\\
|b_0|+|b_1|+\|G\|\le c_n\|b_0+b_1S_n+G\|\quad\text{for }b_0,b_1\in\C\text{ and }G\in\mathcal J(E_n).\label{eq:c3}
\end{gather}
Such a number exists. For~\eqref{eq:c2} note that a block that is not contained in $(E_n)_s[a]$ has the intersection $0$ with this space, and for~\eqref{eq:c3} that $d_n\ge3$, so that $1$, $S_n$ and the operators in $\mathcal J(E_n)$ are linearly independent on each block. By compactness there is $\beta_n\in(0,1]$ with the following property: if $D\in\mathcal B(E_n)$, $\|D\|\le1$, $\|DS_n-S_nD\|\le\beta_n$ and $\|DG-GD\|\le\beta_n$ for all $G\in\mathcal J(E_n)_1$, then there is an operator $D_1$ on $E_n$ with $\|D_1\|\le1$ and $\|D-D_1\|\le\frac1{n+1}$ that commutes with $S_n$ and with all elements of $\mathcal J(E_n)$. By Lemma~\ref{lem:small} there is a polynomial $\hat z_n$ with $\hat z_n\equiv z$ modulo $z^{d_n}$ and $\sup_\Sigma|\hat z_n|\le\beta_n/(4(n+1)c_n)$; so $\hat z_n(S_n)=S_n$. Let $\Lambda_n$ be the maximum of the following numbers:
\begin{itemize}
\item $n+1$ and $\sup\{\|(S_n-\zeta)^{-1}\|:\zeta\in\C,\ \dist(\zeta,\Sigma)\ge\frac1{n+1}\}$, used for the spectrum of $T$; the supremum is finite, since $S_n$ is nilpotent and $0\in\Sigma$;
\item $\beta_n^{-1}c_n(1+|\hat z_n|_1)$, used in Section~\ref{sec:spaces}, in Lemma~\ref{lem:poly} and in Proposition~\ref{prop:comm};
\item $\Lambda_{n-1}$ and $C_{n-1}/\varepsilon_{n-1}$ if $n\ge1$, used in Lemma~\ref{lem:cert};
\item $(\mu_{n-1}\varepsilon_{n-1}^2)^{-1}$ if $n$ is odd, used in the proof of Proposition~\ref{prop:pair};
\item $\varpi_{n-1}^{-1}$ if $n\ge1$ and $X$ is nonsplitting, used in the proof of Theorem~\ref{thm:hull}.
\end{itemize}

Let $\rho_n=2\varrho_n+\eta_{n+1}^{1/2}$. Since $\Lambda_n$ is increasing in $n$, \eqref{eq:small} gives
\begin{equation}\label{eq:gamma}
\gamma_n:=\sum_{m\ge n}\delta_m\le2^{-n-5}\Lambda_n^{-1},\qquad\bar\rho_n:=\sum_{m\ge n}\rho_m\le2^{-n-3}\Lambda_n^{-1}.
\end{equation}
In particular $C_{n-1}\gamma_n\le\varepsilon_{n-1}$ for $n\ge1$. The dimensions $d_n$ are strictly increasing.

\subsection{The limit}\label{ss:limit}
We regard $E_n$ as a subspace of $E_{n+1}$ by means of the isometry $\iota_n$. Let $\HH$ be the completion of $\bigcup_nE_n$, a separable infinite-dimensional Hilbert space. We have $\Gamma_n(G)\iota_n=\iota_nG$ for $G\in\mathcal B(E_n)$, and $\Gamma_n$ is an isometric homomorphism with $\Gamma_n(G)^*=\Gamma_n(G^*)$. Hence for $G\in\mathcal B(E_n)$ the operators $\Gamma_{m-1}\cdots\Gamma_n(G)$ on $E_m$, $m\ge n$, define an operator $\hat G$ on $\HH$ with $\hat G|_{E_n}=G$ and $\|\hat G\|=\|G\|$. On $E_m$ the operator $\hat G$ is an orthogonal sum of copies of $G$ and of $0$. For $m\ge n$ let $\tilde\Gamma_m(G)=\Gamma_m(G)+M_m$ for $G\in\mathcal B(E_m)$. Since $R_m$ is orthogonal to the range of $\iota_m$, we also have $\tilde\Gamma_m(G)\iota_m=\iota_mG$. So the operators $\tilde\Gamma_{m-1}\cdots\tilde\Gamma_n(S_n)$ on $E_m$ define an operator $\tilde S_n$ on $\HH$ with $\tilde S_n|_{E_n}=S_n$ and $\|\tilde S_n\|\le1$. On $E_m$ it is the orthogonal sum of copies of $S_n$, of copies of the operators $M_l$, $n\le l<m$, and of $0$. By Proposition~\ref{prop:next}(a)
\[
\|\tilde S_{n+1}-\tilde S_n\|=\|S_{n+1}-\tilde\Gamma_n(S_n)\|\le\delta_n .
\]
Therefore the limit
\begin{equation}\label{eq:T}
T=\lim_n\tilde S_n\quad\text{exists in norm, and}\quad\|T-\tilde S_n\|\le\gamma_n,\quad\|T\|\le1 .
\end{equation}

\begin{lemma}\label{lem:cert}
Let $n\ge0$ and let $q$ be a polynomial with $q(0)=0$. Then $\|\widehat{q(S_n)}-q(T)\|\le|q|_1\gamma_n+\sup_\Sigma|q|$. In particular, if $n\ge1$, $|q|_1\le C_{n-1}$ and $\sup_\Sigma|q|\le\varepsilon_{n-1}$, then $\|\widehat{q(S_n)}-q(T)\|\le2\varepsilon_{n-1}$.
\end{lemma}

\begin{proof}
By~\eqref{eq:price} and~\eqref{eq:T}, $\|q(\tilde S_n)-q(T)\|\le|q|_1\gamma_n$. On $E_m$ the operator $q(\tilde S_n)-\widehat{q(S_n)}$ is an orthogonal sum of copies of $0$ and of the operators $q(M_l)$, $n\le l<m$, because $q(0)=0$, and $\|q(M_l)\|\le\sup_\Sigma|q|$, as $M_l$ is normal with $\sigma(M_l)\subseteq\Sigma$. The second statement follows from~\eqref{eq:gamma}.
\end{proof}

For $x\in E_{n+1}$ and $\kappa\in\mathcal K_n$ let $\mathsf L_\kappa x=|\mathcal K_n|^{1/2}I_\kappa^*x\in E_n$, and for a family $(y_\kappa)_{\kappa\in\mathcal K_n}$ in $E_n$ let $\Theta[y_\kappa]=|\mathcal K_n|^{-1/2}\sum_\kappa I_\kappa y_\kappa\in E_{n+1}$. Since the ranges of the isometries $I_\kappa$ are orthogonal to each other,
\begin{gather}
\bigl\|\Theta[y_\kappa]\bigr\|^2=\frac1{|\mathcal K_n|}\sum_\kappa\|y_\kappa\|^2,\qquad\Theta[y_\kappa]=x\ \text{ if }y_\kappa=x\text{ for all }\kappa,\label{eq:Theta}\\
\frac1{|\mathcal K_n|}\sum_\kappa\|\mathsf L_\kappa x\|^2\le\|x\|^2\ \ (x\in E_{n+1}),\qquad\mathsf L_\kappa x=x\ \ (x\in E_n),\label{eq:energy}\\
\Bigl\langle\sum_\kappa I_\kappa G_\kappa I_\kappa^*x,y\Bigr\rangle=\frac1{|\mathcal K_n|}\sum_\kappa\ip{G_\kappa\mathsf L_\kappa x}{\mathsf L_\kappa y}\ \ (x,y\in E_{n+1},\ G_\kappa\in\mathcal B(E_n)).\label{eq:average}
\end{gather}
The index $n$ is determined by the index set of the family. For $\kappa=(\sigma,\alpha)$ we write $t_\kappa=t_\alpha$, $\varphi_\kappa=\varphi_\alpha$ and $c_{L,\kappa}=c_{L,\alpha}$.

\section{The subspaces}\label{sec:spaces}

\subsection{The projections \texorpdfstring{$P_z$}{Pz}}
For $z\in X$, $n\ge0$ and $t\in[0,1)$ let $p^n_t(z)$ be the orthogonal projection of $\HH$ onto $(E_n)_{s_n}[\langle z\rangle^n_t]$.

The arguments for parts~(b)--(d) of Proposition~\ref{prop:Pz} are those of \cite[Lemma~5.7]{YR26}. The convergence is proved by averages over many copies.

\begin{lemma}\label{lem:one}
Let $n\ge0$ and $x\in E_n$. The map $\Theta$ is applied to families with the index set $\mathcal K_n$.
\begin{enumerate}[label=(\alph*)]
\item $\bigl\|P_{(E_{n+1})_s[L]}x-\Theta[p^n_{t_\kappa}(c_{L,\kappa})x]\bigr\|\le\rho_n\|x\|$ for all $L\in\mathcal L_{n+1}$ and $s\in\{-,+\}$.
\item $\bigl\|p^m_t(z)x-\Theta[p^n_{t_\kappa}(z)x]\bigr\|\le\bar\rho_n\|x\|$ for all $z\in X$, $m>n$ and $t\in[0,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $L\in\mathcal L_{n+1}$ and $x'=\Theta[P_{(E_n)_{s_n}[\varphi_\kappa(L)]}x]$. By Proposition~\ref{prop:next}(c) the distance of $x'$ from $(E_{n+1})_-[L]$ and the distance of $x-x'$ from $E_{n+1}\ominus(E_{n+1})_+[L]$ are at most $\varrho_n\|x\|$. Since $(E_{n+1})_-[L]\subseteq(E_{n+1})_+[L]$, the projection $P$ onto each of these two spaces satisfies $\|Px'-x'\|\le\varrho_n\|x\|$ and $\|P(x-x')\|\le\varrho_n\|x\|$. So
\begin{equation}\label{eq:onelevel}
\bigl\|P_{(E_{n+1})_s[L]}x-\Theta[P_{(E_n)_{s_n}[\varphi_\kappa(L)]}x]\bigr\|\le2\varrho_n\|x\|\qquad(L\in\mathcal L_{n+1},\ s\in\{-,+\}).
\end{equation}

(a) By~\ref{p2} we have $\varphi_\kappa(L)=\langle c_{L,\kappa}\rangle^n_{t_\kappa}$, and hence $P_{(E_n)_{s_n}[\varphi_\kappa(L)]}x=p^n_{t_\kappa}(c_{L,\kappa})x$, for all but at most $\eta_{n+1}|\mathcal K_n|$ indices $\kappa$. For the other indices the norm of the difference of these two vectors is at most $\|x\|$, because the difference of two orthogonal projections has norm at most $1$. Hence by~\eqref{eq:Theta}
\[
\bigl\|\Theta[P_{(E_n)_{s_n}[\varphi_\kappa(L)]}x]-\Theta[p^n_{t_\kappa}(c_{L,\kappa})x]\bigr\|\le\eta_{n+1}^{1/2}\|x\| ,
\]
and the claim follows from~\eqref{eq:onelevel}.

(b) In the same way, with~\ref{p1} instead of~\ref{p2}, we obtain for $L=\langle z\rangle^{n+1}_t$ and $s=s_{n+1}$ that
\begin{equation}\label{eq:onez}
\bigl\|p^{n+1}_t(z)x-\Theta[p^n_{t_\kappa}(z)x]\bigr\|\le\rho_n\|x\|\qquad(z\in X,\ t\in[0,1),\ x\in E_n).
\end{equation}
Let $y=\Theta[p^n_{t_\kappa}(z)x]\in E_{n+1}$. We show by induction on $m>n$ that $\|p^m_t(z)x-y\|\le\sum_{n\le j<m}\rho_j\|x\|$ for all $t$. For $m=n+1$ this is~\eqref{eq:onez}. Suppose that it holds for $m$. By~\eqref{eq:onez} for $m$ instead of $n$ the vector $p^{m+1}_t(z)x$ differs by at most $\rho_m\|x\|$ from $\Theta[p^m_{t_\kappa}(z)x]$, where $\kappa$ runs through $\mathcal K_m$. All entries $p^m_{t_\kappa}(z)x$ of this family have distance at most $\sum_{n\le j<m}\rho_j\|x\|$ from $y$. Since $y\in E_{n+1}\subseteq E_m$, the constant family with the value $y$ is mapped to $y$ by $\Theta$. So the claim for $m+1$ follows from~\eqref{eq:Theta}.
\end{proof}

\begin{proposition}\label{prop:Pz}
For every $z\in X$ and $x\in\HH$ the vectors $p^n_t(z)x$ converge as $n\to\infty$, uniformly in $t\in[0,1)$. The limit is $P_zx$ for an orthogonal projection $P_z$. We have
\begin{equation}\label{eq:Pz}
\bigl\|P_zx-\Theta[p^n_{t_\kappa}(z)x]\bigr\|\le\bar\rho_n\|x\|,\qquad\|P_zx-p^m_t(z)x\|\le2\bar\rho_n\|x\|
\end{equation}
for $z\in X$, $m>n\ge0$, $x\in E_n$ and $t\in[0,1)$, where $\kappa$ runs through $\mathcal K_n$, and
\begin{align}
\|P_zx-x\|&\le\bar\rho_n\|x\|&&\text{for }x\in(E_n)_{s_n}[z_n^-],\label{eq:inner}\\
\|P_zx\|&\le\bar\rho_n\|x\|&&\text{for }x\in E_n\ominus(E_n)_{s_n}[z_n^+].\label{eq:outer}
\end{align}
Moreover, the following holds.
\begin{enumerate}[label=(\alph*)]
\item The map $z\mapsto P_z$ is continuous for the strong operator topology, $P_0=0$ and $P_1=1$.
\item If $a\le b$ in $X$, then $P_a\le P_b$. If $a\not\le b$, then $P_a\not\le P_b$.
\item If $a<b$, then $P_b-P_a$ has infinite rank.
\item The range of $P_z$ belongs to $\Lat T$ for every $z\in X$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $x\in E_n$. By Lemma~\ref{lem:one}(b) we have $\|p^m_t(z)x-p^{m'}_{t'}(z)x\|\le2\bar\rho_n\|x\|$ for all $m,m'>n$ and all $t,t'$. Since $x\in E_j$ for all $j\ge n$ and $\bar\rho_j\to0$, the vectors $p^m_t(z)x$ converge as $m\to\infty$, uniformly in $t$ and $z$, and the limit does not depend on $t$. Since $\bigcup_nE_n$ is dense in $\HH$ and projections have norm at most $1$, the first statement follows, and the limit defines an operator $P_z$. A strong limit of orthogonal projections is an orthogonal projection. The estimates~\eqref{eq:Pz} follow from Lemma~\ref{lem:one}(b). For all $\kappa$ we have $z_n^-\le\langle z\rangle^n_{t_\kappa}\le z_n^+$. Therefore $p^n_{t_\kappa}(z)x=x$ for $x\in(E_n)_{s_n}[z_n^-]$ and $p^n_{t_\kappa}(z)x=0$ for $x\in E_n\ominus(E_n)_{s_n}[z_n^+]$, and~\eqref{eq:inner} and~\eqref{eq:outer} follow from the first estimate in~\eqref{eq:Pz}.

(a) Let $x\in E_n$, $m>n$ and $z\in X$. Choose $t\in[0,1)$ such that none of the numbers $N_m\chi_i(z)+t$, $i\le k_m$, is an integer. Then $\langle z'\rangle^m_t=\langle z\rangle^m_t$ for all $z'$ in a neighbourhood of $z$, and for these $z'$ we have $\|P_{z'}x-P_zx\|\le4\bar\rho_n\|x\|$ by~\eqref{eq:Pz}. Here $n$ can be replaced by any larger number. So $z\mapsto P_zx$ is continuous for all $x\in\bigcup_nE_n$, and by density for all $x\in\HH$. We have $p^n_t(0)=0$ and $p^n_t(1)=P_{E_n}$, since $\langle0\rangle^n_t=\bot$ and $\langle1\rangle^n_t=\top$. Hence $P_0=0$ and $P_1=1$.

(b), (c) If $a\le b$, then $\langle a\rangle^n_t\le\langle b\rangle^n_t$ and $p^n_t(a)\le p^n_t(b)$ for all $n$ and $t$, so $P_a\le P_b$. Now let $a,b\in X$ with $a\not\le b$. By~\eqref{eq:chi} there is $i$ with $\chi_i(a)>\chi_i(b)$. Let $n$ be so large that $k_n\ge i$ and $N_n(\chi_i(a)-\chi_i(b))\ge2$; this is true for all large $n$, since $k_{n+1},N_{n+1}\ge1/\eta_{n+1}\to\infty$. For all $t\in[0,1)$ we have
\[
\lfloor N_n\chi_i(a)\rfloor>N_n\chi_i(a)-1\ge N_n\chi_i(b)+1>\lfloor N_n\chi_i(b)+t\rfloor ,
\]
so $a_n^-\not\le b_n^+$, and $(a_n^-,b_n^+)\in\Omega(\mathcal L_n)$. Let $v\ne0$ be a vector in the block of $E_n$ with this index. This block is contained in $(E_n)_-[a_n^-]\subseteq(E_n)_{s_n}[a_n^-]$, and it is not contained in $(E_n)_{s_n}[b_n^+]$: for $s_n=-$ because $a_n^-\not\le b_n^+$, and for $s_n=+$ because $b_n^+\le b_n^+$. The ranges of all $p^n_t(b)$ are contained in $(E_n)_{s_n}[b_n^+]$. So~\eqref{eq:inner}, \eqref{eq:c2}, \eqref{eq:Pz} and~\eqref{eq:Theta} give
\[
\|P_av\|\ge(1-\bar\rho_n)\|v\|,\qquad\|P_bv\|\le(1-c_n^{-1}+\bar\rho_n)\|v\| .
\]
By~\eqref{eq:gamma} $\bar\rho_n\le c_n^{-1}/4$, and hence $\|P_av\|>\|P_bv\|$ for all $v\ne0$ in this block. So $P_a\not\le P_b$. This proves~(b). If $b<a$, then $a\not\le b$, and $P_a-P_b$ is injective on this block for all large $n$. The dimension $d_n$ of the block tends to $\infty$. Therefore $P_a-P_b$ has infinite rank, and this is~(c) with $a$ and $b$ exchanged.

(d) Let $x=P_zx$ and $x_n=p^n_0(z)x$. Then $x_n\to x$, and $S_nx_n$ lies in $(E_n)_{s_n}[\langle z\rangle^n_0]$, because the blocks are invariant under $S_n$. By~\eqref{eq:T} $S_nx_n=\tilde S_nx_n\to Tx$. So $P_zTx=\lim_np^n_0(z)S_nx_n=\lim_nS_nx_n=Tx$.
\end{proof}

For $z\in X$ let $\HH_z$ be the range of $P_z$.

\subsection{Limits of lower and upper spaces}
By Lemma~\ref{lem:one}(a), for $L\in\mathcal L_n$ and large $n$ the projection of a vector $x$ onto $(E_n)_s[L]$ is close to a vector $\Theta[y_\kappa]$, where each $y_\kappa$ is close to $P_cx$ for some $c\in X$ that depends on $\kappa$, even if $L$ is not an approximation of a point of $X$. This has the following consequence.

\begin{lemma}\label{lem:limits}
Let $\mathcal M$ be an infinite set of positive integers, and let $L_n\in\mathcal L_n$ and $s'_n\in\{-,+\}$ for $n\in\mathcal M$. Let $v,w\in\HH$ with $P_{(E_n)_{s'_n}[L_n]}v\to v$ and $P_{(E_n)_{s'_n}[L_n]}w\to0$ as $n\to\infty$ in $\mathcal M$. Then there is $c\in X$ with $P_cv=v$ and $P_cw=0$ such that the following holds for all $z\in X$: if $L_n\le z_n^+$ for all $n\in\mathcal M$, then $c\le z$, and if $z_n^-\le L_n$ for all $n\in\mathcal M$, then $z\le c$.
\end{lemma}

\begin{proof}
Let $x\in E_m$, $n\ge m+2$, $L\in\mathcal L_n$ and $s\in\{-,+\}$. By Lemma~\ref{lem:one}(a) for $n-1$ and by~\eqref{eq:Pz}
\begin{equation}\label{eq:mix}
\bigl\|P_{(E_n)_s[L]}x-\Theta[p_\kappa x]\bigr\|\le\rho_{n-1}\|x\|,\qquad\|p_\kappa x-P_{c_{L,\kappa}}x\|\le2\bar\rho_m\|x\|,
\end{equation}
where $p_\kappa=p^{n-1}_{t_\kappa}(c_{L,\kappa})$ and $\kappa\in\mathcal K_{n-1}$.

Let $0<\varepsilon\le1$. We choose $m$ and $v',w'\in E_m$ with $\|v-v'\|\le\varepsilon$, $\|w-w'\|\le\varepsilon$ and $\bar\rho_m(\|v'\|+\|w'\|)\le\varepsilon$. Let $n\in\mathcal M$ be large, and let $p_\kappa$ be as above for $L=L_n$. By~\eqref{eq:mix} and the assumptions the norms of $v'-\Theta[p_\kappa v']$ and of $\Theta[p_\kappa w']$ are at most $4\varepsilon$. Since $\Theta$ maps the constant family with the value $v'$ to $v'$, we get from~\eqref{eq:Theta} that the mean of the numbers $\|v'-p_\kappa v'\|^2+\|p_\kappa w'\|^2$ over all $\kappa\in\mathcal K_{n-1}$ is at most $32\varepsilon^2$. Hence there is an index $\kappa$ with $\|v'-p_\kappa v'\|\le6\varepsilon$ and $\|p_\kappa w'\|\le6\varepsilon$. Let $c(n)=c_{L_n,\kappa}$ for this index. By~\eqref{eq:mix}
\begin{equation}\label{eq:cn}
\|v-P_{c(n)}v\|\le10\varepsilon,\qquad\|P_{c(n)}w\|\le10\varepsilon .
\end{equation}
If $z\in X$ and $L_n\le z_n^+$, then $c(n)\preceq_{\eta_n}z$ by~\ref{p3}, because $z_n^+=\langle z\rangle^n_t$ for some $t$. If $z_n^-\le L_n$, then $z\preceq_{\eta_n}c(n)$. Let $c^\varepsilon$ be a cluster point of the sequence $(c(n))$. Then~\eqref{eq:cn} holds for $c^\varepsilon$ instead of $c(n)$, since $z\mapsto P_z$ is continuous. Since $\eta_n\to0$, we have $c^\varepsilon\le z$ for all $z$ with the first property in the lemma, and $z\le c^\varepsilon$ for all $z$ with the second one. A cluster point $c$ of $c^\varepsilon$ for $\varepsilon\to0$ has the required properties.
\end{proof}

\subsection{Intersections and sums}

\begin{proposition}\label{prop:lattice}
For all $a,b\in X$ we have
\[
\HH_a\cap\HH_b=\HH_{a\wedge b}\qquad\text{and}\qquad\overline{\HH_a+\HH_b}=\HH_{a\vee b} .
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:Pz}(b) $\HH_{a\wedge b}\subseteq\HH_a\cap\HH_b$ and $\HH_a+\HH_b\subseteq\HH_{a\vee b}$.

\emph{Intersections.} Let $v\in\HH_a\cap\HH_b$, let $n$ be even, $x_n=P_{E_n}v$ and $L_n=a_n^+\wedge b_n^+\in\mathcal L_n$. For $y\in E_n\ominus(E_n)_-[a_n^+]$ we have $|\ip{x_n}y|=|\ip v{P_ay}|\le\bar\rho_n\|v\|\|y\|$ by~\eqref{eq:outer}, since $s_n=-$. So the distance of $x_n$ from $(E_n)_-[a_n^+]$ is at most $\bar\rho_n\|v\|$, and the same holds for $b$. If $i\in\mathcal L_n$ and $i\not\le L_n$, then $i\not\le a_n^+$ or $i\not\le b_n^+$, so $\mathsf R_i$ vanishes on $(E_n)_-[a_n^+]$ or on $(E_n)_-[b_n^+]$, and $\|\mathsf R_ix_n\|\le\|\mathsf R_i\|\bar\rho_n\|v\|$. Since $x_n=\sum_i\mathsf R_ix_n$, \eqref{eq:c1} and~\eqref{eq:gamma} give
\[
\dist\bigl(x_n,(E_n)_-[L_n]\bigr)\le c_n\bar\rho_n\|v\|\le2^{-n-3}\|v\| .
\]
Hence $P_{(E_n)_-[L_n]}v\to v$ as $n\to\infty$, $n$ even. Since $L_n\le a_n^+$ and $L_n\le b_n^+$, Lemma~\ref{lem:limits} with $w=0$ gives $c\in X$ with $c\le a$, $c\le b$ and $P_cv=v$. Therefore $v\in\HH_c\subseteq\HH_{a\wedge b}$.

\emph{Sums.} Let $w\in\HH$ be orthogonal to $\HH_a$ and $\HH_b$, let $n$ be odd, $x_n=P_{E_n}w$ and $L_n=a_n^-\vee b_n^-\in\mathcal L_n$. For $y\in(E_n)_+[a_n^-]$ we have $|\ip{x_n}y|=|\ip w{y-P_ay}|\le\bar\rho_n\|w\|\|y\|$ by~\eqref{eq:inner}, since $s_n=+$, and the same holds for $b$. The space $(E_n)_+[L_n]$ is the sum of the columns $j$ with $L_n\not\le j$, that is, with $a_n^-\not\le j$ or $b_n^-\not\le j$. Hence $|\ip{x_n}{\mathsf C_jy}|\le\bar\rho_n\|w\|\|\mathsf C_j\|\|y\|$ for $y\in(E_n)_+[L_n]$ and all $j$. Summation over $j$ gives
\[
\|P_{(E_n)_+[L_n]}w\|\le c_n\bar\rho_n\|w\|\le2^{-n-3}\|w\| ,
\]
and this tends to $0$ as $n\to\infty$, $n$ odd. Since $a_n^-\le L_n$ and $b_n^-\le L_n$, Lemma~\ref{lem:limits} with $v=0$ gives $c\in X$ with $a\le c$, $b\le c$ and $P_cw=0$. So $w$ is orthogonal to $\HH_c\supseteq\HH_{a\vee b}$. This shows that $\HH_{a\vee b}\subseteq\overline{\HH_a+\HH_b}$.
\end{proof}

\section{There are no other invariant subspaces}\label{sec:excl}

\begin{proposition}\label{prop:pair}
Let $v,w\in\HH$. If $\ip{q(T)v}w=0$ for all polynomials $q$, then there is $c\in X$ with $v\in\HH_c$ and $w\perp\HH_c$.
\end{proposition}

For the operators in \cite{YR26} and \cite{Tom26d} the corresponding statements are \cite[Lemma~5.9]{YR26} and \cite[Proposition~7.2]{Tom26d}.

\begin{proof}
Suppose that there is no such $c$. First we show that there are $\varepsilon\in(0,1]$ and $n_0$ such that for all $n\ge n_0$ and all $a\in\mathcal L_n$
\begin{equation}\label{eq:pair}
\dist(v,(E_n)_-[a])\ge\varepsilon\quad\text{or}\quad\dist(w,E_n\ominus(E_n)_+[a])\ge\varepsilon .
\end{equation}
If this is false, there are an infinite set $\mathcal M$ of positive integers and elements $L_n\in\mathcal L_n$, $n\in\mathcal M$, such that
\[
\dist(v,(E_n)_-[L_n])\to0\quad\text{and}\quad\dist(w,E_n\ominus(E_n)_+[L_n])\to0\qquad(n\to\infty\text{ in }\mathcal M).
\]
Therefore $P_{(E_n)_-[L_n]}v\to v$ and $P_{(E_n)_+[L_n]}w\to0$, and hence also $P_{(E_n)_-[L_n]}w\to0$. By Lemma~\ref{lem:limits} there is $c\in X$ with $P_cv=v$ and $P_cw=0$. This contradicts our assumption.

The remaining steps are taken from Liu and Guo \cite{LG26}; the underlying argument originates in \cite{A5}. The cases $c=0$ and $c=1$ show that $v\ne0$ and $w\ne0$. Let $r=\varepsilon/4$. For vectors $x,y$ let $\|(x,y)\|^2=\|x\|^2+\|y\|^2$. Choose an even number $n\ge n_0$ so large that $\varepsilon_n\le r$ and $\max(\|(v,w)\|,\|v\|+2r,\|w\|+2r)\le1/\varepsilon_n$, and that there are $v^\circ,w^\circ\in E_n$ with $\|v^\circ-v\|,\|w^\circ-w\|<r/4$. Put $\mu=\mu_n$ and $\lambda=\mu/r^2$.

\emph{Step 1. For all $x,y\in E_{n+1}$ there is $U\in\mathcal J(E_{n+1})_1$ with}
\[
\mu\le\operatorname{Re}\ip{Ux}y+\lambda\,\|(x-v^\circ,y-w^\circ)\|^2.
\]
If $\|(x-v^\circ,y-w^\circ)\|\ge r$, take $U=0$. Otherwise $\|x\|,\|y\|\le1/\varepsilon_n$. We show that~\eqref{eq:sep} holds for the step from $E_n$ to $E_{n+1}$ and $\varepsilon=\varepsilon_n$; then Proposition~\ref{prop:next}(d) gives $U$. Let $v_1\in E_n^{\mathcal A_{n+1}}\subseteq Y_n$ be the vector all of whose components are $|\mathcal A_{n+1}|^{-1/2}v^\circ$, and define $w_1$ in the same way with $w^\circ$. So $v^\circ=\iota_nv^\circ=j_nv_1$ and $\sqrt2j_{n,1}^*v^\circ=v_1$, and similarly $w^\circ=j_nw_1$ and $\sqrt2j_{n,2}^*w^\circ=w_1$. Let $a\in\mathcal L_{n+1}$. Since $j_n$ is compatible,
\[
\dist(v_1,(Y_n)_-[a])=\dist(v^\circ,j_n(Y_n)_-[a])\ge\dist(v^\circ,(E_{n+1})_-[a])\ge\dist(v,(E_{n+1})_-[a])-\tfrac r4
\]
and $\|\sqrt2j_{n,1}^*x-v_1\|\le\sqrt2\|x-v^\circ\|\le\sqrt2r$. Hence the distance of $\sqrt2j_{n,1}^*x$ from $(Y_n)_-[a]$ is at least $\dist(v,(E_{n+1})_-[a])-2r$. In the same way the distance of $\sqrt2j_{n,2}^*y$ from $Y_n\ominus(Y_n)_+[a]$ is at least $\dist(w,E_{n+1}\ominus(E_{n+1})_+[a])-2r$, because $j_n$ maps $Y_n\ominus(Y_n)_+[a]$ into $E_{n+1}\ominus(E_{n+1})_+[a]$. By~\eqref{eq:pair} for $n+1$ at least one of the two distances is at least $4r-2r\ge\varepsilon_n$.

\emph{Step 2. For all $m>n$ and $x,y\in E_m$ there is $U\in\mathcal J(E_m)_1$ with}
\begin{equation}\label{eq:prop}
\mu\le\operatorname{Re}\ip{Ux}y+\lambda\,\|(x-v^\circ,y-w^\circ)\|^2+\sum_{n<l<m}\delta_l\,\|(x,y)\|^2,
\end{equation}
\emph{and for $m>n+1$ this $U$ can be chosen such that $\|\hat U-q(T)\|\le2\varepsilon_{m-1}$ for some polynomial $q$.} For $m=n+1$ this is Step~1. Suppose it holds for $m$, and let $x,y\in E_{m+1}$. For $\kappa\in\mathcal K_m$ apply it to $(\mathsf L_\kappa x,\mathsf L_\kappa y)$, and let $U_\kappa\in\mathcal J(E_m)_1$ be the operator obtained. Take the mean of the inequalities over $\kappa$. By~\eqref{eq:average} the first terms give $\operatorname{Re}\ip{\sum_\kappa I_\kappa U_\kappa I_\kappa^*x}y$. By~\eqref{eq:energy} the mean of $\|(\mathsf L_\kappa x,\mathsf L_\kappa y)\|^2$ is at most $\|(x,y)\|^2$, and since $\mathsf L_\kappa v^\circ=v^\circ$ and $\mathsf L_\kappa w^\circ=w^\circ$, the mean of $\|(\mathsf L_\kappa x-v^\circ,\mathsf L_\kappa y-w^\circ)\|^2$ is at most $\|(x-v^\circ,y-w^\circ)\|^2$. Let $U=q(S_{m+1})\in\mathcal J(E_{m+1})_1$ with $q$ from Proposition~\ref{prop:next}(b) for the family $(U_\kappa)$. Replacing $\sum_\kappa I_\kappa U_\kappa I_\kappa^*$ by $U$ changes the first term by at most $\delta_m\|x\|\|y\|\le\delta_m\|(x,y)\|^2$. This gives~\eqref{eq:prop} for $m+1$, and the last claim follows from Lemma~\ref{lem:cert}.

\emph{Step 3: conclusion.} Let $x_m,y_m\in E_m$ with $x_m\to v$, $y_m\to w$, and let $U_m\in\mathcal J(E_m)_1$ and $q_m$ be as in Step~2 for $(x_m,y_m)$, $m>n+1$. We have $\ip{q_m(T)v}w=0$. As $\|\hat U_m\|\le1$ and $\hat U_m|_{E_m}=U_m$,
\[
|\ip{U_mx_m}{y_m}|\le\|x_m-v\|\|y_m\|+\|v\|\|y_m-w\|+2\varepsilon_{m-1}\|v\|\|w\|\longrightarrow0 .
\]
By~\eqref{eq:gamma} and the choice of $\Lambda_{n+1}$ we have $\sum_{l>n}\delta_l=\gamma_{n+1}\le\mu\varepsilon_n^2/4$. Passing to the limit in~\eqref{eq:prop} we get
\[
\mu\le\lambda\,\|(v-v^\circ,w-w^\circ)\|^2+\frac{\mu\varepsilon_n^2}4\,\|(v,w)\|^2\le\frac\mu{r^2}\cdot\frac{2r^2}{16}+\frac\mu4<\mu ,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} except for the last sentence]
\emph{The lattice.} By Proposition~\ref{prop:Pz}(d) $\HH_a\in\Lat T$ for all $a\in X$. Conversely, let $\mathcal N\in\Lat T$. For $v\in\mathcal N$ let $X_v=\{c\in X:v\in\HH_c\}$. This set contains $1$, it is closed because $z\mapsto P_zv$ is continuous, and $c\wedge c'\in X_v$ for all $c,c'\in X_v$ by Proposition~\ref{prop:lattice}. So the infimum $a(v)$ of $X_v$ is the limit of a net in $X_v$, see Subsection~\ref{ss:incr}, and $a(v)\in X_v$. Hence $v\in\HH_{a(v)}$.

We show that $\HH_{a(v)}\subseteq\mathcal N$. Let $w\in\mathcal N^\perp$. Then $\ip{q(T)v}w=0$ for all polynomials $q$, and Proposition~\ref{prop:pair} gives $c\in X$ with $v\in\HH_c$ and $w\perp\HH_c$. Now $a(v)\le c$, so $\HH_{a(v)}\subseteq\HH_c$ and $w\perp\HH_{a(v)}$. Since $w\in\mathcal N^\perp$ was arbitrary, $\HH_{a(v)}\subseteq\mathcal N$.

Let $b$ be the supremum of the set $\{a(v):v\in\mathcal N\}$. It is the supremum of the directed set of all elements $a(v_1)\vee\dots\vee a(v_l)$ with $l\ge1$ and $v_1,\dots,v_l\in\mathcal N$, and hence the limit of this set, regarded as a net. By Proposition~\ref{prop:lattice} the corresponding subspaces $\overline{\HH_{a(v_1)}+\dots+\HH_{a(v_l)}}$ are contained in $\mathcal N$. Since $z\mapsto P_z$ is continuous, $\HH_b\subseteq\mathcal N$. On the other hand every $v\in\mathcal N$ belongs to $\HH_{a(v)}\subseteq\HH_b$. Therefore $\mathcal N=\HH_b$, and $\Lat T=\{\HH_a:a\in X\}$.

\emph{Order and topology.} By Proposition~\ref{prop:Pz} we have $\HH_a\subseteq\HH_b$ if and only if $a\le b$; in particular $a\mapsto\HH_a$ is injective, and for $a<b$ the dimension of $\HH_b\ominus\HH_a$ is infinite. The map $a\mapsto P_a$ is continuous and bijective from the compact space $X$ onto the Hausdorff space $\Lat T$. So it is a homeomorphism. Since $\HH$ is separable and infinite-dimensional, we may identify it with $\ell^2$.

\emph{The spectrum.} Let $\lambda\in\Sigma$. For odd $n$ there are $\zeta_n\in\Xi_n$ with $|\zeta_n-\lambda|\le\frac1{n+1}$ and a unit vector $g_n\in R_n\subseteq E_{n+1}$ with $M_ng_n=\zeta_ng_n$, and by Proposition~\ref{prop:next}(a)
\[
\|(T-\lambda)g_n\|\le\|(T-\tilde S_{n+1})g_n\|+\|(S_{n+1}-\tilde\Gamma_n(S_n))g_n\|+|\zeta_n-\lambda|\le\gamma_{n+1}+\delta_n+\tfrac1{n+1} .
\]
Hence $T-\lambda$ is not bounded below. For $\zeta\notin\Sigma$ and $\frac1{n+1}\le\dist(\zeta,\Sigma)$ the operator $\tilde S_n-\zeta$ is, on each $E_m$ with $m\ge n$, an orthogonal sum of copies of $S_n-\zeta$, of the operators $M_l-\zeta$, $n\le l<m$, and of $-\zeta$, and $|\zeta|\ge\dist(\zeta,\Sigma)$ since $0\in\Sigma$. So it is invertible, and the norm of its inverse is at most $\max(n+1,\|(S_n-\zeta)^{-1}\|)\le\Lambda_n$. Since $\|T-\tilde S_n\|\le\gamma_n<\Lambda_n^{-1}$, $T-\zeta$ is invertible.
\end{proof}

\section{The commutant and reflexivity}\label{sec:refl}

\subsection{The commutant and reducing subspaces}
Let $T$ be the operator of Section~\ref{sec:operator}. The following lemma shows that certain operators on the finite-dimensional spaces $E_n$ can be approximated by polynomials in $T$ whose norms are not much larger. Compare \cite[Lemma~5.5]{YR26} and a part of the proof of \cite[Lemma~5.15]{YR26}. We write $\hat S_n$ for the operator $\hat G$ of Subsection~\ref{ss:limit} with $G=S_n$.

\begin{lemma}\label{lem:poly}
Let $n\ge0$. Then
\begin{equation}\label{eq:hatS}
\|\hat z_n(T)-\hat S_n\|\le\tfrac12\beta_n,\qquad\dist\bigl(\hat G,\{q(T):q\in z^2\C[z]\}\bigr)\le\tfrac12\beta_n\quad(G\in\mathcal J(E_n)_1).
\end{equation}
Let $D'=b_0+b_1S_n+G$ with $b_0,b_1\in\C$, $G\in\mathcal J(E_n)$ and $\|D'\|\le2$. There is a polynomial $p$ with $\|p(T)\|\le\|D'\|+\frac1{n+1}$ and $\|p(T)x-D'x\|\le\frac1{n+1}\|x\|$ for $x\in E_n$.
\end{lemma}

\begin{proof}
Note that $2^{-n}\le\frac2{n+1}$. Since $\hat z_n(0)=0$ and $\hat z_n(S_n)=S_n$, Lemma~\ref{lem:cert}, \eqref{eq:gamma} and the choice of $\Lambda_n$ give
\[
\|\hat z_n(T)-\hat S_n\|\le|\hat z_n|_1\gamma_n+\frac{\beta_n}{4(n+1)c_n}\le\frac{\beta_n}{2(n+1)c_n} .
\]
Let $G\in\mathcal J(E_n)_1$. By Proposition~\ref{prop:next}(b), applied to the constant family with the value $G$, there is $q\in z^2\C[z]$ with $|q|_1\le C_n$, $\sup_\Sigma|q|\le\varepsilon_n$ and $\|q(S_{n+1})-\Gamma_n(G)\|\le\delta_n$. With Lemma~\ref{lem:cert} for $n+1$ we get
\[
\|q(T)-\hat G\|\le\delta_n+2\varepsilon_n\le3\cdot2^{-n-6}\Lambda_n^{-1}\le\frac{\beta_n}{2(n+1)c_n} .
\]
This proves~\eqref{eq:hatS}.

Let $D'$ be as in the second part, and let $D''=b_0+b_1\hat S_n+\hat G$. On $E_m$, $m\ge n$, the operator $D''$ is an orthogonal sum of copies of $D'$ and of $b_0$, and $|b_0|\le\|D'\|$, since $b_1S_n+G$ is nilpotent and so $b_0$ is an eigenvalue of $D'$. Hence $\|D''\|=\|D'\|$, and $D''|_{E_n}=D'$. By~\eqref{eq:c3} $|b_1|+\|G\|\le2c_n$. If $G\ne0$, let $q$ be the polynomial above for $G/\|G\|$ instead of $G$, and let $q=0$ if $G=0$. Then $p=b_0+b_1\hat z_n+\|G\|q$ satisfies
\[
\|p(T)-D''\|\le(|b_1|+\|G\|)\frac{\beta_n}{2(n+1)c_n}\le\frac1{n+1} .\qedhere
\]
\end{proof}

We follow the proof of \cite[Lemma~5.15]{YR26}.

\begin{proposition}\label{prop:comm}
Let $B$ be an operator on $\HH$ that commutes with $T$, and let $\|B\|\le1$. Then $B$ is the limit in the strong operator topology of a sequence $(p_n(T))$ with polynomials $p_n$ and $\limsup_n\|p_n(T)\|\le1$. In particular every operator that commutes with $T$ belongs to $\mathcal W(T)$.
\end{proposition}

\begin{proof}
Let $n\ge1$ and $D=P_{E_n}B|_{E_n}$. For $G=S_n$ and for $G\in\mathcal J(E_n)_1$ the space $E_n$ reduces $\hat G$, and $\hat G|_{E_n}=G$. Hence for every polynomial $q$
\[
DG-GD=P_{E_n}(B\hat G-\hat GB)|_{E_n}=P_{E_n}\bigl(B(\hat G-q(T))-(\hat G-q(T))B\bigr)|_{E_n},
\]
and by~\eqref{eq:hatS} $\|DG-GD\|\le\beta_n$. By the choice of $\beta_n$ there is an operator $D_1$ on $E_n$ with $\|D_1\|\le1$ and $\|D-D_1\|\le\frac1{n+1}$ that commutes with $S_n$ and with all elements of $\mathcal J(E_n)$. By Proposition~\ref{prop:next}(e) for the step from $E_{n-1}$ to $E_n$ there is an operator $D'=b_0+b_1S_n+G$ with $G\in\mathcal J(E_n)$, $\|D'\|\le1+\varepsilon_{n-1}$ and $\|D_1x-D'x\|\le\varepsilon_{n-1}\|x\|$ for $x\in E_{n-1}$; note that $E_{n-1}\subseteq j_{n-1,1}Y_{n-1}+j_{n-1,2}Y_{n-1}$. Let $p_n$ be the polynomial of Lemma~\ref{lem:poly} for $D'$. Then $\|p_n(T)\|\le1+\varepsilon_{n-1}+\frac1{n+1}$. If $x\in E_m$ and $n>m$, then $x\in E_{n-1}$ and
\[
\|p_n(T)x-Bx\|\le\|p_n(T)x-D'x\|+\|D'x-D_1x\|+\|D_1x-Dx\|+\|(1-P_{E_n})Bx\| ,
\]
and this tends to $0$ as $n\to\infty$. Since $\bigcup_mE_m$ is dense in $\HH$ and the operators $p_n(T)$ are uniformly bounded, $p_n(T)\to B$ in the strong operator topology.
\end{proof}

For the operators of \cite{YR26} the next proposition is \cite[Lemma~5.16]{YR26}.

\begin{proposition}\label{prop:reducing}
If $P$ is an orthogonal projection that commutes with $T$, then $P=0$ or $P=1$. Consequently $\mathcal W(T)\cap\mathcal W(T)^*=\C1$.
\end{proposition}

\begin{proof}
Suppose that $P$ commutes with $T$ and $P\ne0,1$. Then $P\HH=\HH_a$ and $(1-P)\HH=\HH_b$ with $a,b\in X\setminus\{0\}$, and $P_aP_b=0$. By the proof of Proposition~\ref{prop:Pz}(b) we have $a_n^-\not\le0_n^+=\bot$ and $b_n^-\not\le\bot$ for all large $n$. Let $e_p\in E_n$, $p\in\Omega(\mathcal L_n)$, be the vectors in Proposition~\ref{prop:next}(f) for the step from $E_{n-1}$ to $E_n$, and let $e=e_{(a_n^-,\bot)}$ and $e'=e_{(b_n^-,\bot)}$. The block with the index $(a_n^-,\bot)$ is contained in $(E_n)_-[a_n^-]\subseteq(E_n)_{s_n}[a_n^-]$, and similarly for $b$. By~\eqref{eq:inner} $\|P_ae-e\|\le\bar\rho_n$ and $\|P_be'-e'\|\le\bar\rho_n$, and since $\ip{P_ae}{P_be'}=0$,
\[
\tfrac12\le\ip e{e'}\le\|e-P_ae\|+\|e'-P_be'\|\le2\bar\rho_n .
\]
This contradicts $\bar\rho_n\le2^{-n-3}$. The set $\mathcal W(T)\cap\mathcal W(T)^*$ is a von Neumann algebra whose elements commute with $T$. So it contains no projections except $0$ and $1$, and it consists of the scalar operators.
\end{proof}

With Propositions~\ref{prop:comm} and~\ref{prop:reducing} the proof of Theorem~\ref{thm:main} is complete.

\subsection{Reflexivity}
For $\Sigma=\{0\}$, inverse limits of finite lattices and countably many sets $\mathsf S$ the following theorem is contained in \cite[Theorem~4(2)]{YR26}; see also \cite[Theorem~6]{YR26}. A countable family of nonsplitting sets $\mathsf S_1,\mathsf S_2,\dots$ is covered by the choice $\mathfrak S_n=\{\bar{\mathsf S}_1,\dots,\bar{\mathsf S}_{n+1}\}$, where $\bar{\mathsf S}$ is the closure of $\mathsf S$; see the proof of Corollary~\ref{cor:hull}.

\begin{theorem}\label{thm:hull}
Let $X$ be a nonsplitting compact ordered lattice with at least two elements. Let $\mathfrak S_0\subseteq\mathfrak S_1\subseteq\cdots$ be nonempty sets whose elements are nonempty closed nonsplitting subsets of $X$, and let each $\mathfrak S_n$ be compact for the Hausdorff metric. Let $\Sigma\subset\C$ be nonempty, compact and connected. The operator $T$ in Theorem~\ref{thm:main} can be chosen such that in addition
\[
\Alg\{\HH_a:a\in\mathsf S\}=\mathcal W(T)\qquad\text{for all }\mathsf S\in\bigcup_n\mathfrak S_n .
\]
\end{theorem}

\begin{proof}
As in Section~\ref{sec:join} we may assume~\eqref{eq:norm}. Let $T$ be the operator of Section~\ref{sec:operator} for the sets $\mathfrak S_n$. Let $\mathsf S\in\mathfrak S_{n_0}$, and let $B\in\Alg\{\HH_a:a\in\mathsf S\}$ with $\|B\|\le1$. We show that $B$ commutes with $T$. By Proposition~\ref{prop:comm} this implies $B\in\mathcal W(T)$, and the theorem follows, since $\mathcal W(T)\subseteq\Alg\Lat T\subseteq\Alg\{\HH_a:a\in\mathsf S\}$.

Let $n\ge n_0$. We regard $Y_n$ as a subspace of $\HH$ by means of the isometry $j_n:Y_n\to E_{n+1}$. Then $E_n$ is identified with the set of all vectors in $V_n=E_n^{\mathcal A_{n+1}}\subseteq Y_n$ whose components are equal to each other; for $x\in E_n$ these components are $|\mathcal A_{n+1}|^{-1/2}x$.

\emph{Step 1. The compression of $B$ to $E_n$.} Let $z\in\mathsf S$, $x\in(Y_n)_-[z_{n+1}^-]$ and $y\in Y_n\ominus(Y_n)_+[z_{n+1}^+]$. Since $j_n$ is compatible, $x\in(E_{n+1})_-[z_{n+1}^-]$ and $y\in E_{n+1}\ominus(E_{n+1})_+[z_{n+1}^+]$. By~\eqref{eq:inner} and~\eqref{eq:outer} for $n+1$ we have $\|P_zx-x\|\le\bar\rho_{n+1}\|x\|$ and $\|P_zy\|\le\bar\rho_{n+1}\|y\|$; note that $(E_{n+1})_-[a]\subseteq(E_{n+1})_+[a]$ for all $a$. Since $BP_z=P_zBP_z$,
\[
|\ip{Bx}y|\le|\ip{B(x-P_zx)}y|+|\ip{BP_zx}{P_zy}|\le2\bar\rho_{n+1}\|x\|\|y\|\le\varpi_n\|x\|\|y\| ,
\]
because $2\bar\rho_{n+1}\le\Lambda_{n+1}^{-1}\le\varpi_n$. So the compression of $B$ to $Y_n$ satisfies~\eqref{eq:tests} for $\mathsf S\in\mathfrak S_n$, and by the choice of $Y_n$ there is $g=(g_\tau)\in\mathfrak M$ with $\|P_{V_n}Bx-gx\|\le\varepsilon_n\|x\|$ for all $x\in V_n$; here $\mathcal T=\mathcal A_{n+1}\times\Omega(\mathcal L_n)$. For $\alpha\in\mathcal A_{n+1}$ let $W_\alpha$ be the operator on $E_n$ that acts on the block with the index $\omega$ as $g_{(\alpha,\omega)}(S_n)$. For $x\in E_n$ the vector $gx\in V_n$ has the components $|\mathcal A_{n+1}|^{-1/2}W_\alpha x$, and the projection of $V_n$ onto $E_n$ replaces all components of a vector by their mean. Hence with the mean $W_n$ of the operators $W_\alpha$ we have
\begin{equation}\label{eq:Wn}
\|P_{E_n}Bx-W_nx\|\le\varepsilon_n\|x\|\quad(x\in E_n),\qquad W_nS_n=S_nW_n .
\end{equation}

\emph{Step 2. $B$ commutes with $T$.} Let $x\in E_m$ and $n\ge\max(m,n_0)$. Since $\|S_n\|\le1$, \eqref{eq:Wn} gives
\[
\|P_{E_n}BS_nx-S_nP_{E_n}Bx\|\le\|P_{E_n}BS_nx-W_nS_nx\|+\|S_nW_nx-S_nP_{E_n}Bx\|\le2\varepsilon_n\|x\| .
\]
By~\eqref{eq:T} $S_nx=\tilde S_nx\to Tx$ and $S_nP_{E_n}Bx=\tilde S_nP_{E_n}Bx\to TBx$ as $n\to\infty$. Hence $BTx=TBx$. Since $\bigcup_mE_m$ is dense in $\HH$, $B$ commutes with $T$.
\end{proof}

If the points $0$ and $1$ are isolated, then one operator $T$ has this property for all nonsplitting sets. For $\Sigma=\{0\}$ and zero-dimensional $X$ with continuous lattice operations the condition on $0$ and $1$ is not needed \cite[Theorem~6]{YR26}. We do not know whether it can be omitted in general; see Remark~\ref{rem:gdelta}.

\begin{corollary}\label{cor:hull}
Let $X$ be a nonsplitting compact ordered lattice with at least two elements such that $0$ and $1$ are isolated points of $X$. The operator $T$ in Theorem~\ref{thm:main} can be chosen such that for every subset $\mathsf S$ of $X$
\[
\Alg\{\HH_a:a\in\mathsf S\}=\mathcal W(T)\quad\Longleftrightarrow\quad\mathsf S\text{ is nonsplitting}.
\]
\end{corollary}

\begin{proof}
We show that the splitting sets form a closed subset of the compact space of all nonempty closed subsets of $X$. Let $\mathsf S_j\to\mathsf S$, and let $p_j>0$ and $q_j<1$ be such that $x\ge p_j$ or $x\le q_j$ for all $x\in\mathsf S_j$. Since $X\setminus\{0\}$ and $X\setminus\{1\}$ are compact, we may assume that $p_j\to p>0$ and $q_j\to q<1$. Every $x\in\mathsf S$ is a limit of elements of $\mathsf S_j$, and hence $x\ge p$ or $x\le q$. Thus the nonsplitting closed sets form an open subset, and this is the union of an increasing sequence of nonempty compact sets $\mathfrak S_n$. Let $T$ be the operator of Theorem~\ref{thm:hull} for this sequence.

Let $\mathsf S\subseteq X$ be nonsplitting, and let $\bar{\mathsf S}$ be its closure. Then $\bar{\mathsf S}$ is nonsplitting and not empty, and $\Alg\{\HH_a:a\in\mathsf S\}=\Alg\{\HH_a:a\in\bar{\mathsf S}\}=\mathcal W(T)$, because $a\mapsto P_a$ is continuous. Now let $\mathsf S$ be splitting, let $p>0$ and $q<1$ be such that $a\ge p$ or $a\le q$ for all $a\in\mathsf S$, and let $u\in\HH_p$ and $v\in\HH_q^\perp$ be nonzero vectors. The operator $Kx=\ip xvu$ leaves $\HH_a$ invariant for every $a\in\mathsf S$: if $a\ge p$, then $u\in\HH_a$, and if $a\le q$, then $K\HH_a=0$. If $K$ belonged to $\mathcal W(T)$, then $K$ would commute with $T$, and the range $\C u$ of $K$ would be an element of $\Lat T$, in contradiction to the infinite dimension of $\HH_b\ominus\HH_0$ for $b>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refl}]
(a) This is Theorem~\ref{thm:hull} for $\mathfrak S_n=\{X\}$.

(b) Let $a\mapsto\HH_a$ be an isomorphism of the ordered set $X$ onto $\Lat T$, let $p$ and $q$ be as in the definition of a splitting set for $\mathsf S=X$, and let $K$ be the operator in the preceding proof. Then $K\in\Alg\Lat T$, and the same argument shows that $K\notin\mathcal W(T)$. This is the proof of \cite[Lemma~2.1]{YR26}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:KS}]
The following argument is adapted from \cite[Section~7]{YR26}. Let $X$ be the disjoint union of $Z$ and two further points $0$ and $1$, which are isolated, with the order in which $0$ is the least element, $1$ is the greatest element and the points of $Z$ are pairwise incomparable. This is a compact ordered lattice. If $p>0$ and $q<1$, then at most one point $x$ of $Z$ satisfies $x\ge p$, and at most one satisfies $x\le q$. Hence a subset of $X$ is nonsplitting if it contains three points of $Z$, and otherwise it is splitting. Therefore for $\Sigma=\{0\}$ Corollary~\ref{cor:hull} gives a quasinilpotent operator $T$ with $\Lat T=\{0,\HH\}\cup\{\HH_x:x\in Z\}$, where $x\mapsto\HH_x$ is a homeomorphism of $Z$ onto its image, such that for a set $\mathsf S\subseteq Z$ we have $\mathcal W(T)=\Alg\{\HH_x:x\in\mathsf S\}$ if and only if $\mathsf S$ has at least three elements. Moreover, $\HH_x\cap\HH_y=0$ and $\overline{\HH_x+\HH_y}=\HH$ if $x\ne y$.

The algebra $\mathcal A=\mathcal W(T)$ is abelian, since multiplication by a fixed operator is continuous for the weak operator topology. We have $\Lat\mathcal A=\Lat T$ and $\mathcal A=\Alg\Lat T$, so $\mathcal A$ is reflexive. By Proposition~\ref{prop:reducing} $\mathcal A\cap\mathcal A^*=\C1$.

Finally let $\mathcal D\ne\mathcal A$ be a reflexive algebra that contains $\mathcal A$. Then $\Lat\mathcal D\subseteq\Lat\mathcal A$. If $\Lat\mathcal D$ contained three nontrivial subspaces, then $\mathcal D$ would be contained in the algebra $\Alg$ of these three subspaces, which is $\mathcal A$. Hence there are $x,y\in Z$ with $\Lat\mathcal D\subseteq\{0,\HH_x,\HH_y,\HH\}$, and $\mathcal D=\Alg\Lat\mathcal D$ contains the commutant $\{P_x,P_y\}'$. Since this commutant is invariant under $A\mapsto A^*$, it is contained in $\mathcal D\cap\mathcal D^*$. It does not consist of scalar operators only, because otherwise the von Neumann algebra generated by $P_x$ and $P_y$ would be $\mathcal B(\HH)$; but two projections that leave no nontrivial closed subspace invariant act on a space of dimension at most $2$, see \cite{Hal69}. Hence $\mathcal D\cap\mathcal D^*\ne\mathcal A\cap\mathcal A^*$, and $\mathcal A$ is maximal.
\end{proof}

\section{Examples and questions}\label{sec:rem}

\subsection{Closed subgroups of \texorpdfstring{$\R$}{R}}\label{ss:subR}

For elements $a,b$ of a complete lattice one says that $a$ is \emph{way below} $b$ if every directed set with a supremum $\ge b$ contains an element $\ge a$. The lattice is \emph{continuous} if every element $b$ is the supremum of a directed set of elements way below $b$. A \emph{basis} is a set $B$ such that every element $b$ is the supremum of a directed set of elements of $B$ way below $b$. An element that is way below itself is called \emph{compact}, and the lattice is \emph{algebraic} if the compact elements form a basis; see \cite{GHKLMS}. Let $\mathcal L$ be the lattice of closed subgroups of $\R$.

\begin{remark}\label{rem:subR}
Neither $\mathcal L$ nor its dual is a continuous lattice. The groups $2^{-m}\mathbb Z$, $m\ge1$, form an increasing sequence with supremum $\R$, and so do the groups $2^{-m}\sqrt2\,\mathbb Z$. If $a\in\mathcal L$ is way below $\R$, then $a$ is contained in a group of each of these two sequences, and hence $a=0$. This shows that $\mathcal L$ is not continuous. Similarly, the groups $2^m\mathbb Z$ and the groups $2^m\sqrt2\,\mathbb Z$ form decreasing sequences with infimum $0$. If $a\in\mathcal L$ is way below $0$ in the dual lattice, then $a$ contains a group of each of these two sequences, and hence $a=\R$. Therefore the dual of $\mathcal L$ is not continuous.
\end{remark}

\begin{proposition}\label{prop:two}
As an ordered set $\mathcal L$ is isomorphic to an inverse limit of a sequence of finite lattices as in \cite[Theorem~4]{YR26}, that is, with increasing surjective connecting maps that preserve the least and the greatest elements.
\end{proposition}

The proof is given in Appendix~\ref{app:examples}.

Hence the ordered set $\mathcal L$ of closed subgroups of $\R$ has two compact metrizable topologies for which the order is closed: with the Chabauty topology it is an arc, and with the topology of the inverse limit it is zero-dimensional. By Theorem~\ref{thm:main} there are operators $T$ and $T'$ on $\ell^2$ such that $\Lat T$ and $\Lat T'$ are isomorphic to $\mathcal L$ with these two topologies.

If $X$ is a continuous lattice with a countable basis, then the Lawson topology is determined by the order, and by \cite[Theorem~A]{Tom26c} there is an operator $T$ such that every isomorphism of $X$ onto $\Lat T$ is a homeomorphism for this topology. The operator in Theorem~\ref{thm:main}, for $X$ with the Lawson topology, also has this property, because two such isomorphisms differ by an automorphism of the ordered set $X$, which is a homeomorphism for the Lawson topology. Other topologies are possible also in this case; see the example after Theorem~A in \cite{Tom26c}.

\subsection{Linear subspaces of \texorpdfstring{$\R^n$}{Rn}}

\begin{proposition}\label{prop:Rn}
Let $n\ge3$, and let $\mathcal L$ be the lattice of all linear subspaces of $\R^n$.
\begin{enumerate}[label=(\alph*)]
\item Neither $\mathcal L$ nor its dual has a countable basis. So $\mathcal L$ is not isomorphic to any of the lattices in \cite[Theorem~A]{Tom26c} or to their duals, and in particular not to any algebraic lattice with countably many compact elements.
\item There is no zero-dimensional compact metrizable topology on $\mathcal L$ for which the order is closed. Therefore $\mathcal L$ is not isomorphic to an inverse limit of finite lattices as in \cite[Theorem~4]{YR26}.
\end{enumerate}
\end{proposition}

The proof is given in Appendix~\ref{app:examples}. For~(a) one only has to note that every directed subset of $\mathcal L$ has a greatest element, and for~(b) we show that the Borel structure of such a topology is the usual one, and use Baire category arguments.

\begin{remark}
Let $n\ge2$, and let $\mathcal L$ be the lattice of all linear subspaces of $\R^n$. The usual topology is not the only compact metrizable topology on $\mathcal L$ for which the order is closed. Let $p_0$ be a subspace of dimension $1$, and transport the usual topology by the bijection of $\mathcal L$ that exchanges $0$ and $p_0$ and fixes all other elements. For the new topology $p_0$ is isolated, and a sequence of subspaces different from $p_0$ that converges to $p_0$ in the usual topology converges to $0$. The order is closed for this topology. To see this, let $a_j\le b_j$, and let $a_j\to a$ and $b_j\to b$ for the new topology. If $a_j=0$ or $a_j=b_j$ for infinitely many $j$, then $a\le b$. Otherwise $\dim b_j\ge2$ for all large $j$, so $b$ is also the limit of $(b_j)$ in the usual topology, and $a$ is $0$ or the limit of $(a_j)$ in the usual topology; so again $a\le b$. Since $0$ is isolated in the usual topology but not in the new one, no automorphism of the ordered set $\mathcal L$ transforms one topology into the other one. So by Theorem~\ref{thm:main} there are two operators on $\ell^2$ whose lattices are isomorphic to $\mathcal L$ as ordered sets, but no order isomorphism between these two lattices is a homeomorphism.
\end{remark}

\subsection{Splitting and nonsplitting lattices}

\begin{proposition}\label{prop:split}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Every finite distributive lattice with at least two elements is splitting. A compact ordered lattice with at least two elements in which any two elements are comparable is splitting.
\item Let $X$ be a compact ordered lattice with at least two elements in which any two elements different from $0$ and $1$ are incomparable. Then $X$ is nonsplitting if and only if it has at least three elements different from $0$ and $1$.
\item The lattice of all linear subspaces of $\R^n$, $n\ge1$, is nonsplitting if and only if $n\ge2$.
\item The lattice of all closed subgroups of $\R^n$, $n\ge1$, is nonsplitting.
\item Let $Y$ be a nonempty second countable locally compact Hausdorff space. The lattice of all open subsets of $Y$ is nonsplitting if and only if $Y$ has no isolated points.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $X$ be a finite distributive lattice, $0\ne1$, and let $p$ be a minimal element of $X\setminus\{0\}$. If $p\le x\vee y$, then $p=(p\wedge x)\vee(p\wedge y)$, and so $p\le x$ or $p\le y$. Hence the finite set $\{x\in X:x\not\ge p\}$, which contains $0$ and does not contain $1$, is closed under suprema and has a greatest element $q<1$. In the second case take $p=q=a$ if there is an element $a$ different from $0$ and $1$, and otherwise $p=1$ and $q=0$.

(b) If $p>0$ and $q<1$, then at most one element $x$ different from $0$ and $1$ satisfies $x\ge p$, and at most one satisfies $x\le q$. Conversely, if $a$ and $b$ are the only elements different from $0$ and $1$, take $p=a$ and $q=b$; if there is at most one such element, see~(a).

(c) For $n=1$ see~(a). Let $n\ge2$, let $p\ne0$ and $q\ne\R^n$ be linear subspaces, and let $u\in p$, $u\ne0$. Since $\R^n$ is not the union of $q$ and $\R u$, there is $v\in\R^n\setminus q$ with $u\notin\R v$. Then $p\not\subseteq\R v$ and $\R v\not\subseteq q$.

(d) Let $p\ne0$ and $q\ne\R^n$ be closed subgroups, and let $u\in p$, $u\ne0$. The set $\R^n\setminus q$ is open and not empty, so it is not countable, and it contains a vector $v$ with $u\notin\mathbb Zv$. Then $p\not\subseteq\mathbb Zv$ and $\mathbb Zv\not\subseteq q$.

(e) If $y$ is an isolated point of $Y$, then every open set contains $\{y\}$ or is contained in the open set $Y\setminus\{y\}$. Conversely, let $P\ne\emptyset$ and $Q\ne Y$ be open sets such that every open set contains $P$ or is contained in $Q$. Let $y\in Y\setminus Q$. Then $P$ is contained in all open sets that contain $y$, and hence $P=\{y\}$.
\end{proof}

The lattice in~(e) is a compact ordered lattice if we identify an open set with its complement and use the topology of \cite{Fel62} on the set of the closed subsets of $Y$. Thus for example the lattice of all open subsets of $[0,1]$, which is distributive, is order isomorphic and homeomorphic to $\Lat T$ for a reflexive operator $T$ on $\ell^2$.

\subsection{Intervals in the lattice of one operator}

\begin{remark}\label{rem:rota}
Let $U$ be the backward shift $(x_0,x_1,\dots)\mapsto(x_1,x_2,\dots)$ on the orthogonal sum of countably infinitely many copies of $\ell^2$. By a theorem of Rota \cite{Rot60} every operator $T$ on $\ell^2$ with spectral radius less than $1$ is similar to the restriction of $U$ to an element $M$ of $\Lat U$. Indeed, $Vx=(x,Tx,T^2x,\dots)$ defines an invertible operator $V$ of $\ell^2$ onto a closed subspace $M$ with $VT=U|_MV$, because $\|x\|^2\le\sum_n\|T^nx\|^2\le C\|x\|^2$ with a constant $C$. So for every $X$ as in Theorem~\ref{thm:main} there is $M\in\Lat U$ such that the set of all $N\in\Lat U$ with $N\subseteq M$ is order isomorphic and homeomorphic to $X$. To see this, let $T$ be as in Theorem~\ref{thm:main} for $\Sigma=\{0\}$. Then $N\mapsto VN$ is an order isomorphism of $\Lat T$ onto this set. Since $\Lat T$ is compact, it remains to show that this map is continuous. Let $P_{N_j}\to P_N$ strongly. For $y\in N$ the vectors $VP_{N_j}y\in VN_j$ converge to $Vy$. If $x\in M$ is orthogonal to $VN$, then $V^*x$ is orthogonal to $N$, and
\[
\|P_{VN_j}x\|=\sup\{|\ip x{Vy}|:y\in N_j,\ \|Vy\|\le1\}\le\|V^{-1}\|\,\|P_{N_j}V^*x\|\longrightarrow0 .
\]
If $x\perp M$, then $P_{VN_j}x=0$. Hence $P_{VN_j}\to P_{VN}$ strongly.
\end{remark}

\subsection{Questions}
If $\Lat T$ is not compact, then it is still a Polish space \cite{Tom26d}, and its order is closed. Moreover, monotone sequences converge to their suprema and infima, since the projections onto an increasing sequence of subspaces converge strongly to the projection onto its closed span.

\begin{question}
Let $X$ be a complete lattice with at least two elements and with a Polish topology such that the order is closed and all monotone sequences converge to their suprema or infima. Under which conditions is there an order isomorphism of $X$ onto $\Lat T$, for some operator $T$ on $\ell^2$, that is also a homeomorphism?
\end{question}

This is \cite[Question~8.4]{Tom26d}. By \cite[Theorem~1.1]{Tom26d} there is such an isomorphism for all Polish spaces with the order in which any two elements different from $0$ and $1$ are incomparable, and by Theorem~\ref{thm:main} for all compact $X$. Every countably generated Maharam algebra with at least two elements satisfies the assumptions in the question, with the topology of the metric $\nu(a\mathbin\triangle b)$, where $\nu$ is a strictly positive continuous submeasure; the metric is complete because $\nu$ is continuous, and separable because the algebra is countably generated. We do not know whether such an algebra can be isomorphic to $\Lat T$ if it is not a measure algebra; see \cite[Question~12.6]{Tom26c}.

\begin{question}
Let $\mathcal L$ be a complete lattice of closed subspaces of $\ell^2$ that is closed in the strong operator topology. Is $\mathcal L$ order isomorphic to $\Lat T$ for an operator $T$ on $\ell^2$?
\end{question}

This is essentially \cite[Question~12.1]{Tom26c}. By Corollary~\ref{cor:ex}(a) the answer is positive if $\mathcal L$ is compact.

\begin{question}
Which compact ordered lattices are order isomorphic and homeomorphic to $\Lat T$ for a reflexive operator $T$ on $\ell^2$, without any condition on the dimensions of the spaces $\HH_2\ominus\HH_1$?
\end{question}

By Theorem~\ref{thm:refl} all nonsplitting lattices with at least two elements have this property. Some splitting lattices have it, too. For example, let $T$ be a diagonal operator on $\ell^2$ whose eigenvalues $\lambda_n$ are pairwise distinct and converge to a number that is different from all $\lambda_n$. By Runge's theorem the projections onto the eigenspaces of $T$ are norm limits of polynomials in $T$. So $\mathcal W(T)$ consists of all diagonal operators, $T$ is reflexive, and $\Lat T$ is order isomorphic and homeomorphic to the lattice of all subsets of a countable set with the topology of pointwise convergence of the characteristic functions. This lattice is splitting. On the other hand, totally ordered lattices do not have the property, because $\Alg\mathcal N$ is not commutative if $\mathcal N$ is a totally ordered set of closed subspaces of $\ell^2$: if $\mathcal N\subseteq\{0,\ell^2\}$, then $\Alg\mathcal N$ consists of all operators, and if $N\in\mathcal N$ is different from $0$ and $\ell^2$, then $P_N$ and the operators $x\mapsto\ip xvu$ with $u\in N$ and $v\in N^\perp$ belong to this algebra, and they do not commute if $u\ne0$ and $v\ne0$.

\begin{question}
Can the condition that $0$ and $1$ are isolated points be omitted in Corollary~\ref{cor:hull}?
\end{question}

\begin{remark}\label{rem:gdelta}
The proof of Corollary~\ref{cor:hull} does not give a positive answer, because in general the set of the nonsplitting closed subsets of $X$ is not a countable union of compact sets. For example, let $X$ consist of $0$, $1$ and pairwise different points $p_n$ and $z_n$, $n\ge1$, where $0$ is the least and $1$ the greatest element, $p_1>p_2>\cdots$, $z_n>p_m$ if and only if $m>n$, and there are no other relations. Let all points except $0$ be isolated, and let $p_n\to0$ and $z_n\to0$. This is a compact ordered lattice; for instance, $z_n\wedge z_m=p_{\max(m,n)+1}$ and $z_n\vee z_m=1$ for $m\ne n$. For $A\subseteq\mathbb N$ let $\mathsf S_A=\{0\}\cup\{z_n:n\in A\}$. If $A$ is infinite, then $\mathsf S_A$ is nonsplitting: for $p>0$ and $q<1$ all but finitely many $n\in A$ satisfy $z_n\not\ge p$ and $z_n\not\le q$. If $A$ is finite and $m>\max A$, then $z_n\ge p_m$ for all $n\in A$, and $\mathsf S_A$ is splitting. The map $A\mapsto\mathsf S_A$ is a homeomorphism of $\{0,1\}^{\mathbb N}$ onto a compact set of closed subsets of $X$, and the set of all infinite subsets of $\mathbb N$ is not a countable union of compact subsets of $\{0,1\}^{\mathbb N}$.
\end{remark}

\section{Function spaces: the construction}\label{sec:fun}

In this section and in the next one we prove Theorem~\ref{thm:fun}. We use only Sections~\ref{sec:order}--\ref{sec:excl} and Appendix~\ref{app:lemmas}. The proof follows Sections~\ref{sec:arrays}--\ref{sec:excl}, and we describe in detail only what has to be changed: Lemmas~\ref{lem:flabels}, \ref{lem:fchain} and~\ref{lem:fmany} and Proposition~\ref{prop:fnext} correspond to Lemma~\ref{lem:labels}, to Lemmas~\ref{lem:chain} and~\ref{lem:two}, to Lemma~\ref{lem:many} and to Proposition~\ref{prop:next}(a)--(d), and in Section~\ref{sec:funlat} Lemma~\ref{lem:transfer}, Proposition~\ref{prop:Nz}, Lemma~\ref{lem:flimits} and Propositions~\ref{prop:flattice} and~\ref{prop:fpair} correspond to Lemma~\ref{lem:one}, Proposition~\ref{prop:Pz}, Lemma~\ref{lem:limits} and Propositions~\ref{prop:lattice} and~\ref{prop:pair}. The spaces $E_n$ now consist of functions on finite measure spaces, all operators are estimated in the norms of $L^1$ and of $L^\infty$ at the same time, and annihilators replace the orthogonal complements. The copies of $E_n$ in $E_{n+1}$ are obtained by dividing each point of the measure space for $E_n$ into many points; therefore the limit space has no atoms, and we obtain function spaces and not sequence spaces. The points that are added in each step have a small total measure. Since the spectrum is not prescribed and the commutant is not considered, normal operators, the space $\mathsf N$ in the proof of Proposition~\ref{prop:next} and the lift are not needed.

\subsection{Rearrangements and fully symmetric spaces}\label{ss:rearr}
In Sections~\ref{sec:fun} and~\ref{sec:funlat} we write $\ip fg=\int fg$ for two functions on a measure space; this is a bilinear pairing and not an inner product. The measure spaces are finite sets $\Delta$ with a measure that is positive at every point, and a measure space $\Delta_\infty$ without atoms, which is isomorphic to $[0,1]$ up to a constant factor of the measure; it will be constructed in Subsection~\ref{ss:foper}, and until then it may be any measure space of this kind. So all measures are finite, and the total measure is denoted by $|\Delta|$. For a finite set $\Delta$ let $\FF(\Delta)$ be the space of all functions $f:\Delta\to\C$. If $\Delta$ is the disjoint union of $\Delta_1$ and $\Delta_2$, then functions on $\Delta_1$ are extended by $0$, and $\FF(\Delta)=\FF(\Delta_1)\oplus\FF(\Delta_2)$. For linear operators $D$ that map the integrable functions on $\Delta$ to the integrable functions on $\Delta'$ let
\[
\nn D=\max\bigl(\|D\|_{L^1\to L^1},\|D\|_{L^\infty\to L^\infty}\bigr).
\]
We only consider operators with $\nn D<\infty$. Then $\nn{D_1D_2}\le\nn{D_1}\nn{D_2}$, the inequality~\eqref{eq:price} holds for $\nn\cdot$, and if $D$ is diagonal with respect to decompositions of $\Delta$ and $\Delta'$ into disjoint sets, then $\nn D$ is the maximum of the corresponding numbers for its entries. There is a transposed operator $D\tp$ with $\ip{Df}g=\ip f{D\tp g}$ for $f\in L^1(\Delta)$ and $g\in L^\infty(\Delta')$, and $\nn{D\tp}=\nn D$. Indeed, the adjoint of the operator $D$ from $L^1(\Delta)$ to $L^1(\Delta')$ acts from $L^\infty(\Delta')$ to $L^\infty(\Delta)$, and $\|D\tp g\|_1=\sup\{|\ip{Df}g|:\|f\|_\infty\le1\}\le\nn D\|g\|_1$, so it extends to $L^1(\Delta')$ by continuity. The identity $\ip{Df}g=\ip f{D\tp g}$ also holds for $f\in L^\infty(\Delta)$ and $g\in L^1(\Delta')$.

For a subspace $U$ of $\FF(\Delta)$, where $\Delta$ is finite, let $U^\perp=\{g\in\FF(\Delta):\ip fg=0\text{ for all }f\in U\}$. Then $U^{\perp\perp}=U$. We write $\dist_1$ for distances in the norm of $L^1$. By duality
\begin{equation}\label{eq:fdual}
\dist_1(f,U)=\max\{|\ip fg|:g\in U^\perp,\ \|g\|_\infty\le1\}\qquad(f\in\FF(\Delta)).
\end{equation}

For an integrable function $f$ on $\Delta$ let $f^*:(0,|\Delta|)\to[0,\infty)$ be the decreasing rearrangement of $|f|$, and for two such functions let
\[
\psi(f,g)=\int_0^{|\Delta|}f^*(t)g^*(t)\,dt\in[0,\infty].
\]

\begin{lemma}\label{lem:rearr}
Let $f$ and $g$ be integrable functions on $\Delta$.
\begin{enumerate}[label=(\alph*)]
\item We have $\int|fg|\le\psi(f,g)$ and $\psi(Df,g)\le\nn D\,\psi(f,g)$ for all operators $D$. So if $\psi(f,g)<\infty$, then $(Df)g$ is integrable and $|\ip{Df}g|\le\nn D\,\psi(f,g)$.
\item Let $\psi(f,g)<\infty$, and let $D_1,D_2,\dots$ be operators such that the numbers $\nn{D_j}$ are bounded and $\|D_jf\|_1\to0$. Then $\ip{D_jf}g\to0$.
\item If $\psi(f,g)<\infty$, then $\ip{Df}g=\ip f{D\tp g}$ for all operators $D$.
\item Let $\Delta$ be finite, and let $\Delta_\kappa\subseteq\Delta$, $\kappa\in\mathcal K$, be pairwise disjoint sets that are copies of a finite measure space $\Delta^\circ$ with the measure divided by $|\mathcal K|$. Let $f_\kappa$ and $g_\kappa$ be the restrictions of $f$ and $g$ to $\Delta_\kappa$, regarded as functions on $\Delta^\circ$. Then the mean of the numbers $\psi(f_\kappa,g_\kappa)$ over $\kappa\in\mathcal K$ is at most $\psi(f,g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first inequality is due to Hardy and Littlewood. For $0<t<|\Delta|$ the number $\int_0^tf^*$ is the minimum of $\|u\|_1+t\|v\|_\infty$ over all decompositions $f=u+v$. Hence $\int_0^t(Df)^*\le\nn D\int_0^tf^*$ for all $t$. Since $g^*$ is decreasing, the second inequality follows.

(b) For $K>0$ let $g^K$ be equal to $g$ where $|g|>K$ and $0$ elsewhere. By~(a) $|\ip{D_jf}g|\le K\|D_jf\|_1+\nn{D_j}\,\psi(f,g^K)$. We have $(g^K)^*\le g^*$, and $(g^K)^*(t)=0$ if $t>0$ and $K$ is large. By dominated convergence $\psi(f,g^K)\to0$ as $K\to\infty$, and the claim follows.

(c) This is the definition of $D\tp$ if $g$ is bounded. In general it holds for $g-g^K$. For $K\to\infty$ we have $\ip{Df}{g^K}\to0$ and $|\ip f{D\tp g^K}|\le\nn D\,\psi(f,g^K)\to0$.

(d) We have $\psi(f,g)=\int_0^\infty\!\int_0^\infty\min\bigl(|\{|f|>s\}|,|\{|g|>t\}|\bigr)\,ds\,dt$. The measure of $\{|f|>s\}$ is at least the mean of the measures of the sets $\{|f_\kappa|>s\}$, and the same holds for $g$. Since the minimum is an increasing and concave function of two variables, the claim follows.
\end{proof}

Let $\mathcal R$ be a fully symmetric space on $\Delta_\infty$, where the definition in Section~\ref{sec:intro} is transferred from $[0,1]$ to $\Delta_\infty$, and let $\mathcal R'$ be as there. Then $L^\infty(\Delta_\infty)\subseteq\mathcal R'\subseteq L^1(\Delta_\infty)$ with continuous inclusions, because the inclusion of $\mathcal R$ in $L^1(\Delta_\infty)$ is continuous and $\mathcal R$ contains the constant function $1$.

\begin{lemma}\label{lem:symm}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $f\in\mathcal R$ and $w\in\mathcal R'$, then $\psi(f,w)\le\|f\|_{\mathcal R}\|w\|_{\mathcal R'}$.
\item Every operator $D$ on $L^1(\Delta_\infty)$ with $\nn D<\infty$ maps $\mathcal R$ and $\mathcal R'$ into themselves, and its norm on these spaces is at most $\nn D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) There is a measure preserving map $\theta:\Delta_\infty\to(0,|\Delta_\infty|)$ with $|w|=w^*\circ\theta$ almost everywhere \cite{Ryf70}. The function $\tilde f=f^*\circ\theta$ has the same rearrangement as $f$. Hence $\tilde f\in\mathcal R$ and $\|\tilde f\|_{\mathcal R}=\|f\|_{\mathcal R}$, and $\psi(f,w)=\int\tilde f|w|\le\|f\|_{\mathcal R}\|w\|_{\mathcal R'}$.

(b) By homogeneity we may assume that $\nn D\le1$. For $f\in\mathcal R$ we have $\int_0^t(Df)^*\le\int_0^tf^*$ for all $t$ by the proof of Lemma~\ref{lem:rearr}(a), so $Df\in\mathcal R$ and $\|Df\|_{\mathcal R}\le\|f\|_{\mathcal R}$. For $w\in\mathcal R'$ and $f\in\mathcal R$ we have $\int|f||Dw|\le\psi(f,Dw)\le\psi(f,w)\le\|f\|_{\mathcal R}\|w\|_{\mathcal R'}$, so $Dw\in\mathcal R'$ and $\|Dw\|_{\mathcal R'}\le\|w\|_{\mathcal R'}$.
\end{proof}

If $\mathcal R$ is separable, then $L^\infty(\Delta_\infty)$ is dense in $\mathcal R$, the norms $\|1_A\|_{\mathcal R}$ of the indicator functions tend to $0$ as $|A|\to0$, and $\mathcal R'$ is the dual space of $\mathcal R$. These facts are well known; see \cite[Chapters~1 and~2]{LT79} and \cite[Chapter~II]{KPS82}. For the convenience of the reader we give a short proof. Let $f\in\mathcal R$, and for $k\ge1$ let $f_k$ be equal to $f$ where $|f|\le k$ and $0$ elsewhere. If $(f_k)$ were not a Cauchy sequence, there would be $c>0$ and functions $h_1,h_2,\dots$ with $\|h_j\|_{\mathcal R}\ge c$ that are equal to $f$ on pairwise disjoint sets and $0$ elsewhere. The sums $\sum_{j\in I}h_j$, $I\subseteq\mathbb N$, would belong to $\mathcal R$ and have mutual distances at least $c$, which is impossible in a separable space. So $(f_k)$ converges in $\mathcal R$, and its limit is $f$, because it is also the limit in $L^1(\Delta_\infty)$. The number $\|1_A\|_{\mathcal R}$ depends only on $|A|$ and increases with $|A|$. If it did not tend to $0$, then the indicator functions of an uncountable increasing family of sets with different measures would have mutual distances at least $c>0$, a contradiction. Finally, let $\phi$ be a continuous linear functional on $\mathcal R$. By the second statement $A\mapsto\phi(1_A)$ is a countably additive and absolutely continuous complex measure. By the Radon--Nikodym theorem there is $w\in L^1(\Delta_\infty)$ with $\phi(f)=\ip fw$ for $f\in L^\infty(\Delta_\infty)$. Hence $\int|fw|\le\|\phi\|\|f\|_{\mathcal R}$ for these $f$, and by monotone convergence for all $f\in\mathcal R$. So $w\in\mathcal R'$, and $\phi(f)=\ip fw$ for all $f\in\mathcal R$ by density.

\subsection{Arrays of functions and the change of labels}
An \emph{array over $\mathcal L$} is now a space $Y=\FF(\Delta)$ with a decomposition $Y=\dot\sum_{(i,j)\in\Omega(\mathcal L)}Y_{ij}$ into a direct sum of subspaces. We use the notation of Section~\ref{sec:arrays} for arrays and for typed modules. An \emph{$h$-space}, $0<h<1$, is now a typed module of the form $\FF(\Delta)$ such that $\Delta$ is the disjoint union of sets $\{(c,l):0\le l<d\}$, one for each copy $c$ of $\mathbb D$, the measure of the point $(c,l)$ does not depend on $l$, and the element $z^l$ of the copy $c$ is $h^l$ times the indicator function of $(c,l)$. Every typed module can be identified with an $h$-space, and the measures of the sets $\{(c,l):0\le l<d\}$ can be prescribed. The multiplication by $z$ maps the indicator function of $(c,l)$ to $h$ times that of $(c,l+1)$ or to $0$. So the estimates~\eqref{eq:hspace} hold for $\nn\cdot$. A \emph{level} over $\mathcal L$ is an array $E=\FF(\Delta)$ over $\mathcal L$ with an operator $S$ on $E$ such that $\nn S<1$, all blocks have the same dimension $d\ge3$, and every block $E_{ij}$ is invariant under $S$ and $S|_{E_{ij}}$ is nilpotent and cyclic.

Let $(E,S)$ be a level over $\mathcal L$, $E=\FF(\Delta)$, let $\mathcal A$ be a nonempty finite set, and let $\mathcal A\times\Delta$ carry the product of the normalized counting measure on $\mathcal A$ and the measure of $\Delta$. We write the elements of $E^{\mathcal A}=\FF(\mathcal A\times\Delta)$ as families $(v_\alpha)$ of elements of $E$. As in Subsection~\ref{ss:labels}, $E^{\mathcal A}$ is a typed module with the set of types $\mathcal A\times\Omega(\mathcal L)$, on which $z$ acts as $S$ on every component. For the function spaces the projections in Lemma~\ref{lem:labels} are replaced by operators $\mathsf A_L$ and $\mathsf B_L$ that are close to the inclusion.

\begin{lemma}\label{lem:flabels}
Let $\mathcal L'$, $\varphi_\alpha$, $s$, $\varrho$ and $h$ be as in Lemma~\ref{lem:labels}. There are a typed array $Y$ over $\mathcal L'$, which as a space of functions and as a module is the direct sum of $E^{\mathcal A}$ and an $h$-space of measure at most $\varrho$, and operators $\mathsf A_L,\mathsf B_L:E^{\mathcal A}\to Y$, $L\in\mathcal L'$, with the following properties, where $\iota:E^{\mathcal A}\to Y$ is the inclusion.
\begin{enumerate}[label=(\alph*)]
\item $\nn{\mathsf A_L-\iota}\le\varrho$ and $\nn{\mathsf B_L-\iota}\le\varrho$.
\item If $v_\alpha\in E_s[\varphi_\alpha(L)]$ for all $\alpha$, then $\mathsf A_Lv\in Y_-[L]$. If $g_\alpha\in E_s[\varphi_\alpha(L)]^\perp$ for all $\alpha$, then $\mathsf B_Lg\in Y_+[L]^\perp$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $Y$ be the array in the proof of Lemma~\ref{lem:labels}, where the added copies of the modules $E_{(\alpha,m)}$ are now $h$-spaces in the present sense, of total measure at most $\varrho$; norms are not used in its construction. We use the notation of that proof. Let $\pi_{\alpha,m}$ be the projection of $E^{\mathcal A}$ onto $E_{(\alpha,m)}$ along the other spaces of this kind.

Let $\mathsf A_\top=\iota$, and for $L\ne\top$ let $\mathsf A_Lv=v+t\sum[\pi_{\alpha,m}v]_{L\bot}$, where the sum is over all $(\alpha,m)$ with $L\in\mathcal B^1_{\alpha,m}$. If $v_\alpha\in E_s[\varphi_\alpha(L)]$ for all $\alpha$, then by~\eqref{eq:pieces} $\pi_{\alpha,m}v=0$ unless $L\in\mathcal B^1_{\alpha,m}$. So $\mathsf A_Lv$ is the sum of the vectors $e_{L\bot}(\pi_{\alpha,m}v)$ over these $(\alpha,m)$, which by~\eqref{eq:sumy} lie in blocks in the row $L$. Hence $\mathsf A_Lv\in Y_-[L]$.

Let $\mathsf B_\bot=\iota$; this is possible because $Y_+[\bot]=0$. For $L\ne\bot$ and $g\in E^{\mathcal A}$ let $\tilde f$ be the linear functional on $Y$ with $\tilde f(x)=\ip xg$ for $x\in E^{\mathcal A}$, $\tilde f([x]_{\top L})=t\ip xg$ for $x\in E_{(\alpha,m)}$ if $L\in\mathcal B^0_{\alpha,m}$, and $\tilde f([x]_{ab})=0$ for all other $\alpha,m,a,b$ with $(a,b)\ne(\top,\bot)$, and let $\mathsf B_Lg\in Y$ be the function with $\tilde f=\ip\cdot{\mathsf B_Lg}$. If $g_\alpha\in E_s[\varphi_\alpha(L)]^\perp$ for all $\alpha$, then by~\eqref{eq:pieces} the functional $f=\ip\cdot g$ vanishes on $E_{(\alpha,m)}$ whenever $L\in\mathcal B^1_{\alpha,m}$, and $\tilde f$ is the functional that belongs to $f$ in the proof of Lemma~\ref{lem:labels}. It was shown there that it vanishes on $Y_+[L]$. So $\mathsf B_Lg\in Y_+[L]^\perp$.

The operators $\mathsf A_L$ and $\mathsf B_L$ are linear, and $\mathsf A_L-\iota$ and $\mathsf B_L-\iota$ are $t$ times operators that do not depend on $t$. So~(a) holds if $t$ is small.
\end{proof}

\subsection{Joining the copies}
For $F=\FF(\Delta)$ let $F^m$ now be the space of functions on the disjoint union of $m$ copies of $\Delta$, whose elements we write as $\xi=(\xi_0,\dots,\xi_{m-1})$, where the measure of the $j$-th copy is a multiple $w_j>0$ of the measure of $\Delta$. We say that the \emph{middle copies have relative measure at most $\varrho$} if $w_0=w_{m-1}=1$ and $\sum_{0<j<m-1}w_j\le\varrho$.

\begin{lemma}\label{lem:fchain}
Let $0<\varrho<1$ and $F=\FF(\Delta)$, and let $A$ and $\tau$ be as in Lemma~\ref{lem:chain}, but with $\nn A+\tau<1$. For every sufficiently large $m$ there are numbers $w_0,\dots,w_{m-1}$ for which the middle copies have relative measure at most $\varrho$ and the assertions of Lemma~\ref{lem:chain} hold on $F^m$ with $\nn\cdot$ instead of the norm of operators. In Lemma~\ref{lem:two}, with $\nn\cdot$ instead of the norm of operators, $m$ and the numbers $w_j$ can be chosen such that the middle copies have relative measure at most $\varrho$.
\end{lemma}

\begin{proof}
In the proof of Lemma~\ref{lem:chain} in Appendix~\ref{app:lemmas} only one change is needed. Let $R=1+2/\varrho$ and $w_j=R^{-\min(j,m-1-j)}$. Then $\sum_{0<j<m-1}w_j\le2\sum_{j\ge1}R^{-j}=2/(R-1)=\varrho$. We define $(\mathsf Y\xi)_j=a_jA\xi_j+\frac\tau R\xi_{j-1}$ with $\xi_{-1}=0$. The operator $\xi\mapsto(\xi_{j-1})_j$ has norm at most $1$ on $L^\infty$, and on $L^1$ its norm is at most $\max_jw_j/w_{j-1}\le R$. So the second summand of $\mathsf Y$ has norm $\nn\cdot$ at most $\tau$, and the bounds for $\mathsf Y$ are clear, since $|a_j|\le\tau$ for $0<j<m-1$, $a_0=\frac12$ and $a_{m-1}=1$. The rest of the proof uses only the form of $\mathsf Y$, with some positive number in place of $\tau$ in the second summand, and it remains valid. The proof of Lemma~\ref{lem:two} applies without changes.
\end{proof}

\begin{lemma}\label{lem:fmany}
Let $B$ be an $h$-space in which every point has measure $1$ and the number of the copies of $\mathbb D$ is a power of $2$. Let $c_0\ge1$ and $0<\zeta,\varrho<1$. Then the conclusion of Lemma~\ref{lem:many} holds with $\nn\cdot$ instead of the norm of operators and with an $h$-space $B_0$ of measure at most $\varrho$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{lem:many}. Let $\ell=2^b$ be the number of the copies in $B$. Let the points of $F_0$ have measure $1$, and choose for the $n$-th application of Lemma~\ref{lem:two}, in the form of Lemma~\ref{lem:fchain}, a number $\varrho_n$ instead of $\varrho$. Then the points of the distinguished copies have measure $1$, and the measure of the union of the other copies in $F_n$ is at most twice the corresponding number for $F_{n-1}$ plus $\varrho_n$ times the measure of $F_{n-1}$. So it is at most $\varrho$ for $F_{b+1}$ if $\varrho_1,\varrho_2,\dots$ are chosen successively and small enough. Since there are exactly $\ell$ distinguished copies in $F_b$, the spaces $B_1$ and $B_2$ consist of all distinguished copies in the first and in the last summand $F_b$ of $B_*=F_{b+1}$, and $B_0$ consists of all other copies. The rest of the proof is the same.
\end{proof}

\subsection{The step}
Let $\mathcal J(E)$ be defined as in Subsection~\ref{ss:step}, and let $\mathcal J(E)_1=\{G\in\mathcal J(E):\nn G\le1\}$.

\begin{proposition}\label{prop:fnext}
Let $(E,S)$ be a level over $\mathcal L$, $E=\FF(\Delta)$, let $\mathcal L'$, $\mathcal A$, $\varphi_\alpha$, $s$ and $\varrho$ be as in Lemma~\ref{lem:flabels}, and let $0<\delta,\varepsilon<1$. Let $\mathcal K=\{1,2\}\times\mathcal A$, let $\mathcal K\times\Delta$ carry the product of the normalized counting measure and the measure of $\Delta$, and put $\varphi_\kappa=\varphi_\alpha$ for $\kappa=(\sigma,\alpha)$. There are a finite measure space $\Delta'$ that is the disjoint union of $\mathcal K\times\Delta$ and a set $\Delta^{\mathrm{new}}$ of measure at most $\varrho$, a level $(E',S')$ over $\mathcal L'$ with $E'=\FF(\Delta')$, whose blocks have a larger dimension than those of $E$, and a constant $C$ with the following properties. We write the elements of $\FF(\mathcal K\times\Delta)$ as families $(f_\kappa)$ in $E$, and for operators $G_\kappa$ on $E$ let $\bigoplus_\kappa G_\kappa$ be the operator on $E'$ that maps $(f_\kappa)$ to $(G_\kappa f_\kappa)$ and is $0$ on $\FF(\Delta^{\mathrm{new}})$.
\begin{enumerate}[label=(\alph*)]
\item $\nn{S'-\bigoplus_\kappa S}<\delta$.
\item For every family $(G_\kappa)_{\kappa\in\mathcal K}$ in $\mathcal J(E)_1$ there is $q\in z^2\C[z]$ with $|q|_1\le C$, $q(S')\in\mathcal J(E')_1$ and $\nn{q(S')-\bigoplus_\kappa G_\kappa}<\delta$.
\item For every $L\in\mathcal L'$ there are operators $\mathsf A_L,\mathsf B_L:\FF(\mathcal K\times\Delta)\to E'$ whose differences from the inclusion have norm $\nn\cdot$ at most $\varrho$ and which have the following properties: if $f_\kappa\in E_s[\varphi_\kappa(L)]$ for all $\kappa$, then $\mathsf A_Lf\in E'_-[L]$; if $g_\kappa\in E_s[\varphi_\kappa(L)]^\perp$ for all $\kappa$, then $\mathsf B_Lg\in E'_+[L]^\perp$.
\item There is $\mu>0$ with the following property. Let $f,g\in E'$ with $\|f\|_1,\|g\|_1\le1/\varepsilon$, let $f^\bullet,g^\bullet\in\FF(\mathcal K\times\Delta)\subseteq E'$ be families with constant values $f^\circ,g^\circ\in E$, and suppose that for every $L\in\mathcal L'$
\begin{equation}\label{eq:fsepE}
\dist_1(f^\bullet,E'_-[L])\ge\varepsilon+2\|f-f^\bullet\|_1\quad\text{or}\quad\dist_1(g^\bullet,E'_+[L]^\perp)\ge\varepsilon+2\|g-g^\bullet\|_1 .
\end{equation}
Then there is $G\in\mathcal J(E')_1$ with $\operatorname{Re}\ip{Gf}g\ge\mu$.
\end{enumerate}
\end{proposition}

\begin{proof}
We may assume that $\delta\le1-\nn S$. Let $d$ be the dimension of the blocks of $E$. Let $c_0\ge1$ be so large that for $G\in\mathcal J(E)_1$ the operators $G|_{E_{ij}}$ are polynomials in $S|_{E_{ij}}$ in $z^2\C[z]$ of degree less than $d$ whose coefficients have modulus at most $c_0$. Choose $h\in(0,1)$ with $h+c_0h^2/(1-h)\le\delta/8$. Let $Y=\FF(\Delta_Y)$, $\mathsf A^Y_L$ and $\mathsf B^Y_L$ be as in Lemma~\ref{lem:flabels}, with this $h$ and with $\varrho/8$ instead of $\varrho$. So $\Delta_Y$ is the disjoint union of $\mathcal A\times\Delta$ and a set $\Delta^\circ$, and $\FF(\Delta^\circ)$ is an $h$-space. If we add to the block $Y_{\top\bot}$ further copies of $\mathbb D$ of an arbitrary type that form an $h$-space of measure at most $\varrho/8$, the properties in the lemma remain true, because the added copies do not change the spaces $Y_-[L]$ with $L\ne\top$, and because the functions $\mathsf B^Y_Lg$ vanish on the added points. So we may assume that the number of the copies of $\mathbb D$ in $Y$ is a power of $2$, and the measure of $\Delta^\circ$ is now at most $\varrho/4$. Let $B$ be the module $Y$, with the same copies of $\mathbb D$, identified with an $h$-space whose points have measure $1$. The parameters are chosen in the order $h$, $\lambda_1$, $\lambda_2$, $\zeta$.

\emph{The spaces $\mathcal G_1$ and $\mathcal G_2$.} Let $\Omega'=\Omega(\mathcal L')$, let $Y^{\Omega'}$ be the space of all families $u=(u_p)_{p\in\Omega'}$ in $Y$, and define the homomorphisms $\mathsf r:Y\to Y^{\Omega'}$ and $\mathsf c:Y^{\Omega'}\to Y$ as in the proof of Proposition~\ref{prop:next}. Since $\mathsf{cr}=1$, $Y^{\Omega'}$ is the direct sum of $\mathsf rY$ and $\ker\mathsf c$. The algebra $\mathfrak M$ is a product of local rings, and so every direct summand of a typed module is again a typed module for a suitable choice of the copies. Let $\theta:\ker\mathsf c\to\FF(\Delta_c)$ be an identification with an $h$-space of measure at most $\varrho/4$. For $\lambda>0$ let $\mathcal G^\lambda$ be the space $Y^{\Omega'}$, identified with $\FF(\Delta_Y)\oplus\FF(\Delta_c)$ by the isomorphism $u\mapsto(\mathsf cu,\lambda\theta(u-\mathsf{rc}u))$. Then $\mathsf r$ is the inclusion of $\FF(\Delta_Y)$, $\mathsf c$ is the restriction of functions to $\Delta_Y$, and $\mathsf r$ and $\mathsf c$ are transposed to each other. Let $\mathsf D_p$ and $\mathsf H_p$, $p\in\Omega'$, be as in the proof of Proposition~\ref{prop:next}. As there we obtain for $p=(i,k)$
\begin{equation}\label{eq:ftwonorms}
\nn{\mathsf D_p-\mathsf R_i\mathsf c}\le C_1\lambda^{-1},\qquad\nn{\mathsf H_p-\mathsf{rC}_k}\le C_1\lambda
\end{equation}
with a constant $C_1$ that does not depend on $\lambda$. Let $\varepsilon'=\varepsilon/(2|\mathcal L'|)$. We choose $\lambda_1$ so large and $\lambda_2$ so small that the first norm in~\eqref{eq:ftwonorms} is at most $\varepsilon\varepsilon'/4$ for $\lambda=\lambda_1$ and the second one is at most $\varepsilon\varepsilon'/4$ for $\lambda=\lambda_2$, for all $p$. Let $\mathcal G_1=\mathcal G^{\lambda_1}$ and $\mathcal G_2=\mathcal G^{\lambda_2}$.

\emph{The level.} Let $\zeta\in(0,1)$ be a number that will be chosen below, and let $B_*=B_1\oplus B_2\oplus B_0$, $W$ and $\mathcal Q$ be as in Lemma~\ref{lem:fmany} for $B$, $c_0$, $\zeta$ and with $\varrho/(4|\Omega'|)$ instead of $\varrho$; so they have the properties (a)--(c) of Lemma~\ref{lem:many} with $\nn\cdot$ as the norm of operators. Let $\Delta'$ be the disjoint union of two copies of $\Delta_Y\cup\Delta_c$ with half of the given measure, the points of $\mathcal G_1$ and of $\mathcal G_2$, and of copies $\Delta_p$, $p\in\Omega'$, of the measure space that belongs to $B_0$. So
\[
E'=\FF(\Delta')=\mathcal G_1\oplus\mathcal G_2\oplus\bigoplus_{p\in\Omega'}(B_0)_p ,
\]
$\Delta'$ contains $\mathcal K\times\Delta$, which is the union of the two copies of $\mathcal A\times\Delta$, and the measure of the rest is at most $\varrho$. For $p\in\Omega'$ let $E'_p$ be the set of all elements of $E'$ whose components in $\mathcal G_1$ and $\mathcal G_2$ belong to the copy of $Y$ with the index $p$ and whose components in $(B_0)_{p'}$ are $0$ for $p'\ne p$. Then $E'=\dot\sum_pE'_p$, and $E'_p\cong Y\oplus Y\oplus B_0\cong B_1\oplus B_2\oplus B_0=B_*$. Let $S'$ be the operator on $E'$ that acts on each $E'_p$ as $W$.

In this way $E'$ is identified with the direct sum of the spaces $(B_*)_p$, $p\in\Omega'$. The identification is the identity on the spaces $(B_0)_p$, and on $\mathcal G_1\oplus\mathcal G_2$ it does not depend on $\zeta$. So there is a constant $C_2$ that depends on $Y$, $\lambda_1$ and $\lambda_2$, but not on $\zeta$, such that $\nn D\le C_2\nn{\hat D}$ for all operators $D$ on $E'$, where $\hat D$ is the corresponding operator on $\bigoplus_p(B_*)_p$. We choose $\zeta$ with $C_2\zeta\le\delta/8$.

(a) Let $Z'$ be the operator on $E'$ that acts on every copy of $\mathbb D$ as the multiplication by $z$. By Lemma~\ref{lem:many}(a) $\nn{S'-Z'}\le C_2\zeta$. Since $\mathsf r$ and $\mathsf c$ are homomorphisms, $Z'$ acts on $\mathcal G_\sigma=\FF(\Delta_Y)\oplus\FF(\Delta_c)$ as the direct sum of the multiplications by $z$ on $Y=E^{\mathcal A}\oplus\FF(\Delta^\circ)$ and on the $h$-space $\FF(\Delta_c)$. On $E^{\mathcal A}$ it agrees with $\bigoplus_\alpha S$, and on the $h$-spaces $\FF(\Delta^\circ)$, $\FF(\Delta_c)$ and $B_0$ its norm is at most $h$. So $\nn{S'-\bigoplus_\kappa S}\le C_2\zeta+h\le\delta/4$. Hence $\nn{S'}<1$, and $(E',S')$ is a level over $\mathcal L'$. The dimension of its blocks is at least $2\dim Y>d$.

(b) For $\kappa=(\sigma,\alpha)$ and $(i,j)\in\Omega(\mathcal L)$ let $g^{(\sigma)}_{(\alpha,(i,j))}\in z^2\mathbb D$ be the class of the polynomial of degree less than $d$ that belongs to $G_\kappa|_{E_{ij}}$. So $g^{(\sigma)}\in\mathfrak J$ acts on $E^{\mathcal A}$ as $\bigoplus_\alpha G_{(\sigma,\alpha)}$. Let $g$ be the operator on $E'$ that acts as $g^{(1)}$ on $\mathcal G_1$, as $g^{(2)}$ on $\mathcal G_2$ and as $0$ on the spaces $(B_0)_p$. On each space $E'_p\cong B_*$ it is the operator $g$ of Lemma~\ref{lem:many}(b) for the same coefficients. So there is $q\in\mathcal Q$ with $\nn{q(S')-g}\le C_2\zeta$. As in~(a), $g$ agrees with $\bigoplus_\kappa G_\kappa$ on $\FF(\mathcal K\times\Delta)$, and by~\eqref{eq:hspace} it has norm at most $c_0h^2/(1-h)\le\delta/8$ on the $h$-spaces. Therefore $\nn{q(S')-\bigoplus_\kappa G_\kappa}\le\delta/4$. Since $\nn{\bigoplus_\kappa G_\kappa}\le1$, the polynomial $q/(1+\delta/4)$ has the required properties, where $C$ is a bound for $|q|_1$ on $\mathcal Q$.

(c) For $f=(f^{(1)},f^{(2)})$ with $f^{(\sigma)}\in E^{\mathcal A}$ let $\mathsf A_Lf=(\mathsf A_L^Yf^{(1)},\mathsf A_L^Yf^{(2)})$ and $\mathsf B_Lf=(\mathsf B_L^Yf^{(1)},\mathsf B_L^Yf^{(2)})$, functions on the two copies of $\Delta_Y$. If $y\in Y_-[L]$, then the entries $\mathsf R_iy$ of $\mathsf ry$ are $0$ unless $i\le L$. So $\mathsf r$ maps $Y_-[L]$, in both copies, into $E'_-[L]$. Let $y\in Y_+[L]^\perp$ and $p=(i,k)$ with $L\not\le k$. For $u\in E'_p$ with the component $x\in Y$ at the place $p$ of $\mathcal G_\sigma$ the pairing of $u$ with the function $y$ on the $\sigma$-th copy of $\Delta_Y$ is $\frac12\ip{\mathsf C_kx}y=0$, because $\mathsf C_kx\in Y_+[L]$. So this function belongs to $E'_+[L]^\perp$. Now~(c) follows from Lemma~\ref{lem:flabels}.

(d) Let $f^{(1)}\in Y$ be the restriction of $f$ to the first copy of $\Delta_Y$ and $g^{(2)}\in Y$ the restriction of $g$ to the second copy. Let $f_1,g_1\in E^{\mathcal A}\subseteq Y$ be the families with the constant values $f^\circ$ and $g^\circ$. If $y\in Y_-[L]$, then the function $(y,y)$ on the two copies of $\Delta_Y$ belongs to $E'_-[L]$ by the proof of~(c), and the norm of $f_1-y$ in $L^1(\Delta_Y)$ is $\|f^\bullet-(y,y)\|_1$. Hence $\dist_1(f_1,Y_-[L])\ge\dist_1(f^\bullet,E'_-[L])$, and in the same way $\dist_1(g_1,Y_+[L]^\perp)\ge\dist_1(g^\bullet,E'_+[L]^\perp)$. Moreover, the norm of $f^{(1)}-f_1$ in $L^1(\Delta_Y)$ is at most $2\|f-f^\bullet\|_1$, and the same holds for $g$. So~\eqref{eq:fsepE} implies that for every $L\in\mathcal L'$
\begin{equation}\label{eq:fsep}
\dist_1(f^{(1)},Y_-[L])\ge\varepsilon\quad\text{or}\quad\dist_1(g^{(2)},Y_+[L]^\perp)\ge\varepsilon .
\end{equation}
Let $\mathcal C$ be the set of all pairs $(f,g)\in E'\times E'$ with $\|f\|_1,\|g\|_1\le1/\varepsilon$ and~\eqref{eq:fsep} for all $L$. This set is compact, and the function
\[
(f,g)\mapsto\max\{\operatorname{Re}\ip{Gf}g:G\in\mathcal J(E')_1\}
\]
is continuous on $E'\times E'$. We show that it is positive on $\mathcal C$; then we can take for $\mu$ its minimum on $\mathcal C$, or $1$ if $\mathcal C$ is empty. Let $(f,g)\in\mathcal C$.

Let $I$ be the set of all $i\in\mathcal L'$ with $\|\mathsf R_if^{(1)}\|_1\ge\varepsilon'$ and $J$ the set of all $k\in\mathcal L'$ with $\|\mathsf C_k\tp g^{(2)}\|_1\ge\varepsilon'$. Suppose that $i\le k$ for all $i\in I$ and $k\in J$, and let $a$ be the supremum of $I$ in $\mathcal L'$. As in the proof of Proposition~\ref{prop:next}(d) the distances of $f^{(1)}=\sum_i\mathsf R_if^{(1)}$ from $Y_-[a]$ and of $g^{(2)}=\sum_k\mathsf C_k\tp g^{(2)}$ from $Y_+[a]^\perp$ are at most $|\mathcal L'|\varepsilon'=\varepsilon/2$, because $\mathsf R_if^{(1)}\in Y_-[a]$ for $i\in I$ and $\mathsf C_kY_+[a]=0$ for $k\in J$. This contradicts~\eqref{eq:fsep}. Hence there is $p=(i,k)\in\Omega'$ with $\|\mathsf R_if^{(1)}\|_1\ge\varepsilon'$ and $\|\mathsf C_k\tp g^{(2)}\|_1\ge\varepsilon'$.

Let $f_{\mathcal G}$ be the component of $f$ in $\mathcal G_1$ and $g_{\mathcal G}$ the component of $g$ in $\mathcal G_2$, regarded as functions on $\Delta_Y\cup\Delta_c$ with the original measure; their norms in $L^1$ are at most $2/\varepsilon$. Then $f^{(1)}=\mathsf cf_{\mathcal G}$ and $g^{(2)}=\mathsf cg_{\mathcal G}=\mathsf r\tp g_{\mathcal G}$. By~\eqref{eq:ftwonorms}, and since $\nn{\mathsf H_p\tp-\mathsf C_k\tp\mathsf r\tp}=\nn{\mathsf H_p-\mathsf{rC}_k}$,
\[
\|\mathsf D_pf_{\mathcal G}\|_1\ge\varepsilon'-\tfrac{\varepsilon\varepsilon'}4\cdot\tfrac2\varepsilon>0,\qquad\|\mathsf H_p\tp g_{\mathcal G}\|_1\ge\varepsilon'-\tfrac{\varepsilon\varepsilon'}4\cdot\tfrac2\varepsilon>0 .
\]
So the component $f_p$ of $f$ in $E'_p\cong B_1\oplus B_2\oplus B_0$ has a nonzero component in $B_1$, and there is a vector $w$ in the summand $B_2$ of $E'_p$ with $\ip wg\ne0$. By Lemma~\ref{lem:many}(c) $w=q(S')f_p$ for some $q\in z^2\C[z]$. Let $G_0$ act as $q(S')$ on $E'_p$ and as $0$ on the other blocks. Then $G_0\in\mathcal J(E')$ and $\ip{G_0f}g=\ip wg\ne0$. Hence the maximum above is positive.
\end{proof}

\subsection{The operator}\label{ss:foper}
We construct integers $k_n,N_n\ge1$, the lattices $\mathcal L_n=\mathcal L(k_n,N_n)$ and levels $(E_n,S_n)$ over $\mathcal L_n$, $E_n=\FF(\Delta_n)$, $n\ge0$. Let $k_0=N_0=1$. Then $\mathcal L_0=\{\bot,\top\}$, and $\Omega(\mathcal L_0)$ has one element. Let $\Delta_0$ be a set of three points of measure $1$, let $E_0=\FF(\Delta_0)$ consist of one block, and let $S_0$ be $\frac18$ times the forward shift on $E_0$. For the step from $n$ to $n+1$ we use the sign $s_n=-$ if $n$ is even and $s_n=+$ if $n$ is odd.

When the level $(E_n,S_n)$ is known, we choose positive numbers $\delta_n,\varepsilon_n,\varrho_n,\eta_{n+1}$ with
\begin{equation}\label{eq:fsmall}
\max(\delta_n,\varepsilon_n,\varrho_n,\eta_{n+1})\le2^{-n-6}\Lambda_n^{-1},
\end{equation}
where $\Lambda_n\ge1$ is specified below. Then we apply Proposition~\ref{prop:step} to $\mathcal L_n$ and $\eta=\eta_{n+1}$ and obtain $k_{n+1}$, $N_{n+1}$, $\mathcal L_{n+1}$, $\mathcal A_{n+1}$, $t_\alpha$, $\varphi_\alpha$ and $c_{L,\alpha}$. For $z\in X$ and $t\in[0,1)$ the element $\langle z\rangle_t$ of $\mathcal L_n$ is denoted by $\langle z\rangle^n_t$, and the elements $z^\pm$ of $\mathcal L_n$ by $z_n^\pm$. Finally we apply Proposition~\ref{prop:fnext} with $s=s_n$, $\varrho_n$, $\delta_n$, $\varepsilon_n$ and obtain $(E_{n+1},S_{n+1})$, $\Delta_{n+1}\supseteq\mathcal K_n\times\Delta_n$, $\mathcal K_n=\{1,2\}\times\mathcal A_{n+1}$, the set $\Delta^{\mathrm{new}}_{n+1}$ of measure at most $\varrho_n$, $C_n$, $\mu_n$ and, for $L\in\mathcal L_{n+1}$, $\mathsf A_L$ and $\mathsf B_L$. We write $t_\kappa=t_\alpha$ and $c_{L,\kappa}=c_{L,\alpha}$ for $\kappa=(\sigma,\alpha)$.

Let $d_n$ be the dimension of the blocks of $E_n$, and let $c_n$ be the sum of the norms $\nn\cdot$ of all projections $\mathsf R_i$, $\mathsf C_j$ and $\mathsf C_j\mathsf R_i$ on $E_n$. Let $s\in\{-,+\}$ and $a\in\mathcal L_n$. If $f$ belongs to a block that is not contained in $(E_n)_s[a]$, then the projection onto this block along the other ones maps $f-u$ to $f$ for all $u\in(E_n)_s[a]$. Hence
\begin{equation}\label{eq:fc2}
\dist_1(f,(E_n)_s[a])\ge c_n^{-1}\|f\|_1 .
\end{equation}
Let $\Lambda_n$ be the maximum of the numbers $c_n$, $d_n(n+1)^{d_n}$ and, if $n\ge1$, $\Lambda_{n-1}$, $C_{n-1}/\varepsilon_{n-1}$ and $(\mu_{n-1}\varepsilon_{n-1})^{-1}$. Since $\Lambda_n$ is increasing, \eqref{eq:fsmall} gives
\begin{equation}\label{eq:fgamma}
\gamma_n:=\sum_{m\ge n}\delta_m\le2^{-n-5}\Lambda_n^{-1},\qquad\bar\varrho_n:=4\sum_{m\ge n}\varrho_m\le2^{-n-3}\Lambda_n^{-1}.
\end{equation}
The dimensions $d_n$ are strictly increasing. In $\Lambda_n$ the number $d_n(n+1)^{d_n}$ is used for the quasinilpotency, $c_n$ in Propositions~\ref{prop:Nz} and~\ref{prop:flattice}, $C_{n-1}/\varepsilon_{n-1}$ in~\eqref{eq:fcert}, and $(\mu_{n-1}\varepsilon_{n-1})^{-1}$ in Proposition~\ref{prop:fpair}.

\emph{The limit space.} Let $\Delta^{\mathrm{new}}_0=\Delta_0$. Let $\Delta_\infty$ be the disjoint union of the sets $\Delta_\infty^{(m)}=\Delta^{\mathrm{new}}_m\times\prod_{l\ge m}\mathcal K_l$, $m\ge0$, with the product of the measure of $\Delta^{\mathrm{new}}_m$ and of the uniform probability measures on the finite sets $\mathcal K_l$. Its measure is finite, and it has no atoms, because $|\mathcal K_l|\ge2$. So $\Delta_\infty$ is isomorphic, as a measure space and up to a constant factor of the measure, to $[0,1]$. Under such an isomorphism the fully symmetric spaces on $[0,1]$ correspond to those on $\Delta_\infty$, and we may replace $[0,1]$ by $\Delta_\infty$ in Theorem~\ref{thm:fun}.

The set $\Delta_n$ consists of the points $(x,\kappa_m,\dots,\kappa_{n-1})$ with $m\le n$, $x\in\Delta^{\mathrm{new}}_m$ and $\kappa_l\in\mathcal K_l$. Therefore we can regard $E_n$ as the space of the functions on $\Delta_\infty$ that vanish on $\Delta_\infty^{(m)}$ for $m>n$ and depend only on the coordinates in $\Delta_m^{\mathrm{new}}$ and in $\mathcal K_l$, $l<n$. The norms, the pairing and the numbers $\psi(f,g)$ for elements of $E_n=\FF(\Delta_n)$ are those of functions on $\Delta_\infty$. So $E_n\subseteq E_{n+1}$; an element $f$ of $E_n$ is identified with the function on $\Delta_{n+1}$ that is the constant family $(f)_{\kappa\in\mathcal K_n}$ on $\mathcal K_n\times\Delta_n$ and $0$ on $\Delta^{\mathrm{new}}_{n+1}$. Let $P_n:L^1(\Delta_\infty)\to E_n$ be the restriction to $\Delta_\infty^{(0)}\cup\dots\cup\Delta_\infty^{(n)}$, followed by the average over the coordinates in $\mathcal K_l$, $l\ge n$. Then $\nn{P_n}=1$, $P_n^2=P_n$, $P_n\tp=P_n$, and $P_nf\to f$ in $L^1(\Delta_\infty)$ for $f\in L^1(\Delta_\infty)$. Moreover,
\begin{equation}\label{eq:PnR}
P_nf\to f\ \text{ in }\mathcal R\qquad(f\in\mathcal R)
\end{equation}
if $\mathcal R$ is a separable fully symmetric space on $\Delta_\infty$. By Lemma~\ref{lem:symm}(b) and since $L^\infty(\Delta_\infty)$ is dense in $\mathcal R$, it suffices to show this for $f\in L^\infty(\Delta_\infty)$. Then for every $\beta>0$ the measure of $A_n=\{|P_nf-f|>\beta\}$ tends to $0$, and $\|P_nf-f\|_{\mathcal R}\le\beta\|1\|_{\mathcal R}+2\|f\|_\infty\|1_{A_n}\|_{\mathcal R}$. This proves~\eqref{eq:PnR}, because $\|1_{A_n}\|_{\mathcal R}\to0$.

\emph{The limit operator.} For an operator $G$ on $E_n$ let $\hat G$ be the operator on $L^1(\Delta_\infty)$ that acts as $G$ on functions of the coordinates in $\Delta_n$, for fixed values of the coordinates in $\mathcal K_l$, $l\ge n$, and is $0$ on the functions that are supported on the union of the sets $\Delta_\infty^{(m)}$ with $m>n$. Then $\nn{\hat G}=\nn G$, $G\mapsto\hat G$ is a homomorphism of algebras, $\hat G|_{E_n}=G$, $\hat G$ commutes with $P_n$, and $\hat G$ agrees on $E_{n+1}$ with $\bigoplus_{\kappa\in\mathcal K_n}G$. By Proposition~\ref{prop:fnext}(a) $\nn{\hat S_{n+1}-\hat S_n}\le\delta_n$. Therefore
\begin{equation}\label{eq:fT}
T=\lim_n\hat S_n\ \text{ exists in the norm }\nn\cdot,\quad\nn{T-\hat S_n}\le\gamma_n,\quad\nn T\le1 .
\end{equation}
Since $\hat S_n^{d_n}=0$, we have $\nn{T^{d_n}}\le d_n\gamma_n\le(n+1)^{-d_n}$ by~\eqref{eq:price}. So $\nn{T^k}^{1/k}\to0$ as $k\to\infty$. If $q$ is a polynomial with $q(0)=0$ and $|q|_1\le C_{n-1}$, $n\ge1$, then
\begin{equation}\label{eq:fcert}
\nn{\widehat{q(S_n)}-q(T)}=\nn{q(\hat S_n)-q(T)}\le C_{n-1}\gamma_n\le\varepsilon_{n-1} .
\end{equation}
By Lemma~\ref{lem:symm}(b) $T$ maps every fully symmetric space $\mathcal R$ on $\Delta_\infty$ into itself, with $\|T^k\|_{\mathcal R\to\mathcal R}\le\nn{T^k}$ for all $k\ge1$. This proves part~(a) of Theorem~\ref{thm:fun}.

\section{Function spaces: the invariant subspaces}\label{sec:funlat}

We use the notation of Section~\ref{sec:fun}. In particular $T$ is the operator in~\eqref{eq:fT} on $L^1(\Delta_\infty)$. The subspaces $N_z$ will be defined by functionals, and the lattice is determined by means of pairs $(v,w)$ of integrable functions with $\psi(v,w)<\infty$, which play the role of the pairs of vectors in Section~\ref{sec:excl}.

\subsection{The subspaces}
We first need the operators that are transposed to $\mathsf A_L$ and $\mathsf B_L$. For $L\in\mathcal L_{n+1}$ they map $E_{n+1}$ to $\FF(\mathcal K_n\times\Delta_n)$, and their differences from the restriction of functions to $\mathcal K_n\times\Delta_n$ have norm $\nn\cdot$ at most $\varrho_n$. By Proposition~\ref{prop:fnext}(c), and since $U^{\perp\perp}=U$,
\begin{equation}\label{eq:transp}
\begin{aligned}
f\in(E_{n+1})_+[L]\ &\Longrightarrow\ (\mathsf B_L\tp f)_\kappa\in(E_n)_{s_n}[\varphi_\kappa(L)]\ \text{ for all }\kappa,\\
g\in(E_{n+1})_-[L]^\perp\ &\Longrightarrow\ (\mathsf A_L\tp g)_\kappa\in(E_n)_{s_n}[\varphi_\kappa(L)]^\perp\ \text{ for all }\kappa.
\end{aligned}
\end{equation}

Let $z\in X$ and $n\ge0$. By~\ref{p6} $z_n^-\le\varphi_\kappa(z_{n+1}^-)$ and $\varphi_\kappa(z_{n+1}^+)\le z_n^+$ for all $\kappa\in\mathcal K_n$. So if $u\in(E_n)_{s_n}[z_n^-]$ and $L=z_{n+1}^-$, then the constant family $(u)_\kappa$ satisfies the assumption in Proposition~\ref{prop:fnext}(c), and $\mathsf A_Lu\in(E_{n+1})_-[L]\subseteq(E_{n+1})_{s_{n+1}}[z_{n+1}^-]$. If $g\in(E_n)_{s_n}[z_n^+]^\perp$ and $L=z_{n+1}^+$, then in the same way $\mathsf B_Lg\in(E_{n+1})_+[L]^\perp\subseteq(E_{n+1})_{s_{n+1}}[z_{n+1}^+]^\perp$. By iteration we obtain
\[
u=u_n,\ u_{n+1}=\mathsf A_{z_{n+1}^-}u_n,\ u_{n+2}=\mathsf A_{z_{n+2}^-}u_{n+1},\ \dots,\qquad g=g_n,\ g_{n+1}=\mathsf B_{z_{n+1}^+}g_n,\ \dots
\]
with
\begin{equation}\label{eq:um}
u_m\in(E_m)_{s_m}[z_m^-],\qquad g_m\in(E_m)_{s_m}[z_m^+]^\perp\qquad(m\ge n).
\end{equation}
The definitions make sense for all $u,g\in E_n$. In the step from $m$ to $m+1$ the difference of $\mathsf A_L$ from the inclusion has norm $\nn\cdot$ at most $\varrho_m$, and the same holds for $\mathsf B_L$. Hence there are linear maps $\Psi_{z,n},\Phi_{z,n}:E_n\to L^\infty(\Delta_\infty)$ with $\Psi_{z,n}u=\lim u_m$ and $\Phi_{z,n}g=\lim g_m$ in $L^\infty(\Delta_\infty)$, and by~\eqref{eq:fgamma}
\begin{equation}\label{eq:corr}
\nn{\Psi_{z,n}-1}\le\bar\varrho_n,\qquad\nn{\Phi_{z,n}-1}\le\bar\varrho_n ,
\end{equation}
where $1$ denotes the inclusion of $E_n$. Let
\begin{align*}
N_z&=\{f\in L^1(\Delta_\infty):\ip f{\Phi_{z,n}g}=0\text{ for all }n\ge0\text{ and }g\in(E_n)_{s_n}[z_n^+]^\perp\},\\
M_z&=\{w\in L^1(\Delta_\infty):\ip{\Psi_{z,n}u}w=0\text{ for all }n\ge0\text{ and }u\in(E_n)_{s_n}[z_n^-]\}.
\end{align*}
These are closed subspaces of $L^1(\Delta_\infty)$. The spaces $N_0$ and $N_1$ belong to the least and the greatest element of $X$ and must not be confused with the integers $N_n$. Since $z_m^-\le z_m^+$, we have $\ip{u_m}{g_m}=0$ for $u\in(E_n)_{s_n}[z_n^-]$, $g\in(E_{n'})_{s_{n'}}[z_{n'}^+]^\perp$ and all large $m$. So
\begin{equation}\label{eq:NM}
\Psi_{z,n}u\in N_z\quad(u\in(E_n)_{s_n}[z_n^-]),\qquad\Phi_{z,n}g\in M_z\quad(g\in(E_n)_{s_n}[z_n^+]^\perp).
\end{equation}

\begin{lemma}\label{lem:inv}
$TN_z\subseteq N_z$ for all $z\in X$.
\end{lemma}

\begin{proof}
Let $f\in N_z$, $g\in(E_n)_{s_n}[z_n^+]^\perp$, and let $g_m$ be as in~\eqref{eq:um}. The blocks of $E_m$ are invariant under $S_m$, so the annihilators of the spaces $(E_m)_{s_m}[a]$ are invariant under $S_m\tp$. Hence $\ip f{\Phi_{z,m}S_m\tp g_m}=0$ for $m\ge n$. The transposed operator of $\hat S_m$ belongs to $S_m\tp$ in the same way as $\hat S_m$ belongs to $S_m$. So $S_m\tp g_m=(\hat S_m)\tp g_m\to T\tp\Phi_{z,n}g$ in $L^\infty(\Delta_\infty)$ as $m\to\infty$ by~\eqref{eq:fT}, and by~\eqref{eq:corr} also $\Phi_{z,m}S_m\tp g_m\to T\tp\Phi_{z,n}g$. Therefore $\ip{Tf}{\Phi_{z,n}g}=\ip f{T\tp\Phi_{z,n}g}=0$, and $Tf\in N_z$.
\end{proof}

The definitions are symmetric: they remain the same if we exchange $\Psi$ and $\Phi$, $N_z$ and $M_z$, $\mathsf A_L$ and $\mathsf B_L$, $z^-$ and $z^+$, and the spaces $(E_m)_{s_m}[a]$ and their annihilators. The first and the second line in~\eqref{eq:transp} are exchanged, too, and the inclusions $(E_m)_-[a]\subseteq(E_m)_{s_m}[a]\subseteq(E_m)_+[a]$ are replaced by the inclusions $(E_m)_+[a]^\perp\subseteq(E_m)_{s_m}[a]^\perp\subseteq(E_m)_-[a]^\perp$.

\subsection{From the subspaces to the finite levels and back}
The following operators replace the projections in Section~\ref{sec:spaces}. For $m\ge1$ let $\tau_m=3\varrho_{m-1}+2\eta_m+2\bar\varrho_m$. So $\tau_m\le1$ and $\tau_m\to0$.

\begin{lemma}\label{lem:transfer}
For $z\in X$, $t\in[0,1)$ and $m\ge1$ there are operators $H:E_m\to L^\infty(\Delta_\infty)$ and $K:L^1(\Delta_\infty)\to E_m$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $H$ maps $(E_m)_{s_m}[\langle z\rangle^m_t]$ into $N_z$, and $K$ maps $N_z$ into $(E_m)_{s_m}[\langle z\rangle^m_t]$.
\item $\nn H\le1+\tau_m$ and $\nn K\le1+\tau_m$, and $\|Hf-f\|_1\le\tau_m\|f\|_1$ and $\|Kf-f\|_1\le\tau_m\|f\|_1$ for all $f\in E_n$ with $n<m$.
\end{enumerate}
The same is true with $M_z$ and $(E_m)_{s_m}[\langle z\rangle^m_t]^\perp$ instead of $N_z$ and $(E_m)_{s_m}[\langle z\rangle^m_t]$.
\end{lemma}

\begin{proof}
\emph{Change of the label.} Let $L=\langle z\rangle^m_{t_1}$ and $\tilde L=\langle z\rangle^m_{t_2}$ with $t_1,t_2\in[0,1)$. By~\ref{p1} we have $\varphi_\kappa(L)=\langle z\rangle^{m-1}_{t_\kappa}=\varphi_\kappa(\tilde L)$ for all $\kappa\in\mathcal K_{m-1}$ outside of a set $\mathcal K^\circ$ with at most $2\eta_m|\mathcal K_{m-1}|$ elements. For $y\in E_m$ let $(y^\circ_\kappa)$ be the family with $y^\circ_\kappa=(\mathsf B_L\tp y)_\kappa$ for $\kappa\notin\mathcal K^\circ$ and $y^\circ_\kappa=0$ for $\kappa\in\mathcal K^\circ$, and let $\mathsf Vy=\mathsf A_{\tilde L}(y^\circ_\kappa)$. If $y\in(E_m)_{s_m}[L]\subseteq(E_m)_+[L]$, then $y^\circ_\kappa\in(E_{m-1})_{s_{m-1}}[\varphi_\kappa(\tilde L)]$ for all $\kappa$ by~\eqref{eq:transp}, and so $\mathsf Vy\in(E_m)_-[\tilde L]\subseteq(E_m)_{s_m}[\tilde L]$. We have $\nn{\mathsf V}\le(1+\varrho_{m-1})^2$. Let $f\in E_n$, $n<m$. As an element of $E_m$ this function is a constant family on $\mathcal K_{m-1}\times\Delta_{m-1}$ and $0$ on the rest. So the part with $\kappa\in\mathcal K^\circ$ has norm at most $2\eta_m\|f\|_1$ in $L^1$, and
\[
\|\mathsf Vf-f\|_1\le\varrho_{m-1}(1+\varrho_{m-1})\|f\|_1+\varrho_{m-1}\|f\|_1+2\eta_m\|f\|_1\le(3\varrho_{m-1}+2\eta_m)\|f\|_1 .
\]

\emph{The operators.} Let $\mathsf V_1$ be the operator $\mathsf V$ for $L=\langle z\rangle^m_t$ and $\tilde L=z_m^-=\langle z\rangle^m_0$, and let $\mathsf V_2$ be the operator $\mathsf V$ for $L=z_m^+$, which is of the form $\langle z\rangle^m_{t_1}$, and $\tilde L=\langle z\rangle^m_t$. Let $H=\Psi_{z,m}\mathsf V_1$ and $K=\mathsf V_2\Phi_{z,m}\tp$, where the transposed operator $\Phi_{z,m}\tp:L^1(\Delta_\infty)\to E_m$ satisfies $\nn{\Phi_{z,m}\tp-P_m}\le\bar\varrho_m$ by~\eqref{eq:corr}. By~\eqref{eq:NM} $H$ maps $(E_m)_{s_m}[\langle z\rangle^m_t]$ into $N_z$. If $f\in N_z$, then $\Phi_{z,m}\tp f$ is annihilated by $(E_m)_{s_m}[z_m^+]^\perp$, so it belongs to $(E_m)_{s_m}[z_m^+]$, and $Kf\in(E_m)_{s_m}[\langle z\rangle^m_t]$. This proves~(a). Since $(1+\bar\varrho_m)(1+\varrho_{m-1})^2\le1+\tau_m$, the bounds for $\nn H$ and $\nn K$ hold. For $f\in E_n$, $n<m$, we have $P_mf=f$, and so $\|Hf-f\|_1$ and $\|Kf-f\|_1$ are at most $(1+\varrho_{m-1})^2\bar\varrho_m\|f\|_1+(3\varrho_{m-1}+2\eta_m)\|f\|_1\le\tau_m\|f\|_1$.

\emph{The operators for $M_z$.} Here the roles of $\mathsf A_L$ and $\mathsf B_L$ are exchanged. For $L$, $\tilde L$ and $\mathcal K^\circ$ as above and $y\in E_m$ let $(\tilde y_\kappa)$ be the family with $\tilde y_\kappa=(\mathsf A_L\tp y)_\kappa$ for $\kappa\notin\mathcal K^\circ$ and $\tilde y_\kappa=0$ for $\kappa\in\mathcal K^\circ$, and let $\tilde{\mathsf V}y=\mathsf B_{\tilde L}(\tilde y_\kappa)$. By the second line of~\eqref{eq:transp} and Proposition~\ref{prop:fnext}(c) $\tilde{\mathsf V}$ maps $(E_m)_{s_m}[L]^\perp\subseteq(E_m)_-[L]^\perp$ into $(E_m)_+[\tilde L]^\perp\subseteq(E_m)_{s_m}[\tilde L]^\perp$, and it satisfies the same estimates as $\mathsf V$. Let $H=\Phi_{z,m}\tilde{\mathsf V}$ with $L=\langle z\rangle^m_t$ and $\tilde L=z_m^+$, and $K=\tilde{\mathsf V}\Psi_{z,m}\tp$ with $L=z_m^-$ and $\tilde L=\langle z\rangle^m_t$. As before we see that these operators have the required properties.
\end{proof}

\begin{proposition}\label{prop:Nz}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For $f\in L^1(\Delta_\infty)$ the distances $\dist_1(f,N_z)$ and $\dist_1(f,M_z)$ are continuous functions of $z\in X$. If $\mathcal R$ is a separable fully symmetric space on $\Delta_\infty$ and $f\in\mathcal R$, then the distance of $f$ from $N_z\cap\mathcal R$ in $\mathcal R$ is a continuous function of $z\in X$.
\item If $f\in N_z$, $w\in M_z$ and $\psi(f,w)<\infty$, then $\ip fw=0$.
\item $N_0=0$, $N_1=L^1(\Delta_\infty)$, $M_0=L^1(\Delta_\infty)$ and $M_1=0$. If $a\le b$ in $X$, then $N_a\subseteq N_b$ and $M_b\subseteq M_a$.
\item If $a\not\le b$, then $N_a\cap L^\infty(\Delta_\infty)\not\subseteq N_b$. If $a<b$ and $\mathcal R$ is a fully symmetric space on $\Delta_\infty$, then $(N_b\cap\mathcal R)/(N_a\cap\mathcal R)$ is infinite-dimensional.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\mathcal R$ be separable and $f\in\mathcal R$; the first statement on $N_z$ is the case $\mathcal R=L^1(\Delta_\infty)$. Let $z,z'\in X$ and $t\in[0,1)$ with $\langle z\rangle^m_t=\langle z'\rangle^m_t$, let $K$ be the operator of Lemma~\ref{lem:transfer} for $z$ and $H$ the one for $z'$, with this $t$, and let $G=HK$. Then $G$ maps $N_z$ into $N_{z'}$, and $\nn G\le(1+\tau_m)^2$. We claim that $\|Gf-f\|_{\mathcal R}\to0$ as $m\to\infty$, uniformly in $z$, $z'$ and $t$. By~\eqref{eq:PnR} and Lemma~\ref{lem:symm}(b) we may assume that $f\in E_n$ for some $n$. Then for $m>n$ we have $\|Gf-f\|_1\le\|H(Kf-f)\|_1+\|Hf-f\|_1\le3\tau_m\|f\|_1$ and $\|Gf-f\|_\infty\le5\|f\|_\infty$. For $\beta>0$ the set $\{|Gf-f|>\beta\}$ has measure at most $3\tau_m\|f\|_1/\beta$. So $\|Gf-f\|_{\mathcal R}$ is at most $\beta\|1\|_{\mathcal R}$ plus $5\|f\|_\infty$ times the supremum of $\|1_A\|_{\mathcal R}$ over all sets $A$ of at most this measure, and the claim follows.

Let $\beta>0$, and let $m$ be so large that $\|Gf-f\|_{\mathcal R}\le\beta$ for all these operators $G$ and $(1+\tau_m)^2\le1+\beta$. Let $z\in X$, and choose $t$ such that none of the numbers $N_m\chi_i(z)+t$, $i\le k_m$, is an integer. Then $\langle z'\rangle^m_t=\langle z\rangle^m_t$ for all $z'$ in a neighbourhood of $z$. For these $z'$ and $h\in N_z\cap\mathcal R$ we have $Gh\in N_{z'}\cap\mathcal R$ and
\[
\|f-Gh\|_{\mathcal R}\le\|f-Gf\|_{\mathcal R}+\|G(f-h)\|_{\mathcal R}\le\beta+(1+\beta)\|f-h\|_{\mathcal R} .
\]
So the distance of $f$ from $N_{z'}\cap\mathcal R$ is at most $\beta+(1+\beta)$ times the distance from $N_z\cap\mathcal R$, and the same holds with $z$ and $z'$ exchanged. Since both distances are at most $\|f\|_{\mathcal R}$, they differ by at most $\beta(1+\|f\|_{\mathcal R})$. For $\dist_1(f,M_z)$ the proof is the same.

(b) For $m\ge1$ let $K$ be the operator of Lemma~\ref{lem:transfer} for $z$ and $t=0$, and let $D_m=\Psi_{z,m}K$. Then $\nn{D_m}\le4$, and $D_mf=\Psi_{z,m}u$ with $u=Kf\in(E_m)_{s_m}[z_m^-]$, so $\ip{D_mf}w=0$ by the definition of $M_z$. For all $f_1\in\bigcup_nE_n$ we have $\|D_mf_1-f_1\|_1\to0$, and by density $\|D_mf-f\|_1\to0$. By Lemma~\ref{lem:rearr}(b) $\ip fw=\ip{f-D_mf}w\to0$, that is, $\ip fw=0$.

(c) We have $0_n^\pm=\bot$ and $1_n^\pm=\top$, and $(E_n)_s[\bot]=0$, $(E_n)_s[\top]=E_n$. So there is no condition in the definitions of $N_1$ and $M_0$. If $f\in N_0$, then $\Phi_{0,n}\tp f=0$ for all $n$, and since $\nn{\Phi_{0,n}\tp-P_n}\to0$ and $P_nf\to f$ in $L^1(\Delta_\infty)$, we get $f=0$. In the same way $M_1=0$. Let $a\le b$ and $f\in N_a$. Since $(E_m)_{s_m}[\langle a\rangle^m_0]\subseteq(E_m)_{s_m}[\langle b\rangle^m_0]$, we have $HKf\in N_b$ for the operators $K$ of Lemma~\ref{lem:transfer} for $a$ and $H$ for $b$, with $t=0$, and $HKf\to f$ in $L^1(\Delta_\infty)$ as $m\to\infty$. So $f\in N_b$. The inclusion $M_b\subseteq M_a$ follows in the same way.

(d) Let $a\not\le b$. As in the proof of Proposition~\ref{prop:Pz}(b) we have $a_n^-\not\le b_n^+$ for all large $n$. Let $V$ be the block of $E_n$ with the index $(a_n^-,b_n^+)$. It is contained in $(E_n)_{s_n}[a_n^-]$ and not contained in $(E_n)_{s_n}[b_n^+]$. Let $0\ne u\in V$ and $f=\Psi_{a,n}u\in N_a\cap L^\infty(\Delta_\infty)$. By~\eqref{eq:fc2} and~\eqref{eq:fdual} there is $g\in(E_n)_{s_n}[b_n^+]^\perp$ with $\|g\|_\infty\le1$ and $\ip ug\ge c_n^{-1}\|u\|_1$. By~\eqref{eq:corr}
\[
|\ip f{\Phi_{b,n}g}|\ge\ip ug-\|f-u\|_1\|\Phi_{b,n}g\|_\infty-\|u\|_1\|\Phi_{b,n}g-g\|_\infty\ge(c_n^{-1}-3\bar\varrho_n)\|u\|_1>0,
\]
because $\bar\varrho_n\le c_n^{-1}/8$. So $f\notin N_b$. This proves the first statement, and it shows that the linear map $u\mapsto\Psi_{a,n}u$ from $V$ to $(N_a\cap\mathcal R)/(N_a\cap N_b\cap\mathcal R)$ is injective. If $b<a$, then $N_b\subseteq N_a$ and $\dim V=d_n\to\infty$. This is the second statement with $a$ and $b$ exchanged.
\end{proof}

\subsection{Limits and intersections}

\begin{lemma}\label{lem:flimits}
Let $\mathcal M$ be an infinite set of positive integers, and let $L_n\in\mathcal L_n$ and $s'_n\in\{-,+\}$ for $n\in\mathcal M$. Let $v,w\in L^1(\Delta_\infty)$ with
\[
\dist_1(v,(E_n)_{s'_n}[L_n])\to0\quad\text{and}\quad\dist_1(w,(E_n)_{s'_n}[L_n]^\perp)\to0\qquad(n\to\infty\text{ in }\mathcal M).
\]
Then there is $c\in X$ with $v\in N_c$ and $w\in M_c$ such that the following holds for all $z\in X$: if $L_n\le z_n^+$ for all $n\in\mathcal M$, then $c\le z$, and if $z_n^-\le L_n$ for all $n\in\mathcal M$, then $z\le c$.
\end{lemma}

\begin{proof}
Let $0<\beta\le1$. Choose $m$ so large that $f=P_mv$ and $g=P_mw$ satisfy $\|v-f\|_1\le\beta$ and $\|w-g\|_1\le\beta$. Let $n\in\mathcal M$ be large, in particular $n\ge m+2$. There are $y\in(E_n)_{s'_n}[L_n]\subseteq(E_n)_+[L_n]$ and $y'\in(E_n)_{s'_n}[L_n]^\perp\subseteq(E_n)_-[L_n]^\perp$ with $\|f-y\|_1\le2\beta$ and $\|g-y'\|_1\le2\beta$. By~\eqref{eq:transp} for $n-1$ the functions $h=\mathsf B_{L_n}\tp y$ and $h'=\mathsf A_{L_n}\tp y'$ have components $h_\kappa\in(E_{n-1})_{s_{n-1}}[\varphi_\kappa(L_n)]$ and $h'_\kappa\in(E_{n-1})_{s_{n-1}}[\varphi_\kappa(L_n)]^\perp$, $\kappa\in\mathcal K_{n-1}$, and for large $n$ their distances in $L^1$ from the restrictions of $y$ and $y'$ to $\mathcal K_{n-1}\times\Delta_{n-1}$ are at most $\beta$. As elements of $E_n$ the functions $f$ and $g$ are constant families on this set. So the means over $\kappa$ of the numbers $\|f-h_\kappa\|_1$ and $\|g-h'_\kappa\|_1$ are at most $3\beta$. Hence $\|f-h_\kappa\|_1>12\beta$ for at most a quarter of the indices $\kappa$, and the same holds for $\|g-h'_\kappa\|_1$. Since $\eta_n<\frac12$, \ref{p2} shows that there is an index $\kappa$ for which both numbers are at most $12\beta$ and $\varphi_\kappa(L_n)=\langle c(n)\rangle^{n-1}_{t_\kappa}$ with $c(n)=c_{L_n,\kappa}$. Let $H$ be the operator of Lemma~\ref{lem:transfer} for $c(n)$, $t_\kappa$ and $n-1$. Then $Hh_\kappa\in N_{c(n)}$ and $\|f-Hh_\kappa\|_1\le\|f-Hf\|_1+\|H(f-h_\kappa)\|_1\le13\beta$ if $n$ is large, and the same argument applies to $g$, $h'_\kappa$ and $M_{c(n)}$. So for all large $n$
\begin{equation}\label{eq:fcn}
\dist_1(v,N_{c(n)})\le14\beta,\qquad\dist_1(w,M_{c(n)})\le14\beta .
\end{equation}
If $z\in X$ and $L_n\le z_n^+$, then $c(n)\preceq_{\eta_n}z$ by~\ref{p3}, because $z_n^+=\langle z\rangle^n_t$ for some $t$. If $z_n^-\le L_n$, then $z\preceq_{\eta_n}c(n)$. Let $c^\beta$ be a cluster point of the sequence $(c(n))$. Then~\eqref{eq:fcn} holds for $c^\beta$ instead of $c(n)$ by Proposition~\ref{prop:Nz}(a). Since $\eta_n\to0$, we have $c^\beta\le z$ for all $z$ with the first property in the lemma, and $z\le c^\beta$ for all $z$ with the second one. A cluster point $c$ of $c^\beta$ for $\beta\to0$ has the required properties.
\end{proof}

\begin{proposition}\label{prop:flattice}
For $a,b\in X$ we have $N_a\cap N_b=N_{a\wedge b}$ and $M_a\cap M_b=M_{a\vee b}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:Nz}(c) $N_{a\wedge b}\subseteq N_a\cap N_b$ and $M_{a\vee b}\subseteq M_a\cap M_b$.

Let $v\in N_a\cap N_b$, let $n$ be even, $v_n=P_nv$ and $L_n=a_n^+\wedge b_n^+\in\mathcal L_n$. Since $s_n=-$, for $g\in(E_n)_-[a_n^+]^\perp$ we have $|\ip{v_n}g|=|\ip vg|=|\ip v{g-\Phi_{a,n}g}|\le\bar\varrho_n\|v\|_1\|g\|_\infty$ by~\eqref{eq:corr}. So $\dist_1(v_n,(E_n)_-[a_n^+])\le\bar\varrho_n\|v\|_1$ by~\eqref{eq:fdual}, and the same holds for $b$. If $i\in\mathcal L_n$ and $i\not\le L_n$, then $i\not\le a_n^+$ or $i\not\le b_n^+$, so $\mathsf R_i$ vanishes on $(E_n)_-[a_n^+]$ or on $(E_n)_-[b_n^+]$, and $\|\mathsf R_iv_n\|_1\le\nn{\mathsf R_i}\bar\varrho_n\|v\|_1$. Since $v_n=\sum_i\mathsf R_iv_n$, we get
\[
\dist_1\bigl(v_n,(E_n)_-[L_n]\bigr)\le c_n\bar\varrho_n\|v\|_1\le2^{-n-3}\|v\|_1 .
\]
Hence $\dist_1(v,(E_n)_-[L_n])\to0$ as $n\to\infty$, $n$ even. Since $L_n\le a_n^+$ and $L_n\le b_n^+$, Lemma~\ref{lem:flimits} with $w=0$ gives $c\in X$ with $c\le a$, $c\le b$ and $v\in N_c$. So $v\in N_{a\wedge b}$.

Let $w\in M_a\cap M_b$, let $n$ be odd, $w_n=P_nw$ and $L_n=a_n^-\vee b_n^-\in\mathcal L_n$. Since $s_n=+$, for $u\in(E_n)_+[a_n^-]$ we have $|\ip u{w_n}|=|\ip uw|=|\ip{u-\Psi_{a,n}u}w|\le\bar\varrho_n\|u\|_\infty\|w\|_1$, and the same holds for $b$. The space $(E_n)_+[L_n]$ is the sum of the columns $j$ with $L_n\not\le j$, that is, with $a_n^-\not\le j$ or $b_n^-\not\le j$. Hence $|\ip{\mathsf C_ju}{w_n}|\le\bar\varrho_n\|w\|_1\nn{\mathsf C_j}\|u\|_\infty$ for $u\in(E_n)_+[L_n]$ and all $j$. Summation over $j$ gives $|\ip u{w_n}|\le c_n\bar\varrho_n\|w\|_1\|u\|_\infty$. By~\eqref{eq:fdual} for the subspace $(E_n)_+[L_n]^\perp$
\[
\dist_1\bigl(w_n,(E_n)_+[L_n]^\perp\bigr)\le c_n\bar\varrho_n\|w\|_1\le2^{-n-3}\|w\|_1 ,
\]
and so $\dist_1(w,(E_n)_+[L_n]^\perp)\to0$ as $n\to\infty$, $n$ odd. As $a_n^-\le L_n$ and $b_n^-\le L_n$, Lemma~\ref{lem:flimits} with $v=0$ gives $c\in X$ with $a\le c$, $b\le c$ and $w\in M_c\subseteq M_{a\vee b}$.
\end{proof}

\subsection{Pairs of functions}

\begin{proposition}\label{prop:fpair}
Let $v,w\in L^1(\Delta_\infty)$ with $\psi(v,w)<\infty$. If $\ip{q(T)v}w=0$ for all polynomials $q$, then there is $c\in X$ with $v\in N_c$ and $w\in M_c$.
\end{proposition}

\begin{proof}
Suppose that there is no such $c$. Then there are $\varepsilon\in(0,1]$ and $n_0$ such that for all $n\ge n_0$ and all $L\in\mathcal L_n$
\begin{equation}\label{eq:fpair}
\dist_1(v,(E_n)_-[L])\ge\varepsilon\quad\text{or}\quad\dist_1(w,(E_n)_+[L]^\perp)\ge\varepsilon .
\end{equation}
Otherwise there are an infinite set $\mathcal M$ and $L_n\in\mathcal L_n$, $n\in\mathcal M$, such that both distances for $L=L_n$ tend to $0$ as $n\to\infty$ in $\mathcal M$. Since $(E_n)_+[L_n]^\perp\subseteq(E_n)_-[L_n]^\perp$, Lemma~\ref{lem:flimits} with $s'_n=-$ gives an element $c$ as in the proposition.

For functions $f,g$ let $\nu(f,g)=\|f\|_1+\|g\|_1$, and let $\vartheta=\varepsilon/8$. Choose $n\ge n_0$ so large that $\varepsilon_n\le\varepsilon/2$, that $\|v\|_1+1$, $\|w\|_1+1$ and $\psi(v,w)$ are at most $1/\varepsilon_n$, and that the functions $f^\circ=P_nv$ and $g^\circ=P_nw$ satisfy $\nu(v-f^\circ,w-g^\circ)\le\vartheta/4$. Put $\mu=\mu_n$ and $\lambda=\mu/\vartheta$.

\emph{Step 1. For all $f,g\in E_{n+1}$ there is $U\in\mathcal J(E_{n+1})_1$ with $\mu\le\operatorname{Re}\ip{Uf}g+\lambda\,\nu(f-f^\circ,g-g^\circ)$.} If $\nu(f-f^\circ,g-g^\circ)\ge\vartheta$, take $U=0$. Otherwise we apply Proposition~\ref{prop:fnext}(d) for the step from $E_n$ to $E_{n+1}$; its number $\varepsilon$ is here $\varepsilon_n$. As elements of $E_{n+1}$ the functions $f^\circ$ and $g^\circ$ are the constant families $f^\bullet$ and $g^\bullet$. We have $\|f-f^\circ\|_1\le\varepsilon/8$ and $\|v-f^\circ\|_1\le\varepsilon/8$, and the same holds for $g$ and $w$. So by~\eqref{eq:fpair} for $n+1$, for every $L\in\mathcal L_{n+1}$ we have $\dist_1(f^\bullet,(E_{n+1})_-[L])\ge\frac78\varepsilon\ge\varepsilon_n+2\|f-f^\bullet\|_1$, or the corresponding inequality for $g$. Moreover, $\|f\|_1\le\|v\|_1+1\le1/\varepsilon_n$ and $\|g\|_1\le1/\varepsilon_n$. So Proposition~\ref{prop:fnext}(d) gives $U$.

\emph{Step 2. For all $m>n$ and $f,g\in E_m$ there is $U\in\mathcal J(E_m)_1$ with}
\begin{equation}\label{eq:fprop}
\mu\le\operatorname{Re}\ip{Uf}g+\lambda\,\nu(f-f^\circ,g-g^\circ)+\Bigl(\sum_{n<l<m}\delta_l\Bigr)\psi(f,g),
\end{equation}
\emph{and for $m>n+1$ this $U$ can be chosen such that $\nn{\hat U-q(T)}\le\varepsilon_{m-1}$ for some polynomial $q$.} For $m=n+1$ this is Step~1. Suppose it holds for $m$, and let $f,g\in E_{m+1}$. Let $(f_\kappa)$ and $(g_\kappa)$, $\kappa\in\mathcal K_m$, be the restrictions of $f$ and $g$ to $\mathcal K_m\times\Delta_m$, and let $U_\kappa\in\mathcal J(E_m)_1$ be the operator for $(f_\kappa,g_\kappa)$. Take the mean of the inequalities over $\kappa$. The mean of the first terms is $\operatorname{Re}\ip{(\bigoplus_\kappa U_\kappa)f}g$. The mean of $\nu(f_\kappa-f^\circ,g_\kappa-g^\circ)$ is at most $\nu(f-f^\circ,g-g^\circ)$, and by Lemma~\ref{lem:rearr}(d) the mean of $\psi(f_\kappa,g_\kappa)$ is at most $\psi(f,g)$. Let $U=q(S_{m+1})\in\mathcal J(E_{m+1})_1$ with $q$ from Proposition~\ref{prop:fnext}(b) for the family $(U_\kappa)$. By Lemma~\ref{lem:rearr}(a), replacing $\bigoplus_\kappa U_\kappa$ by $U$ changes the first term by at most $\delta_m\psi(f,g)$. This gives~\eqref{eq:fprop} for $m+1$, and the last claim follows from~\eqref{eq:fcert}.

\emph{Step 3: conclusion.} For $m>n+1$ let $f_m=P_mv$ and $g_m=P_mw$, and let $U_m\in\mathcal J(E_m)_1$ and $q_m$ be as in Step~2 for $(f_m,g_m)$. The operators $\hat U_m$ and $P_m$ commute, $P_m^2=P_m$ and $P_m\tp=P_m$. So $\ip{U_mf_m}{g_m}=\ip{\hat U_mP_mv}w$ by Lemma~\ref{lem:rearr}(c). Since $\nn{\hat U_m(1-P_m)}\le2$ and $\|\hat U_m(1-P_m)v\|_1\le\|v-P_mv\|_1\to0$, Lemma~\ref{lem:rearr}(b) shows that $\ip{U_mf_m}{g_m}-\ip{\hat U_mv}w\to0$. As $\ip{q_m(T)v}w=0$, we have $|\ip{\hat U_mv}w|\le\varepsilon_{m-1}\psi(v,w)\to0$ by Lemma~\ref{lem:rearr}(a). So $\ip{U_mf_m}{g_m}\to0$ as $m\to\infty$. By Lemma~\ref{lem:rearr}(a), applied to $P_m$ twice, $\psi(f_m,g_m)\le\psi(v,w)$. By~\eqref{eq:fgamma} and the choice of $\Lambda_{n+1}$ we have $\sum_{l>n}\delta_l=\gamma_{n+1}\le\mu\varepsilon_n/4$. We pass to the limit in~\eqref{eq:fprop} for $(f_m,g_m)$ and get
\[
\mu\le\lambda\,\nu(v-f^\circ,w-g^\circ)+\frac{\mu\varepsilon_n}4\,\psi(v,w)\le\frac\mu4+\frac\mu4<\mu ,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fun}]
Part~(a) was proved in Subsection~\ref{ss:foper}. Let $\mathcal R$ be a fully symmetric space on $\Delta_\infty$.

(b) Let $z\in X$. By Lemma~\ref{lem:inv} $N_z\cap\mathcal R$ is invariant under $T$. It is the set of all $f\in\mathcal R$ that are annihilated by the bounded functions $\Phi_{z,n}g$ in the definition of $N_z$, and $L^\infty(\Delta_\infty)\subseteq\mathcal R'$. So it is closed for $\sigma(\mathcal R,\mathcal R')$.

Conversely, let $\mathcal N\subseteq\mathcal R$ be a subspace that is invariant under $T$ and closed for $\sigma(\mathcal R,\mathcal R')$, and let $\mathcal N^\perp$ be the set of all $w\in\mathcal R'$ with $\ip fw=0$ for all $f\in\mathcal N$. For $v\in\mathcal N$ let $X_v=\{c\in X:v\in N_c\}$. This set contains $1$, it is closed by Proposition~\ref{prop:Nz}(a), and $c\wedge c'\in X_v$ for all $c,c'\in X_v$ by Proposition~\ref{prop:flattice}. So the infimum $a(v)$ of $X_v$, which is the limit of a net in $X_v$, belongs to $X_v$. In the same way, for $w\in\mathcal N^\perp$ the set $\{c\in X:w\in M_c\}$ contains $0$, and it has a greatest element $b(w)$. For $v\in\mathcal N$ and $w\in\mathcal N^\perp$ we have $\psi(v,w)<\infty$ by Lemma~\ref{lem:symm}(a) and $\ip{q(T)v}w=0$ for all polynomials $q$. So by Proposition~\ref{prop:fpair} there is $c\in X$ with $v\in N_c$ and $w\in M_c$, and hence $a(v)\le c\le b(w)$. Let $b$ be the supremum of the set $\{a(v):v\in\mathcal N\}$. Then $a(v)\le b\le b(w)$ for all $v\in\mathcal N$ and $w\in\mathcal N^\perp$. By Proposition~\ref{prop:Nz}(c) $\mathcal N\subseteq N_b\cap\mathcal R$ and $\mathcal N^\perp\subseteq M_b$. If $f\in N_b\cap\mathcal R$, then $\ip fw=0$ for all $w\in\mathcal N^\perp$ by Proposition~\ref{prop:Nz}(b), and $f\in\mathcal N$ by the Hahn--Banach theorem, because $\mathcal N$ is closed for $\sigma(\mathcal R,\mathcal R')$. Therefore $\mathcal N=N_b\cap\mathcal R$.

(c) This follows from Proposition~\ref{prop:Nz}(c) and~(d), since $L^\infty(\Delta_\infty)\subseteq\mathcal R$.

(d) If $\mathcal R$ is separable, then $\mathcal R'$ is its dual space, and the subspaces that are closed in the norm are closed for $\sigma(\mathcal R,\mathcal R')$. So $\Lat T_{\mathcal R}=\{N_z\cap\mathcal R:z\in X\}$ by~(b). The map $z\mapsto N_z\cap\mathcal R$ is continuous by Proposition~\ref{prop:Nz}(a), and by~(c) it is a bijective map from the compact space $X$ onto the Hausdorff space $\Lat T_{\mathcal R}$. So it is a homeomorphism.
\end{proof}

\begin{remark}\label{rem:weakstar}
The proof shows that the spaces $N_z\cap\mathcal R$ are closed even for the topology $\sigma(\mathcal R,L^\infty)$. So part~(b) of Theorem~\ref{thm:fun} remains true if $\mathcal R'$ is replaced by a space $\mathcal V$ with $L^\infty\subseteq\mathcal V\subseteq\mathcal R'$. For example, let $\mathcal R_1$ be a separable fully symmetric space. Its dual space $\mathcal R_1'$ is again fully symmetric: if $w\in\mathcal R_1'$ and $\int_0^tu^*\le\int_0^tw^*$ for all $t$, then $\int|fu|\le\psi(f,u)\le\psi(f,w)\le\|f\|_{\mathcal R_1}\|w\|_{\mathcal R_1'}$ for all $f\in\mathcal R_1$. Hence the invariant subspaces of $T$ in $\mathcal R_1'$ that are closed in the weak* topology are exactly the spaces $N_z\cap\mathcal R_1'$, $z\in X$.
\end{remark}

\appendix
\section{Proofs of Lemmas \ref{lem:small}--\ref{lem:chain}}\label{app:lemmas}

We repeat the proofs in \cite[Section~3.1]{Tom26c}. As in Section~\ref{sec:join}, $\Sigma$ satisfies~\eqref{eq:norm}.

\begin{proof}[Proof of Lemma~\ref{lem:small}]
Let $g(z)=1-z/(2z_0)=\frac12+\frac12(1-z/z_0)$. For $z\in\Sigma$ we have $|1-z/z_0|\le1$ by~\eqref{eq:norm}, so $|g(z)|\le1$, with equality only for $z=0$. For $j\ge1$ let $h_j=1-(1-g^j)^n$. Since $1-g^j$ vanishes at $0$, we have $h_j\equiv1$ modulo $z^n$, and $\tilde p=ph_j$ satisfies $\tilde p\equiv p$ modulo $z^n$ for all $p$. On $\Sigma$ we have $|h_j|\le1+2^n$, and $h_j\to0$ uniformly on $\Sigma\cap\{|z|\ge r\}$ for every $r>0$, as $j\to\infty$. There is $b\ge1$ with $|p(z)|\le b|z|$ for all $p\in\mathcal P$ and $|z|\le1/8$. Choose $r>0$ with $(1+2^n)br\le\varepsilon$ and then $j$ with $b|h_j|\le\varepsilon$ on $\Sigma\cap\{|z|\ge r\}$. Then $\sup_\Sigma|ph_j|\le\varepsilon$ for all $p\in\mathcal P$. Since $j$ does not depend on $p$, the numbers $|ph_j|_1$, $p\in\mathcal P$, are bounded.
\end{proof}

Lemma~\ref{lem:nil} is a finite-dimensional version of the fact that a normal operator whose spectrum is connected and contains $0$ is a norm limit of nilpotent operators, see Herrero \cite{Her74}.

\begin{proof}[Proof of Lemma~\ref{lem:nil}]
\emph{Step 1.} We show that for every $\eta\in(0,1)$ there are $n$, a nilpotent operator $V$ and a self-adjoint operator $H$ on $\C^n$ with $\|V-H\|\le\eta$ and $\sigma(H)\subseteq[-\eta,1]$ such that every point of $[0,1]$ has distance at most $\eta$ from $\sigma(H)$. For $0<r<1$ let $l=\log\frac1{1-r}$ and
\[
g(z)=-\tfrac1l\log(1-rz)=\tfrac1l\sum_{k\ge1}\tfrac{r^k}kz^k .
\]
For $|z|=1$ we have $-\frac1l\log(1+r)\le\operatorname{Re}g(z)\le1$, with equality on the left at $z=-1$ and on the right at $z=1$, and $|\operatorname{Im}g(z)|\le\frac\pi{2l}$, because $1-rz$ lies in the right half-plane. Fix $r$ with $\frac\pi{2l}\le\eta$; then also $\frac1l\log(1+r)<\frac{\log2}l<\eta$. For a continuous function $f$ on the unit circle let $T_n(f)$ be the compression of the multiplication by $f$ to the span of $1,z,\dots,z^{n-1}$ in $L^2$. Then $V=T_n(g)=g(T_n(z))$ is nilpotent, since $g(0)=0$, $H=T_n(\operatorname{Re}g)$ is self-adjoint with $\sigma(H)\subseteq[-\eta,1]$, and $\|V-H\|=\|T_n(\operatorname{Im}g)\|\le\eta$. Write $f=\operatorname{Re}g=\sum_ka_kz^k$; the series converges absolutely. For $|\zeta|=1$ and $x=n^{-1/2}\sum_{j<n}\zeta^jz^j$ the $i$-th coefficient of $T_n(f)x-f(\bar\zeta)x$ is $-n^{-1/2}\zeta^i\sum_{i-k\notin[0,n)}a_k\zeta^{-k}$, so
\[
\|T_n(f)x-f(\bar\zeta)x\|^2\le\frac1n\sum_{i=0}^{n-1}\Bigl(\sum_{k>i}|a_k|+\sum_{k>n-1-i}|a_{-k}|\Bigr)^2\longrightarrow0\qquad(n\to\infty)
\]
uniformly in $\zeta$. Since $H$ is self-adjoint and $f$ takes all values in $[0,1]$ on the circle, the last claim holds for large $n$.

\emph{Step 2.} The union $\Omega$ of the open discs of radius $\varepsilon/16$ about the points of $\Sigma$ is open and connected. So there is a continuous $\gamma:[0,1]\to\Omega$ with $\gamma(0)=0$ that passes through all points of $\Xi=\{\zeta_1,\dots,\zeta_m\}$, say $\gamma(s_j)=\zeta_j$. Put $\gamma=0$ on $[-1,0]$, and choose a polynomial $p$ with $p(0)=0$ and $|p-\gamma|\le\varepsilon/16$ on $[-1,1]$. Let $V$ and $H$ be as in Step~1 with $\eta$ so small that $\|p(V)-p(H)\|<\varepsilon/4$ and $|p(s)-p(s')|\le\varepsilon/16$ for $s,s'\in[-1,1]$ with $|s-s'|\le\eta$. Then $p(V)$ is nilpotent, $p(H)$ is normal, and its eigenvalues have distance at most $\varepsilon/8$ from $\Sigma$. For each $j$ there is an eigenvalue $s$ of $H$ with $|s-s_j|\le\eta$, so $|p(s)-\zeta_j|\le\varepsilon/8$. On the orthogonal sum of $m$ copies of $\C^n$ (of one copy if $\Xi=\emptyset$) let $V_0=p(V)\oplus\dots\oplus p(V)$, and let $M_0$ be obtained from $p(H)\oplus\dots\oplus p(H)$ by replacing, for an orthonormal basis of eigenvectors, one eigenvalue in the $j$-th copy by $\zeta_j$ and all others by nearest points of $\Sigma$. Then $\|V_0-M_0\|<\varepsilon/4+\varepsilon/8<\varepsilon$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:chain}]
There is $m_0$ such that for every $m\ge m_0$ there are numbers $a_0,\dots,a_{m-1}$ with $a_0=\frac12$, $a_{m-1}=1$, $|a_j|\le\tau$ for $0<j<m-1$, and
\begin{equation}\label{eq:cancel}
\prod_{j=0}^{m-1}(1-a_jz)\equiv1\pmod{z^d}.
\end{equation}
Indeed, start with $(1-\frac12z)(1-z)$. If a product of such factors has the form $1+az^k+O(z^{k+1})$, $k\ge1$, choose an integer $n>|a|/\tau^k$ and multiply it by $(1-\frac anz^k)^n=1-az^k+O(z^{k+1})$; the factors $1-\frac anz^k$ are products of $k$ factors $1-\zeta z$ with $\zeta^k=a/n$, and $|\zeta|<\tau$. After the steps $k=1,\dots,d-1$ add factors with $a_j=0$. We assume that also $dm\ge2d^2+1$.

Let $\mathsf X=A^{\oplus m}$ and $\mathsf Z=\diag(\frac12A,0,\dots,0,A)$, and let $(\mathsf Y\xi)_j=a_jA\xi_j+\tau\xi_{j-1}$ with $\xi_{-1}=0$. Then $\mathsf Y$ commutes with $\mathsf X$, and the bounds for $\|\mathsf Y\|$ and $\|\mathsf Y-\mathsf Z\|$ are clear. The operator $\mathsf Y-a_j\mathsf X$ maps vectors with $\xi_0=\dots=\xi_{j-1}=0$ to vectors with $\xi_0=\dots=\xi_j=0$. Hence $\prod_j(\mathsf Y-a_j\mathsf X)=0$. If we expand the product, the coefficient of $\mathsf X^k\mathsf Y^{m-k}$ is the coefficient of $z^k$ in~\eqref{eq:cancel}, and $\mathsf X^d=0$; so $\mathsf Y^m=0$.

Let $g\in F$ be a cyclic vector of $A$ and $e_{rs}=\mathsf X^r\mathsf Y^s(g,0,\dots,0)$ for $0\le r<d$, $0\le s<m$. The component of $e_{rs}$ with the index $s$ is $\tau^sA^rg$, and those with larger index vanish, so the vectors $e_{rs}$ form a basis. Let $We_{rs}=e_{r+1,s}$ for $r<d-1$ and $We_{d-1,s}=\varsigma e_{0,s+1}$, with $e_{0,m}=0$. Then $W$ is nilpotent and cyclic, $W^de_{rs}=\varsigma e_{r,s+1}=\varsigma\mathsf Ye_{rs}$ (for $s=m-1$ both sides are $0$), and $W\to\mathsf X$ as $\varsigma\to0$, because $\mathsf Xe_{d-1,s}=0$.

It remains to prove the last statement. We have $W^{kd}=\varsigma^k\mathsf Y^k$ for $k\ge0$, $(\mathsf Y^k\xi)_0=2^{-k}A^k\xi_0$ and $\mathsf Y^k(0,\dots,0,x)=(0,\dots,0,A^kx)$. For $k=d$ these formulas and $A^d=0$ show that the elements of $\ran W^{d^2}$ have the first component $0$ and that $(0,\dots,0,x)\in\ker W^{d^2}$ for all $x\in F$. Let $\xi_0\ne0$. Then $\xi\notin\ran W^{d^2}$. Let $\xi^*$ be a cyclic vector of $W$. Then $\xi=W^jp(W)\xi^*$ with $j<d^2$ and a polynomial $p$ with $p(0)\ne0$. Since $p(W)$ is invertible and its inverse is a polynomial in $W$, the set $\{q(W)\xi:q\in z^2\C[z]\}$ is $\ran W^{j+2}$. Since $W$ is cyclic and $j+2\le d^2+1\le dm-d^2$, this space contains $\ran W^{dm-d^2}=\ker W^{d^2}$ and hence all vectors $(0,\dots,0,x)$.
\end{proof}

\section{Proofs of Propositions \ref{prop:two} and \ref{prop:Rn}}\label{app:examples}

\begin{proof}[Proof of Proposition~\ref{prop:two}]
Let $\mathbb Q_+$ be the set of positive rational numbers, and let $B$ be a set of representatives of the cosets of $\mathbb Q_+$ in the multiplicative group $(0,\infty)$. Hence every $r>0$ is $r=bq$ with unique $b\in B$ and $q\in\mathbb Q_+$, and $bq\mathbb Z\subseteq b'q'\mathbb Z$ if and only if $b=b'$ and $q/q'$ is an integer. Since $B$ has the cardinality of the continuum, there is a topology on $B$ for which $B$ is homeomorphic to the Cantor set.

We call a finite set $Q_0\subset\mathbb Q_+$ \emph{saturated} if it has the following three properties for all $q,q'\in Q_0$ and all integers $m\ge1$: if $q/m\ge1$, then $q/m\in Q_0$; if $mq<1$, then $mq\in Q_0$; if $p\in\mathbb Q_+$ and $q/p$ and $p/q'$ are integers, then $p\in Q_0$. Every finite subset of $\mathbb Q_+$ is contained in a finite saturated set. To see this, add first the numbers in the first two properties and then those in the third one. The first two properties are preserved in the second step, because $p/m=q/(m\cdot q/p)$ and $mp=(m\cdot p/q')\,q'$.

Let $Q_0$ be a finite saturated set and $\mathcal B$ a partition of $B$ into finitely many nonempty open and closed sets. Let $\mathcal L(\mathcal B,Q_0)$ be the set $\{\bot,\top\}\cup(\mathcal B\times Q_0)$ with the least element $\bot$, the greatest element $\top$ and the order $(C,q)\le(C',q')$ if and only if $C=C'$ and $q/q'$ is an integer. Any two elements have a supremum. Indeed, if $(C,q)$ and $(C,q')$ have a common upper bound $(C,p)$, and if $g$ is the largest number for which $q/g$ and $q'/g$ are integers, then $q/g$ and $g/p$ are integers; so $g\in Q_0$, and $(C,g)$ is the supremum. In all other cases one of the two elements is $\bot$ or $\top$, or the supremum is $\top$. A finite ordered set with a least element in which any two elements have a supremum is a lattice.

We map $0$ to $\bot$, $\R$ to $\top$, and $bq\mathbb Z$ with $b\in C\in\mathcal B$ to $(C,q)$ if $q\in Q_0$, to $\bot$ if $q\notin Q_0$ and $q\ge1$, and to $\top$ if $q\notin Q_0$ and $q<1$. This map $\mathcal L\to\mathcal L(\mathcal B,Q_0)$ is surjective, and it is increasing. To see this, let $q/q'$ be an integer. If $q\in Q_0$ and $q'\notin Q_0$, then $q'<1$ by the first property; if $q\notin Q_0$ and $q'\in Q_0$, then $q\ge1$ by the second property; and if $q,q'\notin Q_0$, then $q\ge q'$ shows that $bq\mathbb Z$ is mapped to $\bot$ or $bq'\mathbb Z$ to $\top$.

Take a sequence of finer and finer partitions that separates the points of $B$, and an increasing sequence of finite saturated sets with union $\mathbb Q_+$. The corresponding maps of $\mathcal L$ onto the finite lattices are compatible with increasing surjective maps between these lattices, which are defined in the same way. A compatible sequence of elements of the finite lattices that is neither constant $\bot$ nor constant $\top$ is of the form $(C_n,q)$ from some index on, with a fixed $q$ and decreasing sets $C_n$, and $\bigcap_nC_n$ consists of one point $b$, since $B$ is compact. So the sequence comes from $bq\mathbb Z$. Finally, if the image of $bq\mathbb Z$ lies below the image of $b'q'\mathbb Z$ in all these finite lattices, then $b=b'$ and $q/q'$ is an integer. Hence $\mathcal L$ is isomorphic to the inverse limit.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Rn}]
(a) Every directed subset of $\mathcal L$ has a greatest element, since $\mathcal L$ has finite length. Therefore every element is way below itself and belongs to every basis. Since $\mathcal L$ is uncountable, it does not have a countable basis. The dual of $\mathcal L$ is isomorphic to $\mathcal L$ by $M\mapsto M^\perp$.

(b) Suppose that $\mathcal S$ is such a topology. For a subspace $Y$ of dimension $3$ the set of all $a\in\mathcal L$ with $a\le Y$ is closed for $\mathcal S$. So we may assume that $n=3$. We call the elements of dimension $1$ points and those of dimension $2$ lines. Let $\mathsf P$ be the set of all points and $\mathsf P^*$ the set of all lines, with their usual topologies. Topological notions refer to these topologies if $\mathcal S$ is not mentioned, and \emph{almost all} is meant in the sense of Baire category. We use some well-known theorems of descriptive set theory, for which we refer to \cite{Kec95}.

\emph{Step 1. The Borel sets of $\mathsf P$ and of $\mathsf P^*$ for $\mathcal S$ are the usual ones.} The set of all pairs $(a,b)$ in $\mathcal L\times\mathcal L$ with $0\ne a\le b$ and $a\ne b$ is a countable union of compact sets for $\mathcal S$, and so is its projection $\mathsf P^*\cup\{\R^3\}$ to the second coordinate. Hence $\mathsf P^*$ and $\mathsf P=\mathcal L\setminus(\mathsf P^*\cup\{0,\R^3\})$ are Borel sets for $\mathcal S$. The join of two different points and the meet of two different lines are Borel maps for $\mathcal S$, since their graphs are Borel sets.

We choose an affine plane in $\mathsf P$ with coordinates. Let $g_1$ and $g_2$ be the lines that consist, apart from a point at infinity, of the points $(x,0)$ and $(0,y)$, let $g$ be the line through $(0,1)$ and $(1,1)$ and $g_\infty$ the line at infinity, and let $e$ and $e'$ be the points at infinity in the directions $(0,1)$ and $(1,-1)$. For all real numbers $x$ and $y$ we have
\begin{align*}
(x+y,0)&=\bigl(\bigl[((x,0)\vee e)\wedge g\bigr]\vee\bigl[((0,1)\vee(y,0))\wedge g_\infty\bigr]\bigr)\wedge g_1,\\
(0,y)&=((y,0)\vee e')\wedge g_2,\qquad(0,xy)=\bigl((x,0)\vee\bigl[((1,0)\vee(0,y))\wedge g_\infty\bigr]\bigr)\wedge g_2,\\
(xy,0)&=((0,xy)\vee e')\wedge g_1,
\end{align*}
and in each join the two points and in each meet the two lines are different. We identify $x\in\R$ with the point $(x,0)$. Hence addition and multiplication are Borel maps for the Borel structure on $\R$ that is induced by $\mathcal S$. Let $C$ be the set of the squares of all nonzero numbers. The sets $C$ and $-C$ are analytic for this structure, and $\R$ is the disjoint union of $C$, $-C$ and $\{0\}$. By Suslin's theorem $C=(0,\infty)$ is a Borel set, and so are all intervals. If one of two standard Borel structures on a set contains the other one, then they are equal. This proves the claim for the points on $g_1$. For the other points and for the lines it follows by means of Borel maps that are given by joins and meets. Let $e_1$ be the point at infinity in the direction $(1,0)$. The point $(x,y)$ is $((x,0)\vee e)\wedge((0,y)\vee e_1)$. A point of $g_\infty$ different from $e$ is determined by the point $(1,y)$ in which the line through it and $(0,0)$ meets the line $(1,0)\vee e$. A line that does not contain $(0,0)$ is the join of its intersections with $g_1$ and $g_2$, and a line through $(0,0)$ is the join of $(0,0)$ and a point of $g_\infty$.

\emph{Step 2.} By Step~1 the identity maps from $\mathsf P$ and from $\mathsf P^*$ into $(\mathcal L,\mathcal S)$ are Borel maps. So there are dense $G_\delta$ sets $\mathsf P_0\subseteq\mathsf P$ and $\mathsf P_0^*\subseteq\mathsf P^*$ on which they are continuous. The space of all pairs of a point and a line through it is locally a product. Therefore by the Kuratowski--Ulam theorem we may choose $\mathsf P_0$ such that for every $p\in\mathsf P_0$ almost all lines through $p$ belong to $\mathsf P_0^*$.

\emph{Step 3. Let $r$ be a point on two different lines $l_1,l_2\in\mathsf P_0^*$, let $p_k\in\mathsf P_0$ converge to $r$, and let $c\ne0$ be a cluster point of $(p_k)$ for $\mathcal S$. Then $c=r$.} Let $i\in\{1,2\}$. For each $k$ almost all points $q$ of $l_i$ have the property that $q\ne p_k$ and $q\vee p_k\in\mathsf P_0^*$. This is clear if $p_k\le l_i$, because then $q\vee p_k=l_i$; and otherwise $q\mapsto q\vee p_k$ is a homeomorphism of $l_i$ onto the set of the lines through $p_k$. So there is a point $q\ne r$ of $l_i$ with this property for all $k$. The lines $q\vee p_k$ converge to $q\vee r=l_i$. Since they belong to $\mathsf P_0^*$, they converge to $l_i$ also for $\mathcal S$. Since the order is closed, we get $c\le l_i$. Hence $c\le l_1\wedge l_2=r$, and $c=r$.

\emph{Step 4.} The set $\mathcal L\setminus\{0\}$ is a countable union of sets that are open and closed for $\mathcal S$. The intersections of these sets with $\mathsf P$ are Borel sets by Step~1. Thus by Baire's theorem one of these sets, which we call $V$, contains almost all points of a nonempty open disc $O\subseteq\mathsf P$. We choose two different points $p,p'\in\mathsf P_0\cap V\cap O$ and a set $W\subseteq V$ that is open and closed for $\mathcal S$ with $p\in W$ and $p'\notin W$. Let $U$ and $U'$ be the largest open subsets of $O$ such that almost all points of $U$ belong to $W$ and almost all points of $U'$ belong to $V\setminus W$. They are disjoint. Since the identity map is continuous on $\mathsf P_0$, all points of $\mathsf P_0$ near $p$ belong to $W$; so $p\in U$, and similarly $p'\in U'$. Since $W\cap\mathsf P$ is a Borel set, $U\cup U'$ is dense in $O$. Let $K_0=O\setminus(U\cup U')$.

We show that every point $r$ of $K_0$ lies on at most one line that belongs to $\mathsf P_0^*$. If $r$ were not in the closure of $U'$, then $U$ would be dense in a neighbourhood of $r$, almost all points of this neighbourhood would belong to $W$, and $r$ would belong to $U$. So $r$ lies in the closure of $U'$ and, similarly, in the closure of $U$. Hence $r$ is a limit of points of $\mathsf P_0\cap W$ and also of points of $\mathsf P_0\cap(V\setminus W)$. The sets $W$ and $V\setminus W$ are compact for $\mathcal S$ and do not contain $0$. If $r$ were on two lines that belong to $\mathsf P_0^*$, then Step~3 would give $r\in W$ and $r\in V\setminus W$, which is impossible.

\emph{Step 5.} The set $K_0$ is closed in the disc $O$, and $O\setminus K_0=U\cup U'$ is not connected. So $K_0$ is not zero-dimensional, see \cite[Chapter~IV]{HW41}, and since it is locally compact, it contains a continuum $K$ with more than one point. By the boundary bumping theorem \cite{Nad92} every nonempty open subset of $K$ also contains a continuum with more than one point. By a \emph{segment} we mean an arc that is contained in a line.

Suppose that $K$ contains a segment of a line $l$. Choose two different points $p_1,p_2\in\mathsf P_0$ that are not on $l$. For almost all points $r$ of the segment the lines $r\vee p_1$ and $r\vee p_2$ belong to $\mathsf P_0^*$, and for all but at most one $r$ they are different. This contradicts Step~4.

Suppose that $K$ does not contain a segment. Choose two different points $p_1,p_2\in\mathsf P_0\setminus K$. The set of all $r\in K$ with $r\vee p_i\in\mathsf P_0^*$ is a $G_\delta$ set in $K$ for $i=1,2$. These two sets are dense in $K$. To see this, let $K_1\subseteq K$ be a continuum with more than one point. The lines $r\vee p_i$ with $r\in K_1$ form a connected set. It has more than one element, because otherwise $K_1$ would lie on a line and contain a segment. So it contains an arc in the set of all lines through $p_i$, and hence lines that belong to $\mathsf P_0^*$. The set of all $r\in K$ that are not on the line $p_1\vee p_2$ is open in $K$, and it is dense, because otherwise $K$ would contain a segment. By Baire's theorem the three sets have a common point $r$. It lies on the two lines $r\vee p_1$ and $r\vee p_2$, which are different and belong to $\mathsf P_0^*$. This again contradicts Step~4.
\end{proof}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}